\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdfstartview={}]{hyperref}
\usepackage{url}
\usepackage{graphicx}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{propositionS}{Proposition S}
\newtheorem*{corollaryC}{Corollary C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sD}{\mathtt{D}}\newcommand{\sU}{\mathtt{U}}\newcommand{\sZ}{\mathtt{Z}}\newcommand{\sF}{\mathtt{F}}
\newcommand{\Hmax}{H_{\max}}

\title[Staying cells at finite angles]{Perpendicular beams in right triangles: above $G = \frac14$, every staying cell of the limit map
has a closed-form region in each half-panel, non-empty exactly from a threshold panel on}
\author{Joshua Boorstein}
\email{josh.boorstein@outlook.com}
\urladdr{https://orcid.org/0009-0007-1291-2321}

\begin{document}
\begin{abstract}
For a right triangle with acute angle $\pi/(2a_1 + e)$, $a_1 \ge 3$ an integer and $e \in (0, 2)$ outside a countable set, the billiard
trajectories leaving a leg perpendicularly follow, off a null set of launches, a chain of staircase interval exchanges whose gaps form a cosine profile, capped where the
profile vanishes.
Three inductions act on the gaps by fixed $2 \times 2$ matrices in $\lambda = 2\cos\alpha$, and on the first scale a finite descent of
one number lists the candidate cells of limit type, each with an explicit interval of launches at every angle. As $\alpha \to 0$
these partitions converge to that of a limit map $T_G$.
For each staying cell of $T_G$ (one whose orbit uses only two levels) we
give in closed form its region in the half-panel of the triangles with $a_1 = m$ on the cell's side of $G = \frac12$: $e \in (1, 2)$
for the cells above $\frac12$, $e \in (\frac12, 1)$ for those below. The same words also occur on open sets on the other side of $e = 1$,
which we do not describe. The region is non-empty exactly when the cap admits the cell's top reflection ($m \ge 2H + 2$ above $G = \frac12$,
$m \ge 2H + 3$ below, $H$ the cell's height), it is one interval of angles, and its ends converge at rate $m^{-2}$, with a constant that depends on the cell and is not
explicit. 
At every
point $G^* = 1/(2[1; c_1, \dots, c_n]) \in (\frac14, \frac12)$, the continued fraction in canonical form (last digit not $1$) with $n$ odd,
$c_1$ odd and the other $c_i$ even, the entire limit partition at $G^*$
appears, with the same words, at an angle $e_m \to 2G^*$ of each panel $m \ge c_1 + c_2 + \dots + c_n$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a right triangle with acute angle $\alpha$. A billiard trajectory that leaves a leg perpendicularly and returns to it
perpendicularly is periodic, and the trajectories leaving the leg $L_1$ opposite $\alpha$ fall into strips, the \emph{beams},
whose launch intervals partition $L_1$ up to a closed null set. We write
\[ \alpha = \frac{\pi}{2m + e}, \qquad m = a_1 \in \N, \quad e = 2G \in (0, 2), \]
so that $2\alpha/\pi = 1/(m + G)$ and $m$ is the first continued-fraction digit of $\pi/(2\alpha)$; we call $m$ the
\emph{panel}. As $m \to \infty$ at fixed $G$ the beam partition converges to that of a piecewise isometry $T_G$, the
\emph{limit map}, studied in \cite{TGI, TGII, TGIII}; its cells are the \emph{limit cells}. On the first scale $G \in (\frac14,
1)$ the staying limit cells are explicit: above $\frac12$ they are the free monoid on three letters $S, R, T$ \cite[Theorem~2.6(i)]{TGIV}, and in
$(\frac14, \frac12)$ they are, apart from one exit cell $u$, partners $C_\infty(p)$ of these words under an affine involution $J$
(\S\ref{sub:limitmap}, Lemma~\ref{lem:jaffine}). \S\ref{sub:limitmap} defines $T_G$ and these objects, and quotes what we use from
\cite{TGI, TGIII, TGIV, FPC}.

Two kinds of results describe these partitions. Some hold at a given angle but only count: when $\alpha/\pi$ is irrational there
are infinitely many beams unless $4\cos^2\alpha$ is a unit \cite{BN}, and near every angle $\pi/(2m)$ there are irrational angles
with finitely many \cite{FPA}. Others describe the limit: the finite points of $T_G$ are the limit picture of finite beam
partitions \cite{FPC}, and the structure of $T_G$ is known in detail \cite{TGI, TGII, TGIII, AK26}. What the partition of a given
triangle is, cell by cell, falls between the two. Its orbits can be very long, and the limit does not describe it directly: at a
moderate panel most of the staying cells can have words that are not words of $T_G$ at all (five of nine in
Example~\ref{ex:A}), and a limit word occurs at panel $m$ in a region that moves with $m$, not at the parameter it occupies in
$T_G$ (Remark~\ref{rem:sharp}). So the questions are what produces the partition at a fixed angle, and which limit cells appear in
it, where, and from which panel on. For finite points, \cite[Section~8, Problem~1]{FPC} asks the last question in this form: does
a finite point of $T_G$ lift from the first panel the step sizes allow?

This paper describes the first-scale partition at a \emph{fixed} angle by the mechanism that produces it, a chain of capped
exchanges whose orbits are all the trajectories \textup{(A1)}; it gives the limit-type cells in closed form, while the other cells
remain to be described (\emph{What is not proved}, below). From that description it says exactly when, and where, each staying
limit cell appears in it; on a class of finite points, (B3) below answers the
question of \cite{FPC} in the affirmative. That class is, by \cite[Theorem~1(i)]{TGIII}, exactly the set of finite points $G^* \in
(\frac14, \frac12)$ of $T_G$ all of whose cells stay; at the other finite points some cell climbs, and (B3) says nothing about them.

Readers outside the series may find something here. For interval exchanges, the paper gives an explicit family whose gaps are a
cosine profile and whose induction is a cocycle of three $2 \times 2$ matrices in $\lambda = 2\cos\alpha$, at values of $\lambda$
where the group they generate is non-discrete and no continued-fraction theory exists; the descent terminates because the profile
is capped. For translation surfaces, the two ends of each panel are lattice triangles, where the same matrices and the same capped
sine profile appear in the constructions of Thurston, Hooper and Veech (\emph{Relation to other work}); between the ends no lattice
structure is available, and the cells are still explicit. For beams themselves, the same exchanges count the staying beams of a
fixed triangle: for all but countably many angles of the upper half of panel $m$, $e \in (1, 2)$, there are exactly $m$
(\cite{CNT}). And they give angles
with a finite partition explicitly: on a class of finite points of $T_G$, (B3) below finds in every panel from an explicit one on an
angle, computed by finitely many M\"obius steps and one closed form, at which the partition of the leg is finite; for $m$ large it is
the irrational angle with finitely many perpendicular beams at which \cite{FPC} lifts the point (Proposition~\ref{prop:fpcroot}).

The parameter line of $T_G$ splits into \emph{scales} $K = -1, 0, 1, \dots$, scale $K$ being $(K + 1)(K + 2) < 1/(2G) < (K + 2)(K + 3)$
\cite{TGIII}; the cells studied at scale $K$ use at most the first $K + 2$ pairs of levels, and the \emph{staying} cells, those of this paper, only the first (Section~\ref{sec:setting}). The \emph{first scale}, $K = -1$, is $\frac14 < G < 1$.
It is special because there the staying cells of $T_G$ are explicit (\S\ref{sub:limitmap}), so a closed-form transfer can be
stated; at the deeper scales the threshold of \textup{(B3)} does not extend (\emph{What is not proved}, (3)).

\subsection*{The mechanism}
In the unfolding, a perpendicular trajectory is a sequence of reflections in \emph{windows} $(U_{\ell - 1}, U_{\ell + 1})$, where
$U_x := \sin(x\alpha)/\sin\alpha$ ($x \in \R$) and the labels $\ell$ lie on two lattices $a + 2\Z$, $b + 2\Z$ (Section~\ref{sec:setting}).
Grouped by level, these reflections are an interval exchange on a staircase of intervals $\Lambda_h = [0, g_h + f_h)$
(Figure~\ref{fig:stair}) whose gaps are a cosine profile,
\[ g_h = \kappa_g\cos(\phi + 2h\alpha), \qquad f_h = \kappa_f\cos(\phi + (2h + 1)\alpha), \]
and the profile vanishes at height $h \approx m/2$: the staircase is \emph{capped}. As $\alpha \to 0$ the profile becomes affine
and the cap recedes to infinity. Three inductions of this interval exchange, $S$, $R$, $T$, act on the gap vector by the matrices
\[ [\Phi_S] = \begin{pmatrix} 1 & \lambda \\ 0 & 1 \end{pmatrix}, \qquad [\Phi_R] = \begin{pmatrix} \lambda & -1 \\ 1 & 0
\end{pmatrix}, \qquad [\Phi_T] = \begin{pmatrix} \lambda & 1 \\ 1 & 0 \end{pmatrix}, \qquad \lambda = 2\cos\alpha, \]
which generate the extended Hecke group at $\lambda$ (\emph{Relation to other work}); the descent of Section~\ref{sec:spine} is finite
because the cap is a height budget.

\subsection*{Results}
\begin{theoremA}[the first-scale partition at a fixed angle]
Let $m \ge 3$ and $\alpha = \pi/(2m + e)$ with $e$ generic \textup{(}Section~\ref{sec:setting}\textup{)}.
\begin{enumerate}
\item[(A1)] \emph{Mechanism.} For every $s$ off a closed null set the trajectory from $s$ returns to the leg, and it is an orbit of a
chain of capped staircase interval exchanges, one for each pair of levels $M = 0, 1, \dots$, with cosine-profile gaps, joined at
gates $a_M \equiv -Me \pmod 2$ generated by the rotation by $e$ on $\R/2\Z$ \textup{(}Theorem~\ref{thm:P}\textup{)}.
\item[(A2)] \emph{Words.} Every segment of a trajectory whose word is a tree word is, in its pair, a prefix of that pair's
\emph{spine} --- the forced descent of the profile ratio under $S$, $R$, $T$, stopped by the cap --- or a spine prefix followed by
one off-spine $S$ or $T$ and a tail $R^j$. Its launch interval, in the coordinate of its pair, is given in closed form
\textup{(}Theorems~\ref{thm:cell}, \ref{thm:spine}\textup{)}; for a segment of a climbing orbit this is not yet a cell of the leg.
\end{enumerate}
\end{theoremA}

The \emph{height} of a tree word $W$ is $H(W) := \#R + \#T$, the number of levels its top reflection climbs. Write $W(B)$ for
the limit cell of $W$ above $\frac12$, and $C_\infty(p)$ for the partner cell of $p$ in $(\frac14, \frac12)$ \textup{(}Figure~\ref{fig:atlas}\textup{)}
(Lemma~\ref{lem:jaffine}); its finite-angle counterpart, the set of launches at panel $m$ with its word, is written $C(p)$
(Section~\ref{sec:partner}).
The \emph{half-panels} of panel $m$ are $e \in (1, 2)$ ($G > \frac12$) and $e \in (\frac12, 1)$ ($\frac14 < G < \frac12$). The
\emph{panel-$m$ region} of a limit cell is the set of $(e, s)$, with $m$ fixed and $e$ in the half-panel on the cell's side of
$G = \frac12$ (the upper one for $W(B)$, the lower one for $C_\infty(p)$), at which the launch $s$ at angle $\pi/(2m + e)$ has the cell's
word. The restriction is part of the definition: the same words also occur on open sets on the other side of $e = 1$ (the word of
the base cell $B$, for instance, at $m = 3$, $e = 0.95$, $s = 0.1$), and Theorem~B says nothing about them.

\begin{theoremB}[limit cells at every panel]
\begin{enumerate}
\item[(B1)] \emph{Above $\frac12$.} Let $W$ be a tree word of height $H$. The panel-$m$ region of $W(B)$ is empty for $m \le 2H + 1$.
For $m \ge 2H + 2$ it is the non-empty set
\[ \{(e, s) : e \in (1, 2),\ U_{e + 1} - \mathrm{hi}_W(e) < s < U_{e + 1} - \mathrm{lo}_W(e)\}, \]
where $(\mathrm{lo}_W, \mathrm{hi}_W)$ is an explicit finite recursion down the word \textup{(}Theorem~\ref{thm:cell}\textup{)}.
\item[(B2)] \emph{Below $\frac12$.} The same holds for the partner cell $C_\infty(p)$ of every word $p$ in the classes of
Lemma~\ref{lem:jaffine} \textup{(}the partner cells of $T_G$\textup{)}, with region $C(p)$, $e \in (\frac12, 1)$ and $m \ge 2H(p) + 3$.
\item[(B3)] \emph{Whole partitions at class points.} Let $G^* = 1/(2\xi) \in (\frac14, \frac12)$, $\xi = [1; c_1, \dots, c_n]$ in
canonical form \textup{(}last digit not $1$\textup{)} with $n$ odd, $c_1$ odd, $c_i$ even for $i \ge 2$, and $w := R^{(c_1 - 1)/2}\prod_{i \ge 2} T R^{c_i/2 - 1}$. If $m \ge 2|w| + 1$ there is $e_m \in
(\frac12, 1)$, the unique root of an explicit gluing equation, at which the leg partition at angle $\pi/(2m + e_m)$ consists exactly of the cells with the words of $T_G$'s
partition at $G^*$; $e_m \to 2G^*$, and the cells converge to $T_G$'s end by end. For $m \le 2|w|$ no $e \in (\frac12, 1)$ gives
this list of words.
\item[(B4)] \emph{One window.} In \textup{(B1)} and \textup{(B2)} the set of $e$ at which the cell is non-empty is one interval,
each of whose ends inside the panel is the only zero of one face of the recursion.
\end{enumerate}
\end{theoremB}

\begin{propositionS}[the panels are slices of one family]
For a word $W$ let $R_W$ be the set of $(\alpha, e, s)$ satisfying $W$'s constraints, with the window centres written as
$2\cos\alpha\, U_\ell$. Then (i) the panel-$m$ region of $W$ is the slice $R_W \cap \{\alpha = \pi/(2m + e)\}$ over $W$'s half-panel, and $m$ enters only
through this curve; (ii) $R_W$ extends to $\alpha = 0$, where its fibre is $W$'s cell of $T_G$; (iii) every constraint is
analytic in $(\alpha^2, e)$, so each end moves by $O(\alpha^2) = O(m^{-2})$; (iv) the faces of the
recursion in \textup{(B4)} do not depend on $m$; the panel enters only when they are evaluated on the arc $\alpha \in (\pi/(2m + 2),
\pi/(2m + 1))$. So the panels are slices of one analytic family, and $T_G$ is its edge $\alpha = 0$. The thresholds of
\textup{(B1)}--\textup{(B2)} are where the slice first meets $R_W$.
\end{propositionS}

\begin{corollaryC}[convergence]
For every limit cell \textup{(}tree, partner or climbing\textup{)}, each end of its panel-$m$ region at $e$ is within $C_W m^{-2}$ of the
corresponding end of the limit cell at $e$, for $e$ in a compact set and $m \ge m_W$. The constants $C_W$ and $m_W$ are not explicit;
this is Proposition~S\textup{(iii)}.
\end{corollaryC}

Three remarks fix the scope of Theorem~B. The necessity halves of \textup{(B1)}--\textup{(B2)} are geometry: below the threshold the
top reflection of the word would lie in a window past $\frac\pi2$, where the unfolding has none. The content is the sufficiency and
the explicit region, and the region says that the word occurs at panel $m$ for \emph{some} $e$, not at a given $G$
(Remark~\ref{rem:sharp}). Finally, \textup{(B3)} concerns the list of words at one angle: below $2|w| + 1$ other partitions persist,
with other words (Remark~\ref{rem:lift}), and \textup{(B3)} is not a consequence of \textup{(B2)}, since one $e$ must serve every cell
at once (Example~\ref{ex:B3}).
Weighed by area, the thresholds leave out little: the tree cells not yet present at panel $m$ have area $\pi^2/(21\zeta(3)m) +
o(1/m)$, and the partner cells an area asymptotic to a constant times $1/m$, the constant given by an explicit series
(Corollary~\ref{cor:beyond}).

\subsection*{What is not proved}
\begin{enumerate}
\item \emph{The non-limit cells.} At finite $m$ many cells are not tree words: at $m = 9$, $G = 0.618$, five of the nine staying
cells (Example~\ref{ex:A}). Each is an exact word interval of the staircase exchange, but their generation is open.
\item \emph{Climbing cells} have the structure of \textup{(A1)}--\textup{(A2)} but no threshold theorem, and their one-window
property is only measured.
\item \emph{Deeper scales.} The threshold of \textup{(B3)} does not extend to the scales $G < \frac14$: there the first panel
carrying a class point's partition grows, as measured, like $\sqrt q$ on some words (Section~\ref{app:computer}).
\item \emph{Renormalization.} We find no renormalization of the family commuting with the self-similarity of $T_G$: on five zooms
and about fifteen cell ends, no coarser panel $m'$ matches the zoomed region to order $o(\alpha^2)$, the two ends of one cell asking
for different $m'$. This is a measurement (Section~\ref{app:computer}).
\end{enumerate}

\subsection*{Relation to other work}
The lattice angles $\alpha = \pi/n$, at which the right triangle is a lattice triangle \cite{Vee89, KS00}, are the panel endpoints $e
\in \{1, 2\}$ and are excluded here. Off them the extended Hecke group generated by the three matrices is non-discrete: by Hecke's
theorem \cite{Hec36}, the Hecke group at $\lambda \in (0, 2)$ is discrete only at $\lambda = 2\cos(\pi/q)$, $q \ge 3$ an integer, here only at
$e = 1$; so
there is no $\lambda$-continued-fraction theory to appeal to, and nothing in the proofs uses the group. At the lattice angles the matrices are in print. By Thurston's construction, a positive $\lambda$-eigenfunction of a
graph puts $\bigl(\begin{smallmatrix} 1 & \lambda \\ 0 & 1 \end{smallmatrix}\bigr) = [\Phi_S]$ in the Veech group of a translation
surface \cite[\S3]{Hoo13}, and $[\Phi_R]$, $[\Phi_T]$ are its products with $\bigl(\begin{smallmatrix} 0 & -1 \\ 1 & 0
\end{smallmatrix}\bigr)$ and $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$; the eigenfunction of a path, $\sin(j\pi/n)$, is a sine profile vanishing at both ends, a capped staircase
of cylinders \cite[\S4]{Hoo13}, \cite[Proposition~2.4]{Dav17}, and Veech's lattice for the doubled triangle is generated by the rotation by $\pi/n$ and a parabolic element
\cite[\S5]{Vee89}. These are
boundary values of the family treated here. The renormalizations of regular-polygon and Bouw--M\"oller surfaces \cite{SU11,
DPU19} act on the direction of a flow on one fixed surface. What is new here is the use of the matrices as an induction cocycle on
the gap vector of an interval exchange, in one direction, at every angle, with the cap.

For perpendicular trajectories in right triangles the level structure is in print: beams split at the levels \cite{CHK}, the pieces
crossing a level have widths bounded by sines \cite{GT96, ST01}, and on level $0$ the returning subintervals define a partially
defined interval exchange with exits \cite{Tro05}. Theorem~\ref{thm:P} is the exact form of this structure, with explicit pieces,
gates on a rotation orbit and a cap. Regions of parameter space on which a given word is realized, cut out by explicit trigonometric
functions, are the orbit tiles of \cite{HS09}; the panel-$m$ region of a limit cell is their analogue for perpendicular launches, and
thresholds in the acute angle for orbit types in right triangles occur in \cite[Theorem~2]{GZ03}.

On the limit side, $T_G$ is studied in \cite{TGI, TGII, TGIII, TGIV}, and \cite{FPC} lifts its non-degenerate finite points to
finite partitions from some panel on; \cite{GLN} writes the angle equations of a continued-fraction class as matrix products. At the first
scale that class is the class of (B3), and for $m$ large the root of the gluing equation is the angle of \cite{FPC} and the root of the
equation of \cite{GLN} (Proposition~\ref{prop:fpcroot}). How the positions of the cells, as opposed to their words, deform from
$T_G$ to a finite panel is the subject of \cite{Def}, where the same matrices, conjugated by a fixed matrix and for $R$, $T$ multiplied by $e^{i\alpha}$, move the cells.

\subsection*{Organisation}
Section~\ref{sec:setting} sets up the unfolding, the windows and the pairs of levels. Section~\ref{sec:stair} is the capped
staircase exchange of a pair. Section~\ref{sec:cocycle} defines the limit map and its cells, then gives the three inductions and their cocycle on the gaps, Section~\ref{sec:cells} the exact cells, and
Section~\ref{sec:partner} treats $(\frac14, \frac12)$; these three use the exchange only at pair $0$. Section~\ref{sec:spine} is the spine,
stated for every pair, Section~\ref{sec:chain} assembles the chain of pairs (Theorem~\ref{thm:P}), and Section~\ref{sec:limit} proves the limit
statements of Theorem~B and their areas (Corollary~\ref{cor:beyond}, with the computation in $T_G$ in Appendix~\ref{app:areas}). Section~\ref{sec:examples}
works examples. The exact count of the staying cells at a fixed angle, by the windows of Section~\ref{sec:setting} and their
common top on each pair, is in \cite{CNT}.

\section{The setting}\label{sec:setting}

\subsection*{The unfolding}
We use the unfolding of \cite[\S3]{FPA}, recalled in \cite[\S2]{FPC}. Unfold $T$ across the hypotenuse and the leg $L_2$ only; the
copies of $T$ fill the sectors $[j\alpha, (j + 1)\alpha]$ about the acute vertex $O$, and the copies of $L_1$ are the segments
$S_k$, tangent at distance $\cot\alpha$ from $O$ to the circle of radius $\cot\alpha$, with offsets $t \in [-1, 1]$. A trajectory
leaving $L_1$ perpendicularly at height $s \in (0, 1)$ is a straight billiard trajectory in this polygon, and it returns to $L_1$
perpendicularly exactly when it hits some $S_k$ perpendicularly. Along it the \emph{moment} $p$ (the signed distance of the line
from $O$) is constant between hits, $p_0 = s$, and at the $\nu$-th hit, with incidence $\psi_\nu$,
\begin{equation}\label{eq:recursion}
p_\nu = -p_{\nu - 1} + 2\cot\alpha\,\sin\psi_\nu, \qquad t_\nu = \frac{p_\nu - p_{\nu - 1}}{2\cos\psi_\nu}.
\end{equation}
Writing every side step as $\pm(m + \delta)$, $\delta \in \Z$, every incidence has the form $\psi = k_0\pi + (k_1 e + k_2)\alpha$
with $k_0, k_2$ even \cite[\S3]{FPC}; we call $k_1 e + k_2$ the \emph{label} of the hit and $|k_1|$ its \emph{level}.

\begin{lemma}[Windows]\label{lem:window}
Let a hit have label $\ell$ with $\cos(\ell\alpha) > 0$, and put $c_\ell := 2\cos\alpha\, U_\ell = U_{\ell + 1} + U_{\ell - 1}$.
Then $|t_\nu| < 1$ if and only if $p_{\nu - 1} \in (U_{\ell - 1}, U_{\ell + 1})$, and then $p_\nu = c_\ell - p_{\nu - 1}$, which lies
in the same window.
\end{lemma}

\begin{proof}
$2\cot\alpha\sin(\ell\alpha) = c_\ell$, so $p_\nu = c_\ell - p_{\nu - 1}$ and $t_\nu = (c_\ell - 2p_{\nu - 1})/(2\cos\ell\alpha)$.
Since $U_{\ell \pm 1} = \cos\alpha\, U_\ell \pm \cos(\ell\alpha)$, the condition $|t_\nu| < 1$ reads $U_{\ell - 1} < p_{\nu - 1} <
U_{\ell + 1}$, and the reflection $p \mapsto c_\ell - p$ maps this window onto itself.
\end{proof}

So a trajectory is a sequence of reflections in windows; the step at a hit continues in the direction of the sign of the moment. Figure~\ref{fig:unfold} shows the unfolding and two windows.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_unfold.pdf}
\caption{Left: the unfolding at $m = 3$, $e = 1.4$, about the acute vertex $O$: the rays $j\alpha$, the circle of radius $\cot\alpha$
and the copies $S_0, \dots, S_5$ of $L_1$ tangent to it; the trajectory launched perpendicularly from $S_0$ at height $s = 0.62$ meets
$S_3$ and then $S_5$ (its first two hits; the copies continue on a branched cover, as $2m + e$ is not an integer). Right: the moment
axis with the window $(U_{\ell - 1}, U_{\ell + 1})$ of each hit's label, centre $c_\ell/2$ marked, and the reflection $p \mapsto c_\ell - p$
of Lemma~\ref{lem:window}; the labels are $e$ and $2$, those of pair $0$.}\label{fig:unfold}
\end{figure}
A label is \emph{admissible} if $\ell\alpha < \pi/2$, i.e.\ $\ell < m + e/2$: past $\pi/2$ the window rule fails, because $U$ is no
longer increasing across the window. We shall use the sign rule
\begin{equation}\label{eq:sign}
U_x - U_{x'} = \frac{2\cos\bigl(\frac{x + x'}{2}\alpha\bigr)\sin\bigl(\frac{x - x'}{2}\alpha\bigr)}{\sin\alpha},
\end{equation}
by which the sign of every difference of $U$'s used below is the sign of one cosine.

\emph{Return.} The trajectory from $s$ returns to $L_1$ for every $s$ off a closed null set: for almost every $s$ \cite{CHK},
with an exceptional set of lower box dimension at most $\frac12$ whose complement is open and dense \cite[Theorem~4.1 and the remark after it, Corollary~4.2]{ST01}
when $\alpha/\pi \notin \Q$, for every non-singular $s$ when $\alpha/\pi \in \Q$ \cite{Bos92, VGS92}. All statements below
concern returning launches.
For $e \in (1, 2)$ the staying launches above $U_{e - 1}$ in fact return off a finite set \cite{CNT}; nothing below
uses this.

\subsection*{Pairs of levels and gates}
\emph{A reader's map.} The pairs below, and the pair system of Section~\ref{sec:stair}, are set up for every pair $M$ because
Theorem~A is a statement about all of them. Sections~\ref{sec:cocycle}--\ref{sec:partner} use only pair $0$, where the system is
case~II of Definition~\ref{def:pair} with $k_0 \in \{0, 1\}$ (Corollary~\ref{cor:panel}); a reader interested in the panels and in
Theorem~B can read this section and Section~\ref{sec:stair} with $M = 0$ throughout and skip case~I. The general pair returns in
Section~\ref{sec:spine}, whose spine is stated for every pair, and in Section~\ref{sec:chain}, which assembles the pairs into
Theorem~A\textup{(A1)}; case~I is used only in \textup{(P3)} of Theorem~\ref{thm:P}.

Write $r(y)$ for the representative of $y \bmod 2$ in $(-1, 1)$. Along a trajectory, a \emph{visit to pair $M$} is a maximal run
of hits at levels $M$ and $M + 1$. In a visit the direction in which a hit stays in the pair is constant, $\sigma = \pm 1$, and we
use the \emph{signed label} $\sigma(k_1 e + k_2)$, again written $\ell$. The \emph{gates} of pair $M$ are
\[ a_M := -r(Me), \qquad b_M := r((M + 1)e) = -a_{M + 1}, \]
so that $M \mapsto a_M$ is the orbit of the rotation by $-e$ on $\R/2\Z$. We call $e$ \emph{generic} if $Me, (M + 1)e \notin 1 + 2\Z$
and $(2M + 1)e \notin \Z$ at every pair visited; this excludes a countable set.

\begin{lemma}[Gates]\label{lem:gate}
In a visit to pair $M$ every signed label lies in $(a_M + 2\N) \cup (b_M + 2\N)$, those at level $M$ in the first set and those at
level $M + 1$ in the second. The visit enters at $\ell = a_M$ from pair $M - 1$ or at $\ell = b_M$ from pair $M + 1$, and it ends at
the first non-positive moment, which lies in the window of $a_M$ \textup{(}and passes to pair $M - 1$ with $p \mapsto -p$\textup{)}
or of $b_M$ \textup{(}and passes to pair $M + 1$ with $p \mapsto -p$\textup{)}. For $M = 0$ an exit through $a_0 = 0$ is the
return to the leg.
\end{lemma}

\begin{proof}
In a visit with $M \ge 1$ the hits at level $M$ have $k_1 = \kappa M$ and those at level $M + 1$ have $k_1 = -\kappa(M + 1)$ for one
$\kappa = \pm 1$, since staying requires the step sign $-\kappa$ both ways; so $\sigma$ is constant, and the signed labels are
$\equiv -Me$, resp.\ $\equiv (M + 1)e \pmod 2$. A non-positive moment and the positive moment it was reflected from lie in one
window (Lemma~\ref{lem:window}), which therefore contains $0$: its centre has $|\ell| < 1$, and each class mod $2$ has exactly one
representative there, the gate. A window centred at $\ell \le -1$ contains no positive moment, so no label of the visit lies below
its gate, and the entry label of a visit is the exit gate of the previous one. At the shared level the two pairs stay in opposite
directions, so $\sigma$ changes sign across a gate and $b_M = -a_{M + 1}$. For $M = 0$ both directions stay from level $0$, but a
non-positive moment at level $0$ lies in the window of $\ell = 0$, and $c_0 = 0$ makes that hit perpendicular: the return.
\end{proof}

Order the two gates of a pair as $(a, b)$ --- the oriented pair --- so that $d^* := (b - a) \bmod 2 \in (1, 2)$; exactly one order
works for generic $e$. Put $b^* := a + d^*$ and
\[ k_M := \tfrac12(a + b^* - e), \qquad H_c(M) := \bigl\lfloor \tfrac12(m - k_M - 1)\bigr\rfloor, \qquad \Hmax(M) := \bigl\lfloor
\tfrac12(m - k_M - 2)\bigr\rfloor. \]
At pair $0$ the oriented pair is $(0, e - 2)$ for $e > 1$ and $(e, 0)$ for $e < 1$.

\begin{lemma}[Integrality]\label{lem:integral}
$k_M \in \{-1, 0, 1\}$. The labels $a + 2j$ and $b^* + 2j$ are admissible if and only if $k_M + 2j \le m$, resp.\ $k_M + 2j + 1 \le
m$.
\end{lemma}

\begin{proof}
$a + b \equiv -Me + (M + 1)e = e$ and $b^* \equiv b \pmod 2$, so $k_M \in \Z$. From $a + b^* = 2k_M + e$ and $b^* = a + d^*$,
\[ a = k_M + \tfrac e2 - \tfrac{d^*}2, \qquad b^* = k_M + \tfrac e2 + \tfrac{d^*}2, \qquad \tfrac{d^*}2 \in (\tfrac12, 1). \]
So $k_M = a + \frac12(d^* - e) \in (-\frac32, 2)$, since $|a| < 1$ and $e \in (0, 2)$: $k_M \in \{-1, 0, 1\}$. With $\pi/2 = (m +
\frac e2)\alpha$, the label $a + 2j$ is admissible iff $k_M + 2j < m + \frac{d^*}2$, and as $k_M + 2j$ and $m$ are integers and
$\frac{d^*}2 \in (\frac12, 1)$ this is $k_M + 2j \le m$; the label $b^* + 2j$ is admissible iff $k_M + 2j < m - \frac{d^*}2$, i.e.\
$k_M + 2j \le m - 1$.
\end{proof}

\emph{Coordinates.} Table~\ref{tab:coords} lists the coordinates used for the angle and for the launch.
\begin{table}[ht]
\centering\small
\caption{Coordinates for the angle (top) and the launch (bottom).}\label{tab:coords}
\begin{tabular}{l>{\raggedright\arraybackslash}p{0.5\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}}
symbol & definition & where \\ \hline
$m$, $e$ & $\alpha = \pi/(2m + e)$, $m = a_1 \in \N$, $e \in (0, 2)$ & throughout \\
$G$ & $G = e/2$, the parameter of $T_G$ & limit statements \\
$G^*$, $\xi$ & class point, $G^* = 1/(2\xi)$, $\xi = [1; c_1, \dots, c_n]$ & (B3), Section~\ref{ssec:lift} \\
$X$, $\hat\theta$ & $X = 1/(2 - e)$, $\hat\theta = X - 1$ (chart above $\frac12$) & \S\ref{sub:limitmap}, Appendices \\
$\lambda$ & $2\cos\alpha$ & Sections~\ref{sec:cocycle}--\ref{sec:chain} \\
$N$, $x$ & $N = \pi/\alpha = 2m + e$; the index $x$ of $\rho = \rho_x = U_{x + 1}/U_x$ & Sections~\ref{sec:cocycle}--\ref{sec:spine} \\
$\kappa_0(e)$, $\kappa^*(e)$ & panel profile ratios above and below $\frac12$ & Sections~\ref{sec:cocycle}--\ref{sec:partner}, \ref{ssec:lift} \\ \hline
$s$ & launch height on $L_1$; in $T_G$ the launch is $(0, s/2)$ & throughout \\
$p$ & the moment, $p_0 = s$ & Sections~\ref{sec:setting}--\ref{sec:stair} \\
$v$ & $v = (s - e + 1)/(2 - e)$ (chart above $\frac12$) & \S\ref{sub:limitmap}, Appendices \\
$y$ & staircase coordinate: $y = U_{e + 1} - s$ above $\frac12$, $y = s + o$ below & Sections~\ref{sec:stair}--\ref{sec:partner} \\
 & (the second coordinate of $T_G$ in \S\ref{sub:limitmap}; $\hat\theta$ in Appendix~\ref{app:areas}) &
\end{tabular}
\end{table}

\section{The capped staircase}\label{sec:stair}

By Lemma~\ref{lem:gate} a visit to pair $M$ is a run of the following system with $(a, b)$ the oriented pair of gates.

\begin{definition}[The pair system]\label{def:pair}
Let $a, b \in (-1, 1)$ with $d^* := (b - a) \bmod 2 \in (1, 2)$, and $b^* := a + d^*$. A \emph{state} is a moment $p$ together with
the window it was last reflected in. The system $\mathcal W(a, b)$ reflects alternately in windows of the lattices $a + 2\N$ and $b +
2\N$ (the window of the other lattice containing $p$) and stops at the first non-positive moment fed to a reflection, the
\emph{exit}; by Lemma~\ref{lem:gate} this happens in the window of $a$ or of $b$, an exit \emph{at} $a$ or $b$. An
\emph{arrival at $a$} is a state $p > 0$ just reflected in the window of $a$; an \emph{entry at $b$} is a moment $p$ handed over
by the neighbouring pair, read as just reflected in the window of $b$. Put
\[ A_h := U_{a + 2h + 1}, \quad B_h := U_{b^* + 2h + 1}, \quad g_h := A_h - B_{h - 1}, \quad f_h := B_h - A_h, \quad L_h := g_h +
f_h, \]
the windows $E_h := (A_{h - 1}, A_h)$ \textup{(}label $a + 2h$\textup{)} and $O_h := (B_{h - 1}, B_h)$ \textup{(}label $b^* +
2h$\textup{)}, the \emph{levels} $\Lambda_h := [0, L_h)$, and for $q \in O_h$ the coordinate $y := q - B_{h - 1} \in \Lambda_h$.
Case I is $b > a$ (then $b^* = b$, and we put $\delta := U_{1 - b}$); case II is $b < a$ (then $b^* = b + 2$).
\end{definition}

\begin{lemma}[Profile and validity]\label{lem:profile}
With $\phi := \frac12(a + b^*)\alpha$,
\[ g_h = \kappa_g\cos(\phi + 2h\alpha), \quad f_h = \kappa_f\cos(\phi + (2h + 1)\alpha), \qquad \kappa_g = \frac{2\sin((1 -
\frac{d^*}2)\alpha)}{\sin\alpha}, \quad \kappa_f = \frac{2\sin(\frac{d^*}2\alpha)}{\sin\alpha}, \]
and $\kappa_g, \kappa_f > 0$. If the label $a + 2h + 2$ is admissible then $f_h \ge g_{h + 1}$.
\end{lemma}

\begin{proof}
The two formulas are \eqref{eq:sign} with $\frac12(x + x') = \frac12(a + b^*) + 2h$, $\frac12(x - x') = 1 - \frac{d^*}2$ for $g_h$,
and $\frac12(x + x') = \frac12(a + b^*) + 2h + 1$, $\frac12(x - x') = \frac{d^*}2$ for $f_h$; $d^* \in (1, 2)$ makes both
$\kappa$'s positive. Put $\vartheta := (a + 2h + 2)\alpha$ and $\delta' := (d^* - 1)\alpha \in (0, \alpha)$. Then $b^* + 2h + 1 = a +
2h + 2 + (d^* - 1)$ and $U_{a + 2h + 1} + U_{a + 2h + 3} = 2\cos\alpha\, U_{a + 2h + 2}$, so
\[ f_h - g_{h + 1} = 2U_{b^* + 2h + 1} - 2\cos\alpha\,U_{a + 2h + 2} = \frac{2}{\sin\alpha}\bigl[\sin\vartheta\,(\cos\delta' -
\cos\alpha) + \cos\vartheta\,\sin\delta'\bigr], \]
and both terms are $\ge 0$ when $\vartheta \le \pi/2$.
\end{proof}

\begin{proposition}[The staircase exchange]\label{prop:stair}
Suppose that every window $\mathcal W(a, b)$ reflects in is admissible, and $g_h \ge 0$ at the levels visited. A state $q \in O_h$, at
coordinate $y$, moves by one \emph{token} --- a reflection in the $E$-window containing $q$, then in the $O$-window containing the
result --- as follows:
\begin{itemize}
\item[$\sD$:] $y \in [0, g_h)$: to $\Lambda_{h - 1}$ at $y + f_{h - 1} - g_h$;
\item[$\sU$:] $y \in [g_h, g_h + g_{h + 1})$: to $\Lambda_{h + 1}$ at $y - g_h + f_{h + 1}$;
\item[$\sZ$:] $y \in [g_h + g_{h + 1}, L_h)$: to $\Lambda_h$ at $y - g_h - g_{h + 1}$,
\end{itemize}
except that at $h = 0$ a $\sD$ is replaced by the bottom rules below. The landing zones tile $\Lambda_h$: the $\sZ$-landings fill
$[0, f_h - g_{h + 1})$, the $\sD$-landings from level $h + 1$ the next $g_{h + 1}$, the $\sU$-landings from level $h - 1$ the top
$g_h$. The \emph{bottom rules} are \textup{(}case~I is needed only for pairs $M \ge 1$, in Section~\ref{sec:chain}\textup{)}:
\begin{itemize}
\item[I.] \textup{(}$b > a$\textup{)} An arrival at $a$ launches at $y = B_0 - p$; an entry at $b$ launches at $y = p + \delta$;
a level-$0$ state with $y \le \delta$ exits at $b$ with value $y - \delta$; a level-$0$ $\sD$ gives $r = c_a - (y - \delta)$, which exits
at $a$ if $r \le 0$ and is an arrival at $a$ otherwise.
\item[II.] \textup{(}$b < a$\textup{)} An arrival at $a$ with $p > B_{-1}$ launches at $y = B_0 - p$; with $p < B_{-1}$ it is
reflected in the window of $b$, below $\Lambda_0$, to $q = c_b - p$, which exits at $b$ if $q \le 0$ and otherwise re-arrives at
$a$ with $p + \tau$, $\tau := c_a - c_b > 0$. An entry at $b$ gives $r = c_a - p$, which exits at $a$ if $r \le 0$ and is an arrival
at $a$ otherwise; a level-$0$ $\sD$ gives $r = c_a - (y + B_{-1})$, with the same rule.
\end{itemize}
In case II the re-arrival loop ends after at most $\lceil B_{-1}/\tau\rceil$ passes.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:window} each reflection is $p \mapsto c_\ell - p$ inside its window. Let $q \in O_h$. If $y < g_h$, then $q \in
(B_{h - 1}, A_h) \subset E_h$ and $r = A_{h - 1} + A_h - q \in (A_{h - 1}, A_{h - 1} + g_h)$; since $A_{h - 1} + g_h \le A_{h - 1} +
f_{h - 1} = B_{h - 1}$ (Lemma~\ref{lem:profile}, as the label $a + 2h$ of $E_h$ is admissible), $r \in O_{h - 1}$, and $q' = B_{h - 2} +
B_{h - 1} - r$ has coordinate $y + f_{h - 1} - g_h$. If $y \ge g_h$, then $q \in [A_h, B_h) \subset E_{h + 1}$ and $r = A_h + A_{h +
1} - q \in (A_h + g_{h + 1}, A_{h + 1}]$; $r > B_h$ exactly when $y < g_h + g_{h + 1}$, and then $r \in O_{h + 1}$ ($\sU$); otherwise $r
\in O_h$ ($\sZ$), since $A_h + g_{h + 1} \ge B_{h - 1}$. The landing coordinates are the same arithmetic, and the tiling is the
list of the three landing intervals. Every moment fed to a reflection at a level $h \ge 1$ lies in some $O_{h'}$ or $E_{h'}$ with
$h' \ge 1$ and is positive; by Lemma~\ref{lem:gate} a non-positive moment occurs only in the two gate windows, $E_0$ and the window
of $b$ --- which is $O_0$ in case I ($B_{-1} = U_{b - 1} < 0$) and the window $(B_{-2}, B_{-1})$ below $\Lambda_0$ in case II
($B_{-1} = U_{b + 1} > 0$, and $B_{-1} < A_0$ as $b < a$). The bottom rules are the reflections in these two windows written in
the coordinate $y$: for instance in case I an entry $p$ at $b$ is a point of $O_0$, so $y = p - B_{-1} = p + \delta$, and a level-$0$
state is non-positive exactly when $y \le -B_{-1} = \delta$. Each pass of the case-II loop raises $p$ by $\tau = c_a - c_b > 0$
(as $a > b$), so it leaves $(0, B_{-1})$ within $\lceil B_{-1}/\tau\rceil$ passes.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_stair.pdf}
\caption{The staircase exchange of Proposition~\ref{prop:stair} for pair $0$ at the panel $m = 8$, $e = 1.4$
(Corollary~\ref{cor:panel}(i)), to scale. Each level $\Lambda_h = [0, L_h)$ is drawn twice: above, its pieces $\sD$, $\sU$, $\sZ$;
below, its landing zones, labelled by the token that lands there. Each arrow sends a piece to its landing zone, of the same length.
The top $g_0$ of $\Lambda_0$ is the launch zone, filled by launches from the leg, and a level-$0$ $\sD$ returns to the leg. As $m - k_0 = 8$ is even, the
cap $H_c = 3$ has $g_4 = 0$ and no $\sU$ (Proposition~\ref{prop:cap}(3)); for odd $m - k_0$ the cap level is a single $\sD$
piece.}\label{fig:stair}
\end{figure}

Figure~\ref{fig:stair} draws the exchange at a panel. Integrality makes the hypotheses of Proposition~\ref{prop:stair} automatic and closes the staircase at a finite height.

\begin{proposition}[The cap]\label{prop:cap}
Let $m \ge 3$, $e$ generic, and $k := k_M$, $H_c := H_c(M)$ for the oriented pair $(a, b)$ of pair $M$.
\begin{enumerate}
\item For $-1 \le h \le H_c + 1$: $g_h \gtreqless 0$ according as $k + 2h \lesseqgtr m$, and $f_h \gtreqless 0$ according as $k + 2h + 1
\lesseqgtr m$.
\item Every orbit of $\mathcal W(a, b)$ stays at levels $h \le H_c$ and reflects only in admissible windows; so it is the staircase
exchange of Proposition~\ref{prop:stair}.
\item Level $H_c$ is a reflecting \emph{cap}: $f_{H_c} = 0$ \textup{(}the level is all $\sD$\textup{)} if $m - k$ is odd, and
$g_{H_c + 1} = 0$ \textup{(}it has no $\sU$\textup{)} if $m - k$ is even.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By Lemma~\ref{lem:integral}'s proof $\phi = (k + \frac e2)\alpha$, while $\frac\pi2 = (m + \frac e2)\alpha$. So $\phi + 2h\alpha
\gtreqless \frac\pi2$ according as $k + 2h \gtreqless m$, and similarly for $\phi + (2h + 1)\alpha$. Moreover $k + \frac e2 >
-\frac12$: for $k \ge 0$ trivially, and $k = -1$ means $\frac e2 = a + \frac{d^*}2 + 1 > \frac12$. So at $h \ge -1$ the angles
exceed $(-\frac12 - 2)\alpha > -\frac\pi2$ ($m \ge 3$), and at $h \le H_c + 1$ they are at most $(k + 2H_c + 3 + \frac e2)\alpha \le
\frac\pi2 + 2\alpha < \frac{3\pi}2$, as $k + 2H_c \le m - 1$. The signs are therefore those of the cosines, and
Lemma~\ref{lem:profile} gives (1).

(2) We show by induction on the number of moves that every state lies at a level $h$ with $k + 2h + 1 \le m$, so that its own
window $O_h$, of label $b^* + 2h$, is admissible (Lemma~\ref{lem:integral}). At level $0$, $k + 1 \le 2 < m$. From level $h$: if
$k + 2h + 1 = m$ then $f_h = 0$ by (1), $\Lambda_h = [0, g_h)$ is the $\sD$ piece, and $\sD$ uses $E_h$, admissible as $k + 2h \le m$,
and lands at $h - 1$. If $k + 2h + 2 \le m$ then $E_{h + 1}$ is admissible, so all three tokens are, and $g_h \ge 0$ by (1); a
$\sU$ needs $y \in [g_h, g_h + g_{h + 1})$, which is non-empty only if $g_{h + 1} > 0$, i.e.\ $k + 2(h + 1) + 1 \le m$ --- the
invariant at the new level. The bottom rules reflect only in the gate windows \textup{(}labels in $(-1, 1)$\textup{)}, in $E_0$ and in
$O_0$ (label $b^*$, admissible as $k + 1 \le m$). So the hypotheses of Proposition~\ref{prop:stair} hold along every orbit, and $h
\le H_c$ throughout.

(3) At $h = H_c$ the two parities of $m - k$ give $k + 2H_c + 1 = m$, i.e.\ $f_{H_c} = 0$, resp.\ $k + 2H_c + 2 = m$, i.e.\ $g_{H_c
+ 1} = 0$, by (1).
\end{proof}

\begin{remark}[Why the cap closes at every pair]
At the panel the cap comes from the integrality of $m$; at a pair it comes from the integrality of $k_M$, i.e.\ from $a_M + b_M
\equiv e \pmod 2$, which holds because the gates are generated by the rotation by $e$ (Lemma~\ref{lem:gate}). For a pair system
whose gates are not so related the cap can leak: at $m = 3$, $e = 1.2$, with gates $0$ and $-0.1$, some launches meet a window of label
$3.9 > m + \frac e2$, which is not admissible. As $\alpha \to 0$ the profile of
Lemma~\ref{lem:profile} becomes affine in $h$ and the cap disappears.
\end{remark}

\begin{corollary}[The panel exchanges]\label{cor:panel}
\textup{(i)} For $e \in (1, 2)$ the oriented pair $0$ is $(0, e - 2)$: case II, $b^* = e$, $k_0 = 0$, $A_h = U_{2h + 1}$, $B_h = U_{e
+ 2h + 1}$. The leg launch $s$ is an arrival at $a = 0$ with $p = s$. Launches $s \in (U_{e - 1}, 1)$ enter the staircase at $y = B_0 - s
\in (f_0, L_0)$, the top $g_0$ of $\Lambda_0$; launches $s < U_{e - 1}$ leave pair $0$ at once; and since $c_0 = 0$, every
level-$0$ $\sD$ returns to the leg. The cap is $H_c = \lfloor (m - 1)/2\rfloor$: a token word that takes a $\sZ$ at level $H$ needs $m \ge
2H + 2$.
\textup{(ii)} For $e \in (\frac12, 1)$ the oriented pair $0$ is $(e, 0)$: case II, $b^* = 2$, $k_0 = 1$; the leg launch is an
entry at $b = 0$ with $p = s$, and a $\sZ$ at level $H$ needs $m \ge 2H + 3$ (Section~\ref{sec:partner}).
\end{corollary}

\begin{proof}
Substitute pair $0$'s gates $a_0 = 0$, $b_0 = r(e)$ in Definition~\ref{def:pair} and Propositions~\ref{prop:stair}--\ref{prop:cap}.
For (i), $B_{-1} = U_{e - 1} > 0$, $A_0 = U_1 = 1$, and $y = B_0 - s$ runs over $(B_0 - 1, B_0 - B_{-1}) = (f_0, L_0)$, of length
$g_0 = 1 - U_{e - 1}$; a launch $s < B_{-1}$ meets the window of $b$ and leaves at once (case II), and a level-$0$ $\sD$ gives $r =
c_0 - q = -q < 0$, an exit at $a = 0$, which is the return (Lemma~\ref{lem:gate}). A $\sZ$ at level $H$ needs $k + 2H + 2 \le m$ by the
proof of Proposition~\ref{prop:cap}(2), which is $m \ge 2H + 2$ for $k = 0$ and $m \ge 2H + 3$ for $k = 1$.
\end{proof}

\section{Three inductions and their cocycle}\label{sec:cocycle}

We work with one staircase exchange as in Proposition~\ref{prop:stair}, on levels $\Lambda_h = [0, g_h + f_h)$, with the gaps as
parameters. A \emph{gap vector} $\gamma = (g_h, f_h)_h$ is \emph{valid} if $g_h \ge 0$ and $f_h \ge g_{h + 1}$ at the levels in play.
Launches are the points of the \emph{launch zone} $(f_0, L_0)$, the top $g_0$ of $\Lambda_0$ (Corollary~\ref{cor:panel}); a
\emph{token word} is the sequence of tokens $\sD, \sU, \sZ$ of a launch up to its first $\sD$ at level $0$, which we write $\sF$ (the close).
The \emph{launch set} of a token word at $\gamma$ is the set of launches with that word; it is an interval, since every token is a
translation.

\subsection{The limit map}\label{sub:limitmap}
Theorem~A and Section~\ref{sec:stair} use nothing from this subsection. It collects what the statements about limit cells
(Theorem~B, Lemmas~\ref{lem:words} and~\ref{lem:jaffine}, Corollary~\ref{cor:beyond}, Appendices~\ref{app:tokens} and~\ref{app:areas}) take
from \cite{TGI, TGIII, TGIV, FPC}: the objects are defined in full, and the results used are quoted as \textup{(L1)}--\textup{(L5)}.

\emph{The map.} Fix $G \in (0, 1)$ and put $\langle z \rangle := z - \lfloor z + \frac12 \rfloor$. The \emph{limit map}
\cite[Definition~2.1]{TGI} is $T_G : \Z \times \R \to \Z \times \R$,
\[ T_G(\mu, y) := (\mu', y'), \qquad \mu' := \mu + \sgn y, \qquad y' := 2\langle y - \mu' G \rangle - y, \]
with $\sgn 0 := -1$. Its \emph{leg} is the set of launches $(0, s/2)$, $s \in (0, 1)$, and its \emph{fold} the set of $(\mu, y)$ with
$T_G(\mu, y) = (-\mu - \sgn y, y)$. The \emph{itinerary} of a launch is the sequence $(\sgn y_\nu, n_\nu)$, $n_\nu := \lfloor y_\nu -
\mu_{\nu + 1}G + \frac12 \rfloor$, up to its first visit to the fold; a \emph{cell} of $T_G$ is a maximal open interval of launches $s$ that
reach the fold with one itinerary, and it \emph{stays} if $|\mu_\nu| \le 1$ along it, and otherwise \emph{climbs} \cite[Definition~2.3]{TGI}.

\emph{The unfolded orbit.} In the labels of the unfolding, $T_G$ is the recursion \eqref{eq:recursion} at $\alpha = 0$. Put $e := 2G$.
A state is $(k_1, k_2, p) \in \Z \times 2\Z \times \R$, and the launch is $(0, 0, s)$. From $(k_1, k_2, p)$ with $p \ne 0$ put $g :=
\sgn p$, $k_1' := -k_1 + g$ and $k_2' := -k_2 - 2g\delta$, for the integer $\delta$ with $t' := -p + k_1'e + k_2' \in (-1, 1)$; the next
state is $(k_1', k_2', p')$ with $p' := -p + 2(k_1'e + k_2')$, so the moment is reflected in the point of $k_1'e + 2\Z$ nearest to it.
The orbit \emph{closes} at the first state with $k_1 = k_2 = 0$, and its cells are defined as for $T_G$, with the step word $(g, \delta)$ as
the itinerary \cite[Definition~2.4]{TGI}. This is the \emph{limit calculus} of \cite[Definition~3.1]{FPC}, and we use that name too.
\begin{enumerate}
\item[(L1)] \cite[Lemma~2.5]{TGI}, \cite[Proposition~3.4]{FPC}: off the cut sets \textup{(}the launches at which some constraint is tight, finitely many up to each hit\textup{)}, along the limit calculus from $(0, 0, s)$ and the
$T_G$-orbit of $(0, s/2)$, $\mu_\nu = (-1)^{\nu + 1}k_{1, \nu}$, $y_\nu = (-1)^\nu p_\nu/2$ and $k_{2, \nu + 1} = (-1)^\nu\, 2n_\nu$ up to
closure; the cut sets agree, and the limit trajectory closes at hit $\ell$ if and only if the $T_G$-orbit first reaches the fold at
step $\ell - 1$. Hence the cells of the limit calculus at $e$ are the cells of $T_G$ at $G = e/2$, with the same itineraries read
through these identities.
\item[(L2)] \cite[Lemma~3.2]{FPC}: fix a step sequence all of whose steps are $\pm(m + \delta)$, $\delta \in \Z$. In panel $m$ each
constraint that realises it is affine in the launch height $s$, with coefficients analytic in $(e, \alpha^2)$ near $\alpha = 0$; at
$\alpha = 0$ it is the corresponding constraint of the limit calculus.
\end{enumerate}

\emph{The atlas.} The launches $(e, s)$ that reach the fold with one itinerary form open convex polygons whose sections $e = 2G$ are the
cells of $T_G$ \cite[Proposition~0(iii)]{TGI}; these polygons are the \emph{limit cells}, and a limit cell stays or climbs as its sections
do. Above $\frac12$ we use the chart \cite[\S2.1]{TGIV}
\[ X := \frac1{2 - e} \in (1, \infty), \quad v := \frac{s - e + 1}{2 - e}, \quad (e, s) = \bigl(2 - 1/X,\ 1 - (1 - v)/X\bigr), \]
in which the \emph{staying zone} $Z := \{\frac12 < G < 1,\ e - 1 < s < 1\}$ is $\{X > 1,\ 0 < v < 1\}$; we put $\hat\theta := X - 1$. The
\emph{base cell} $B$ is the quadrilateral with vertices $(e, s) = (1, 0), (\frac43, \frac13), (\frac32, 1), (\frac43, 1)$, that is $(X,
v) = (1, 0), (\frac32, 0), (2, 1), (\frac32, 1)$, and the three maps of \cite[\S2.2]{TGIV} are
\begin{gather*} S(e, s) = \Bigl(\frac{4 - e}{3 - e},\ \frac{2 - e + s}{3 - e}\Bigr), \qquad R(e, s) = \Bigl(\frac{3e - 2}{2e - 1},\ \frac{2e + s -
2}{2e - 1}\Bigr), \\ T(e, s) = \Bigl(\frac{e + 2}{e + 1},\ \frac{2 - s}{e + 1}\Bigr), \end{gather*}
projective, defined on $Z$, fibred over $G$ and affine on each fibre. On $\hat\theta$ they act by the matrices \cite[(2.1)]{TGIV}
\begin{equation}\label{eq:treemats}
S = \begin{pmatrix} 1 & 1 \\ 0 & 1 \end{pmatrix}, \qquad R = \begin{pmatrix} 1 & 0 \\ 2 & 1 \end{pmatrix}, \qquad T =
\begin{pmatrix} 1 & 1 \\ 2 & 1 \end{pmatrix},
\end{equation}
that is, $\hat\theta \mapsto \hat\theta + 1$, $\hat\theta/(1 + 2\hat\theta)$ and $(\hat\theta + 1)/(2\hat\theta + 1)$.
For a word $W = L_1 \cdots L_n$ over $\{S, R, T\}$ we write $W(B) := L_1(\cdots L_n(B))$. Below $\frac12$ we use the involution
$J(e, s) := (2 - e, e - s)$, which carries $\frac14 < G < \frac12$ to $\frac12 < G < \frac34$, and the two pieces $F := B \cap \{5e - 6 <
s < 2 - e\}$ and $F^* := B \cap \{2 - e < s < 5e - 6\}$ of $B$.
\begin{enumerate}
\item[(L3)] \cite[Theorem~2.6(i)]{TGIV}: every word $W$ over $\{S, R, T\}$ is defined on $B$, and $W \mapsto W(B)$ is a bijection onto
the limit cells inside $Z$; they all stay.
\item[(L4)] \cite[Theorem~2.6(iv)]{TGIV}: a staying limit cell $P$ inside $\frac14 < G < \frac12$ has $J(P)$ equal to exactly one of
(a) $W(B)$ with $W = USV$, $U \in \{R, T\}^*$ containing an odd number of $T$'s, $V$ any word; (b) $W(F)$ with $W \in \{R, T\}^*$
containing an even number of $T$'s; (c) $W(F^*)$ with $W \in \{R, T\}^*$ containing an odd number of $T$'s; and each of these is
$J(P)$ for a staying limit cell $P$ inside $\frac14 < G < \frac12$.
\item[(L5)] \cite[Theorem~1(iii)]{TGIII} at scale $K = -1$, with \cite[Corollary~3.7]{TGIII}: at $G^* = 1/(2\xi)$ with $\xi = [1; c_1,
\dots, c_n]$, $n$ odd, $c_1$ odd, $c_2, \dots, c_n$ even, in the expansion whose last digit is at least $2$, the leg of $T_G$ has exactly
$\frac12(1 + c_1 + c_3 + \dots + c_n)$ cells.
\end{enumerate}
Figure~\ref{fig:atlas} draws the cells of \textup{(L3)} and \textup{(L4)}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_atlas.pdf}
\caption{The staying limit cells of the first scale in $(e, s)$, $e = 2G$. Above $e = 1$ the tree cells $W(B)$ fill the staying zone
$Z$ \textup{(L3)}; those with $|W| \le 4$ are drawn, shaded by length, and the deeper ones fill the pale part of $Z$. Below, for
$\frac12 < e < 1$, the exit cell $u$ and the partner cells $C_\infty(p)$ with $|p| \le 3$ \textup{(}Lemma~\ref{lem:jaffine}\textup{)};
the involution $J$ carries $C_\infty(\emptyset)$ onto the piece $F$ of $B$. The white part of the strip holds the deeper partner
cells and the climbing launches; below $Z$ every launch climbs.}\label{fig:atlas}
\end{figure}

\subsection{Tree words}\label{sub:treewords}
A \emph{tree word} is a word $W = L_1 \cdots L_n$ over $\{S, R, T\}$; its \emph{height} is $H(W) := \#R + \#T$. The substitutions
below are what the maps $S$, $R$, $T$ of \S\ref{sub:limitmap} do to the token words of $T_G$'s staying launches above $\frac12$
\textup{(}Proposition~\ref{prop:tgtokens}(2), in Appendix~\ref{app:tokens}\textup{)}; here they are definitions, and
Theorem~\ref{thm:gap} makes them inductions at every finite angle. On token words let
\[ \sigma_S: \sU \mapsto \sU\sZ,\ \sD \mapsto \sD\sZ; \qquad \sigma_R: \sZ \mapsto \sU\sZ\sD; \qquad \sigma_T: \sU \mapsto \sU\sZ,\ \sD \mapsto \sZ\sD,\ \sZ \mapsto
\sU\sZ\sD,\ \sF \mapsto \sZ\sF, \]
all other letters fixed, and $\tau_S := \sZ\sigma_S$, $\tau_R := \sigma_R$, $\tau_T := \sZ\sigma_T$. The \emph{token word} of $W$ is
\[ \operatorname{tok} W := \tau_{L_1}\tau_{L_2}\cdots\tau_{L_n}(\sZ\sF). \]
Its top level is $H(W)$ and it takes a $\sZ$ there: $\tau_R$, $\tau_T$ raise the top by one, $\tau_S$ keeps it, and the top level, entered
by a $\sU$ whose landing lies in $\sU \cup \sZ$, carries a $\sZ$. In $T_G$ the cells of the staying zone above $\frac12$ are exactly the
cells $W(B)$ \textup{(L3)}, with these token words (Proposition~\ref{prop:tgtokens}, in Appendix~\ref{app:tokens}).
For a token word $t$ with levels $h_0 = 0, h_1, \dots$ let $\mathrm{letters}\,t$ be the label word $(1, 0)$, then for each token at
level $h$ the pair
\[ \sD: (0, 2h)(1, 2h - 2), \qquad \sU: (0, 2h + 2)(1, 2h + 2), \qquad \sZ: (0, 2h + 2)(1, 2h), \]
and $(0, 0)$ for $\sF$ (a label $k_1e + k_2$ is written $(k_1, k_2)$).

\begin{lemma}[Token words and words]\label{lem:words}
Let $e \in (1, 2)$ and $m \ge 3$. A launch $s$ at panel $m$ with $s \in (U_{e - 1}, 1)$ and token word $t$ in pair $0$ has the billiard
word $\mathrm{letters}\,t$; a launch $s \notin (U_{e - 1}, 1)$ has first label $(1, -2)$. The map $t \mapsto \mathrm{letters}\,t$ is
injective, and $\mathrm{letters}(\operatorname{tok} W)$ is the word of $W(B)$. So the panel-$m$ region of $W(B)$ at $e$ is the launch
set of $\operatorname{tok} W$, in the coordinate $y = B_0 - s$.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:panel}(i), a launch $s < U_{e - 1}$ reflects first in the window of $b = e - 2$ and leaves pair $0$, and a
launch $s \in (U_{e - 1}, 1)$ reflects first in $O_0$ (label $e$) and, by Propositions~\ref{prop:stair} and~\ref{prop:cap}, runs
through its tokens to its close, a level-$0$ $\sD$, which reflects in the window of $a = 0$ and returns. In Proposition~\ref{prop:stair}
a $\sD$ at level $h$ moves $q \in [B_{h - 1}, A_h) \subset E_h$ into $O_{h - 1}$, a $\sU$ moves $q \in [A_h, A_h + g_{h + 1}) \subset
E_{h + 1}$ into $O_{h + 1}$, and a $\sZ$ moves $q \in [A_h + g_{h + 1}, B_h) \subset E_{h + 1}$ into $O_h$; with the labels $2h$ of
$E_h$ and $e + 2h$ of $O_h$ this is the display. Injectivity: the first label of a token at level $h$ is $(0, 2h)$ for $\sD$ and $(0, 2h
+ 2)$ otherwise, and its second is $(1, 2h')$, $h'$ the next level; so from level $0$ the word fixes the tokens one by one. By
Proposition~\ref{prop:tgtokens}(1) the word of a $T_G$ launch with token word $t$ is $(1, 2h_0)$, then $(0, 2h_j + 2\varepsilon_j)(1,
2h_{j + 1})$ for each token before $\sF$, then $(0, 0)$, which is $\mathrm{letters}\,t$; by (3) the launches of $W(B)$ have $t =
\operatorname{tok} W$. The last sentence follows, $y = B_0 - s$ running over the launch zone (Corollary~\ref{cor:panel}(i)).
\end{proof}

\subsection{The three inductions}

\begin{theorem}[Linear gap maps]\label{thm:gap}
For a valid gap vector $\gamma$ define $\tilde\gamma = \Phi_L(\gamma)$ by
\begin{align*}
S:&\quad \tilde g_h = g_h, \quad \tilde f_h = f_h + g_h + g_{h + 1};\\
R:&\quad \tilde g_{h + 1} = f_h, \quad \tilde f_h = f_{h - 1} + f_h - g_h;\\
T:&\quad \tilde g_{h + 1} = f_h, \quad \tilde f_h = f_{h - 1} + f_h + g_h,
\end{align*}
where for $R$ and $T$, $f_{-1} := \tilde g_0$ is a free parameter with $\tilde g_0 \ge g_0$, and validity includes $f_{H + 1} \ge 0$
one level above the top $H$ of the words considered. Then for every token word $w$, the launch set of $\tau_L(w)$ at $\tilde\gamma$
is the image of the launch set of $w$ at $\gamma$ under a translation \textup{(}$L = S, R$\textup{)} or a reflection \textup{(}$L =
T$\textup{)}; in particular one is non-empty if and only if the other is.
\end{theorem}

\emph{The idea.} Each induction looks at the exchange with gaps $\tilde\gamma$ only on a sub-staircase $Y$, one interval per level, on
which its first return is again a staircase exchange. The induced gaps are sums and differences of the gaps of $\tilde\gamma$, because
every piece of a staircase exchange is cut by consecutive window ends; so the passage between $\gamma$ and $\tilde\gamma$ is linear and
invertible, and $\Phi_L$ is its inverse. Each token of the induced exchange is a block of $\tilde\gamma$'s tokens, which is why token words
change by the substitution $\tau_L$. Figure~\ref{fig:rstep} shows the case $R$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_rstep.pdf}
\caption{One step $R$ of Theorem~\ref{thm:gap}, at the panel $m = 8$, $e = 1.1$ as $\tilde\gamma$ and $\gamma = \Phi_R^{-1}(\tilde\gamma)$, to
scale, levels $0$--$2$. Each level $\tilde\Lambda_h$ of $\tilde\gamma$ is drawn with its pieces $\tilde\sD$, $\tilde\sU$, $\tilde\sZ$; below it, the
sub-interval $Y_h$ (the top $g_h$ of $\tilde\sD_h$ and $\tilde\sU_h$), split into the pieces $\sD_h$, $\sU_h$, $\sZ_h$ of $\gamma$. The first
return to $Y = \bigsqcup Y_h$ is the $\gamma$-exchange: a point of $\sD_h$ or $\sU_h$ returns after one token, and a point of $\sZ_0$
(the arrows) after the block $\tilde\sU\tilde\sZ\tilde\sD = \sigma_R(\sZ)$, landing in $Y_0$.}\label{fig:rstep}
\end{figure}

\begin{proof}
In each case we exhibit sub-intervals $Y_h \subset \tilde\Lambda_h$ and affine bijections $\psi_h: Y_h \to \Lambda_h$ such that the
first return of the $\tilde\gamma$-exchange to $Y = \bigsqcup Y_h$, read in blocks, is the $\gamma$-exchange under $\psi$, each source
token $X$ becoming the block $\sigma_L(X)$, and the launch zones and closes correspond. Write $\tilde \sD_h = [0, \tilde g_h)$,
$\tilde \sU_h = [\tilde g_h, \tilde g_h + \tilde g_{h + 1})$, $\tilde \sZ_h$ the rest of $\tilde\Lambda_h$.

$S$. $Y_h = [0, L_h)$, which is $\tilde \sZ$'s landing zone $[0, \tilde f_h - \tilde g_{h + 1})$, and $\psi = \mathrm{id}$. A point of
$\sD_h = \tilde \sD_h$ lands at $y + f_{h - 1} + g_{h - 1} \in [L_{h - 1}, L_{h - 1} + g_h) \subset \tilde \sZ_{h - 1}$ (as $f_{h - 1} \ge g_h$),
and $\tilde \sZ$ subtracts $g_{h - 1} + g_h$, giving the source $\sD$-landing: block $\sD\sZ$. A point of $\sU_h = \tilde \sU_h$ lands in the top
$g_{h + 1}$ of $\tilde\Lambda_{h + 1}$, inside $\tilde \sZ_{h + 1}$, and $\tilde \sZ$ gives the source $\sU$-landing: block $\sU\sZ$. A point of
$\sZ_h \subset \tilde \sZ_h$ takes one $\tilde \sZ$, onto the source $\sZ$-landing. The image launch zone $(f_0 + g_0 + g_1, L_0 + g_0 + g_1)$
lies in $\tilde \sZ_0$, and its $\tilde \sZ$ lands on $(f_0, L_0)$: the leading $\sZ$. A level-$0$ $\sD$ is the close on both sides.

$R$. $Y_h = [f_{h - 1} - g_h, f_{h - 1} + f_h)$, the top $g_h$ of $\tilde \sD_h$ together with $\tilde \sU_h$, and $\psi_h(y) = y - f_{h -
1} + g_h$. Source $\sD_h$ is the top $g_h$ of $\tilde \sD_h$: one $\tilde \sD$, adding $\tilde f_{h - 1} - \tilde g_h = f_{h - 2} - g_{h - 1}$,
lands on $\psi_{h - 1}^{-1}$ of the source $\sD$-landing. Source $\sU_h$ is the bottom $g_{h + 1}$ of $\tilde \sU_h$: one $\tilde \sU$ lands
on $\psi_{h + 1}^{-1}$ of the source $\sU$-landing. Source $\sZ_h$, the rest of $\tilde \sU_h$: $\tilde \sU$ lands in $[f_h + f_{h + 1}, 2f_h +
f_{h + 1} - g_{h + 1}) = \tilde \sZ_{h + 1}$, $\tilde \sZ$ takes it into $[0, f_h - g_{h + 1}) \subset \tilde \sD_{h + 1}$, and $\tilde \sD$
onto $\psi_h^{-1}$ of the source $\sZ$-landing: block $\sU\sZ\sD$, whose $\sD$ is at level $h + 1 \ge 1$. At $h = 0$ the top $g_0$ of $\tilde \sD_0
= [0, \tilde g_0)$ exists because $\tilde g_0 \ge g_0$; the source launch zone corresponds to the bottom $g_0$ of the image's, $(\tilde
f_0, \tilde f_0 + g_0)$, and a source close to an image close. Image launches above it begin with $\tilde \sZ_0$, while every
$\tau_R(w)$ begins with $\sD$ or $\sU$.

$T$. $Y_h = [f_{h - 1}, f_{h - 1} + L_h)$ and $\psi_h(y) = f_{h - 1} + L_h - y$, reversing. Source $\sD_h$ is the bottom $g_h$ of $\tilde
\sZ_h$: $\tilde \sZ$ subtracts $f_{h - 1} + f_h$, into $(0, g_h] \subset \tilde \sD_h$ (as $g_h \le f_{h - 1}$, and $g_0 \le \tilde g_0$),
and $\tilde \sD$, adding $f_{h - 2} + g_{h - 1}$, lands on $\psi_{h - 1}^{-1}$ of the source $\sD$-landing: block $\sZ\sD$. Source $\sU_h$ is the
top $g_{h + 1}$ of $\tilde \sU_h$ and source $\sZ_h$ the rest of $\tilde \sU_h$. A $\tilde \sU$ lands in the top $f_h$ of $\tilde\Lambda_{h +
1}$, inside $\tilde \sZ_{h + 1}$, and $\tilde \sZ$ takes it to $[g_{h + 1}, g_{h + 1} + f_h)$: the $\sU_h$ part lands on $[f_h, f_h + g_{h +
1}) = \psi_{h + 1}^{-1}$ of the source $\sU$-landing (block $\sU\sZ$), the $\sZ_h$ part on $[g_{h + 1}, f_h) \subset \tilde \sD_{h + 1}$, and
$\tilde \sD$, adding $f_{h - 1} + g_h$, takes it onto $\psi_h^{-1}$ of the source $\sZ$-landing (block $\sU\sZ\sD$). The image launch zone lies
in $\tilde \sZ_0$; its $\tilde \sZ$ lands on $(g_0, g_0 + \tilde g_0)$, whose top $g_0$ is $\psi_0^{-1}$ of the source launch zone: the
leading $\sZ$. The source close, a $\sD$ at level $0$, is the $\sD$ of a block $\sZ\sD$ at level $0$: $\sigma_T(\sF) = \sZ\sF$. The rest of the image
zone reads $\sZ\sF$, which is no $\tau_T(w)$.

In each case the first return to $Y$ is conjugate by $\psi$ to the source exchange, symbol $X$ to block $\sigma_L(X)$, with the
launch zones matched (after the leading $\sZ$ for $S$ and $T$); so the launch set of $\tau_L(w)$ is $\psi_0^{-1}$ of that of $w$,
shifted back by the leading $\sZ$, and $\psi_0$ is a translation for $S$, $R$ and a reflection for $T$. Every comparison used is one
of the validity inequalities.
\end{proof}

\subsection{The profile ratio}

\begin{proposition}[Profile closure]\label{prop:closure}
Let $g_h = \kappa_g\cos(\phi + 2h\alpha)$, $f_h = \kappa_f\cos(\phi + (2h + 1)\alpha)$, and take $\tilde g_0 := \kappa_f\cos(\phi -
\alpha)$. Then $\Phi_L(\gamma)$ is again a cosine profile, with phase $\phi$ for $S$ and $\phi - \alpha$ for $R$, $T$, and amplitudes
\[ \begin{pmatrix} \tilde\kappa_f \\ \tilde\kappa_g \end{pmatrix} = [\Phi_L] \begin{pmatrix} \kappa_f \\ \kappa_g \end{pmatrix},
\qquad [\Phi_S] = \begin{pmatrix} 1 & \lambda \\ 0 & 1 \end{pmatrix}, \quad [\Phi_R] = \begin{pmatrix} \lambda & -1 \\ 1 & 0
\end{pmatrix}, \quad [\Phi_T] = \begin{pmatrix} \lambda & 1 \\ 1 & 0 \end{pmatrix}. \]
On the \emph{profile ratio} $\rho := \kappa_f/\kappa_g$ they act by $\rho \mapsto \rho + \lambda$, $\lambda - 1/\rho$, $\lambda + 1/\rho$.
\end{proposition}

\begin{proof}
Use $\cos(\vartheta - \alpha) + \cos(\vartheta + \alpha) = \lambda\cos\vartheta$. For $S$: $\tilde f_h = \kappa_f\cos(\phi + (2h +
1)\alpha) + \kappa_g[\cos(\phi + 2h\alpha) + \cos(\phi + (2h + 2)\alpha)] = (\kappa_f + \lambda\kappa_g)\cos(\phi + (2h + 1)\alpha)$. For
$R$, with $\phi' := \phi - \alpha$: $\tilde g_{h + 1} = f_h = \kappa_f\cos(\phi' + 2(h + 1)\alpha)$, and $\tilde f_h = \kappa_f[\cos(\phi +
(2h - 1)\alpha) + \cos(\phi + (2h + 1)\alpha)] - \kappa_g\cos(\phi + 2h\alpha) = (\lambda\kappa_f - \kappa_g)\cos(\phi' + (2h +
1)\alpha)$; the choice of $\tilde g_0$ is the case $h = -1$ of the first formula. $T$ is the same with $+\kappa_g$.
\end{proof}

The three matrices are $[\Phi_S] = S_\lambda$, $[\Phi_R] = S_\lambda J$ and $[\Phi_T] = S_\lambda J F$, where $S_\lambda: \rho
\mapsto \rho + \lambda$, $J: \rho \mapsto -1/\rho$ and $F: \rho \mapsto -\rho$; they generate the \emph{extended Hecke group}
$\langle S_\lambda, J, F\rangle$ at $\lambda = 2\cos\alpha$.

mph{The index.} Put $N := \pi/\alpha = 2m + e$ and
\[ \rho_x := \frac{U_{x + 1}}{U_x} = \frac{\sin((x + 1)\alpha)}{\sin(x\alpha)}, \qquad x \in (0, N - 1). \]
Then $x \mapsto \rho_x$ decreases from $+\infty$ to $0$, $\rho_1 = \lambda$, $1/\rho_x = \rho_{N - 1 - x}$ (as $U_{N - x} = U_x$), and
by $U_{x + 2} = \lambda U_{x + 1} - U_x$,
\[ \Phi_R(\rho_x) = \rho_{x + 1}, \]
while $\Phi_S$ and $\Phi_T$ map $(0, \infty)$ into $(\lambda, \infty) = \{\rho_x : x < 1\}$. So in the index, $R$ is the shift $x \mapsto
x + 1$ and $S$, $T$ return to $x < 1$. At the panel, Corollary~\ref{cor:panel}(i) and Lemma~\ref{lem:profile} give the profile
$\phi = e\alpha/2$, $\rho = \kappa_0(e) := \sin(e\alpha/2)/\sin((1 - e/2)\alpha)$.


\section{Exact cells}\label{sec:cells}

Throughout this section $W = L_1 \cdots L_n$ is a tree word of height $H$, $m \ge 2H + 2$ and $e \in (1, 2)$. The \emph{stage
profiles} are $P_0 :=$ the panel profile (Corollary~\ref{cor:panel}(i)) and $P_i := \Phi_{L_i}^{-1}P_{i - 1}$, cosine profiles by
Proposition~\ref{prop:closure}: amplitudes $[\Phi_{L_i}]^{-1}$ applied to those of $P_{i - 1}$, phase $\phi_i = \phi_{i - 1} + \alpha$ at
$L_i \in \{R, T\}$ and $\phi_i = \phi_{i - 1}$ at $S$. Since $\phi_0 = e\alpha/2 = \frac\pi2 - m\alpha$,
\begin{equation}\label{eq:phase}
\phi_i = \tfrac\pi2 - (m - r_i)\alpha, \qquad r_i := \#\{j \le i : L_j \in \{R, T\}\},
\end{equation}
so $r_n = H$. We write $g_h^{(i)}, f_h^{(i)}, L_0^{(i)}$ for the gaps of $P_i$, $\kappa_g^{(i)}, \kappa_f^{(i)}$ for its amplitudes and
$\rho^{(i)} = \kappa_f^{(i)}/\kappa_g^{(i)}$ for its ratio.

\subsection{Formal intervals}
For a token word $t$ and \emph{any} real gap vector $\gamma$ let $I(t, \gamma)$ be the set of $y \in (f_0, L_0)$ that lie, at each
letter of $t$, in that letter's piece of Proposition~\ref{prop:stair} at the current level and coordinate, moved by its translation,
and end in the close zone $[0, g_0)$ at level $0$. The \emph{close shift} $c(t, \gamma)$ is the sum of the translations, so that
\[ I(t, \gamma) \subset \operatorname{Zone}(\gamma, c) := (f_0, L_0) \cap [-c, g_0 - c). \]
At a valid gap vector, in particular at the panel, $I(t, \gamma)$ is the launch set of $t$ (Proposition~\ref{prop:stair}). A token word
has \emph{no factor $\sU\sD$} if $\sU$ is never immediately followed by $\sD$. Every $\operatorname{tok} W$ has no factor $\sU\sD$: $\sigma_S$ and
$\sigma_T$ follow each $\sU$ they create by $\sZ$, $\sigma_R$ creates a factor $\sU\sD$ only from one, and $\sZ\sF$ has none.

\begin{lemma}[One step]\label{lem:onestep}
Let $t$ have no factor $\sU\sD$, and let $\gamma$ have $g_h \ge 0$ at the levels used \textup{(}$f$ and, for $R$, $T$, the parameter
$\tilde g_0$ arbitrary reals\textup{)}. Let $\hat\psi_L$ be the affine map from image launch coordinates to source launch
coordinates of Theorem~\ref{thm:gap} \textup{(}$y \mapsto y - g_0 - g_1$ for $S$, $y \mapsto y - \tilde g_0 + g_0$ for $R$, $y \mapsto
2\tilde g_0 + L_0 + f_0 - y$ for $T$\textup{)}. Then
\[ I(\tau_L t, \Phi_L\gamma) = \hat\psi_L^{-1}\, I(t, \gamma) \cap \operatorname{Zone}(\Phi_L\gamma, \tilde c), \]
with $\tilde c$ the close shift of $\tau_L t$ at $\Phi_L\gamma$.
\end{lemma}

\begin{proof}
Write the image pieces in source coordinates $x = \psi_h(y)$ (the maps of Theorem~\ref{thm:gap}'s proof, with $f_{-1} := \tilde g_0$).
For $S$: $\tilde \sD = \sD$, $\tilde \sU = \sU$, $\tilde \sZ_h = [g_h + g_{h + 1}, L_h + g_h + g_{h + 1})$. For $R$: $\tilde \sD_h \leftrightarrow [g_h -
f_{h - 1}, g_h)$, $\tilde \sU_h \leftrightarrow [g_h, L_h)$, $\tilde \sZ_h \leftrightarrow [L_h, L_h + f_{h - 1} - g_h)$. For $T$: $\tilde \sD_h
\leftrightarrow (L_h, L_h + f_{h - 1}]$, $\tilde \sU_h \leftrightarrow (g_h, L_h]$, $\tilde \sZ_h \leftrightarrow (-f_{h - 1}, g_h]$. In
these coordinates each image block moves its point by the source letter's translation, as in Theorem~\ref{thm:gap}'s proof, and
comparing constraints block by block, every image constraint is the source letter's or one of the following. (a) ``Landing $\ge 0$''
after a $\sD$-type move: implied by the next letter, since every source piece lies in $[0, \infty)$; conversely the source constraint
$x \ge 0$ before a $\sD$ is the previous block's landing bound, because the previous source letter is $\sD$ or $\sZ$ (no factor $\sU\sD$),
whose block ends in $\tilde \sD$. (b$'$) For $R$, $T$, the source bound $x < g_h + g_{h + 1}$ of a $\sU$ is ``landing $< L_{h + 1}$'',
supplied by the next block, which opens with $\tilde \sU_{h + 1}$ (the next source letter is $\sU$ or $\sZ$). (b) $x < L_h$: implied by the
landing, since every landing zone lies below $L_h$ when $g \ge 0$. (c) At level $0$: the image's launch zone and its close zone,
which together are $\operatorname{Zone}(\Phi_L\gamma, \tilde c)$.
\end{proof}

\subsection{The exact cell}

\begin{theorem}[Exact cells]\label{thm:cell}
Put, with the gaps of $P_n$,
\[ (\mathrm{lo}, \mathrm{hi}) := \bigl(\max(f_0, g_0 + g_1), \min(L_0, 2g_0 + g_1)\bigr), \qquad c := -(g_0 + g_1). \]
For $i = n, n - 1, \dots, 1$, with the gaps of $P_i$ and $\hat g := g_0^{(i - 1)}$:
\begin{itemize}
\item[$S$:] $\mathrm{lo}, \mathrm{hi} \mathrel{+}= g_0 + g_1$, $c \mathrel{-}= g_0 + g_1$;
\item[$R$:] $\mathrm{lo}, \mathrm{hi} \mathrel{+}= \hat g - g_0$;
\item[$T$:] $(\mathrm{lo}, \mathrm{hi}) \mapsto (K - \mathrm{hi}, K - \mathrm{lo})$ with $K := 2\hat g + L_0 + f_0$, and $c \mapsto g_0 - c - K$;
\end{itemize}
then clip with the gaps of $P_{i - 1}$: $\mathrm{lo} \leftarrow \max(\mathrm{lo}, f_0, -c)$, $\mathrm{hi} \leftarrow \min(\mathrm{hi}, L_0, g_0
- c)$. With the final values, the panel-$m$ region of $W(B)$ at this $e$ is
\[ \{ s : B_0 - \mathrm{hi} < s < B_0 - \mathrm{lo} \}, \qquad B_0 = U_{e + 1}, \]
empty if and only if $\mathrm{hi} \le \mathrm{lo}$.
\emph{General profiles.} More generally, let $P_0$ be any cosine profile \textup{(}Proposition~\ref{prop:closure}\textup{)} with
$\kappa_g, \kappa_f > 0$ and phase $\phi_0$, where $-\frac\pi2 < \phi_0$ and $\phi_0 + (2H + 2)\alpha \le \frac\pi2$, and $P_i :=
\Phi_{L_i}^{-1}P_{i - 1}$. Then the same recursion outputs $(\mathrm{lo}, \mathrm{hi})$ with $I(\operatorname{tok} W, P_0) =
(\mathrm{lo}, \mathrm{hi})$, empty if and only if $\mathrm{hi} \le \mathrm{lo}$. The panel is $\phi_0 = \frac\pi2 - m\alpha$, where
the hypothesis reads $m \ge 2H + 2$.
\end{theorem}

\begin{proof}
At $P_n$, $(\mathrm{lo}, \mathrm{hi})$ is $I(\sZ\sF, P_n)$: the launch zone, a $\sZ$ (so $y \ge g_0 + g_1$, landing at $y - g_0 - g_1$), and the
close (landing $< g_0$). The steps are Lemma~\ref{lem:onestep} at the stages $n, \dots, 1$: the transport is $\hat\psi_{L_i}^{-1}$ and the
clip is $\operatorname{Zone}$, with the close shifts updated by the block translations. The lemma needs $g_h^{(i)} \ge 0$ at the levels
used, i.e.\ $\kappa_g^{(i)} \ge 0$: the angles $\phi_i + 2h\alpha$ at the levels used lie in $(-\frac\pi2, \frac\pi2]$, since
$\phi_i = \phi_0 + r_i\alpha$ and stage $i$ uses $g$-levels $\le H - r_i + 1$ (its word takes a $\sZ$ at level $H - r_i$). If some $\kappa_g^{(i)} < 0$, take the first such $i$. Since $S$ keeps $\kappa_g$, $L_i = R$ with $f_0 > g_0 + g_1$ at $P_{i - 1}$, or
$L_i = T$ with $f_0 < g_0 + g_1$ there ($f_0 - g_0 - g_1 = (\kappa_f - \lambda\kappa_g)\cos(\phi + \alpha)$). In the first case the stage
word $\sigma_R(t')$ begins with $\sU$, which needs $y < g_0 + g_1 < f_0 < y$; in the second $\sigma_T(t')$ begins with $\sZ$ and then $\sU$,
which forces $y \ge 2g_0 + g_1 > L_0$. Either way the stage-$(i - 1)$ interval is empty, and Lemma~\ref{lem:onestep} at the outer
stages transports the empty set; the recursion also outputs $\emptyset$, since $g_0^{(i)} < 0$ makes the launch zone $(f_0, f_0 +
g_0)$ of $P_i$ empty, and shifts, reflections and clips preserve $\mathrm{hi} \le \mathrm{lo}$. This is the general clause. At the panel the
interval is the launch set of $\operatorname{tok} W$ in the coordinate $y = B_0 - s$ (Corollary~\ref{cor:panel}(i)), which is the
panel-$m$ region of $W(B)$ by Lemma~\ref{lem:words}.
\end{proof}

\begin{corollary}[Centre, core and cuts]\label{cor:core}
The region of Theorem~\ref{thm:cell} is symmetric about $z_W := B_0 - \frac12(L_0 - c)$ \textup{(}the final values, at $P_0$\textup{)},
and its width is $\min(w_{\mathrm{core}}, \mathrm{ov}_0, \dots, \mathrm{ov}_{n - 1})$, where $\mathrm{ov}_i := \min(L_0 + c_i, g_0 - f_0 -
c_i)(P_i)$ is the overlap of stage $i$'s launch zone, translated by its close shift $c_i$, with its close zone, and
\[ w_{\mathrm{core}} = \kappa_g^{(n)}\sin((m - H - 1)\alpha)\cdot\min\Bigl(\rho^{(n)} - \frac1{\rho_{m - H - 2}},\ \lambda + \rho_{m - H - 1}
- \rho^{(n)}\Bigr). \]
So the \emph{core} condition is $\rho^{(n)} \in J_B := (1/\rho_{m - H - 2}, \lambda + \rho_{m - H - 1})$, equivalently $\kappa_0(e) \in
[\Phi_W](J_B)$ with $[\Phi_W] := [\Phi_{L_1}]\cdots[\Phi_{L_n}]$, and the core's $e$-edges solve $\kappa_0(e) = [\Phi_W](1/\rho_{m - H -
2})$ and $\kappa_0(e) = [\Phi_W](\lambda + \rho_{m - H - 1})$.
\end{corollary}

\begin{proof}
$B$'s interval is symmetric about $\frac12(L_0 - c)$ at $P_n$: its bounds pair as $f_0 \leftrightarrow 2g_0 + g_1$ and $g_0 + g_1
\leftrightarrow L_0$. Each transport carries $\frac12(L_0 - c)$ to the image's ($S$, $R$ add the same constant to both; for $T$, $K -
\frac12(L_0 - c) = \frac12(\tilde L_0 - \tilde c)$ with $\tilde L_0 = 2\hat g + L_0$), and each $\operatorname{Zone}$ is two intervals of equal
length symmetric about the same point. This gives the symmetry and the overlap form. For the core, $\phi_n + \alpha = \frac\pi2 - (m - H
- 1)\alpha$ by \eqref{eq:phase}, so
\[ f_0 - g_1 = \kappa_f\sin((m - H - 1)\alpha) - \kappa_g\sin((m - H - 2)\alpha), \quad 2g_0 + g_1 - f_0 = \kappa_g[\lambda\sin((m - H -
1)\alpha) + \sin((m - H)\alpha)] - \kappa_f\sin((m - H - 1)\alpha) \]
at $P_n$, using $\sin((m - H)\alpha) + \sin((m - H - 2)\alpha) = \lambda\sin((m - H - 1)\alpha)$; dividing by $\kappa_g\sin((m - H -
1)\alpha)$ gives the two terms. The last sentence is Proposition~\ref{prop:closure} applied along $W$.
\end{proof}

The cuts $\mathrm{ov}_i$ bind only at stages $L_i \in \{R, T\}$ where Theorem~\ref{thm:gap}'s condition $\tilde g_0 \ge g_0$ fails.

\subsection{Thresholds}

\begin{theorem}[Thresholds above $\frac12$]\label{thm:thresh}
The panel-$m$ region of $W(B)$ is non-empty if and only if $m \ge 2H + 2$.
\end{theorem}

\emph{The idea.} Necessity is geometry. For sufficiency, pull every realization condition of $W$ back to a condition on the panel ratio
and write it in the index $x$ of $\rho = \rho_x$: each becomes an upper bound on $x$ that the cap puts out of reach once $m \ge 2H + 2$.
So the ratios realizing $W$ form a non-empty bounded interval $J_W(e)$, and the panel ratio $\kappa_0(e)$, which sweeps $(1, \infty)$
across the panel, must pass through it.

\begin{proof}
By Lemma~\ref{lem:words} the region is the launch set of $\operatorname{tok} W$.
\emph{Necessity.} $\operatorname{tok} W$ takes a $\sZ$ at level $H$ (Section~\ref{sec:cocycle}), and by Corollary~\ref{cor:panel}(i) a $\sZ$
at level $H$ needs $m \ge 2H + 2$: below, the top reflection of the word would be in a window of label $2H + 2 \ge m + \frac e2$, past
$\frac\pi2$, where there is no window. This is the geometry of the unfolding, not a convention.

\emph{Sufficiency.} By Theorem~\ref{thm:gap} applied at the stages $1, \dots, n$, $W$ is realized at $P_0$ if (a) each $P_i$ is valid
with positive gaps at the levels its word uses, (b) at each $L_i \in \{R, T\}$, $g_0^{(i - 1)} \ge g_0^{(i)}$, and (c) $B$ is realized
at $P_n$, i.e.\ $\rho^{(n)} \in J_B$ (Corollary~\ref{cor:core}). Positivity of the gaps holds for $m \ge 2H + 2$ by \eqref{eq:phase}.
Put $k_i := m - 2 - r_i$. On a cosine profile with positive cosines, $f_h \ge g_{h + 1}$ reads $\rho \ge \cos(\phi + (2h + 2)\alpha)/\cos(\phi
+ (2h + 1)\alpha)$, a bound that decreases in $h$, so validity is its case $h = 0$; and by Proposition~\ref{prop:closure}, $g_0^{(i - 1)}
= \kappa_f^{(i)}\cos(\phi_i - \alpha) \ge g_0^{(i)} = \kappa_g^{(i)}\cos\phi_i$ reads $\rho^{(i)} \ge \cos\phi_i/\cos(\phi_i - \alpha)$. By
\eqref{eq:phase}, $\cos(\phi_i + j\alpha) = \sin((k_i + 2 - j)\alpha)$, so validity is $\rho^{(i)} > 1/\rho_{k_i}$, (b) is $\rho^{(i)} >
1/\rho_{k_i + 2}$, and (c) is $\rho^{(n)} \in J_B = (1/\rho_{k_n}, \lambda + \rho_{m - H - 1})$.
Moreover $L_i \in \{S, T\}$ forces $\rho^{(i - 1)} > \lambda$ and $L_i = R$ forces $\rho^{(i - 1)} < \lambda$, automatically for images.
Pass to the index, $\rho = \rho_x$: $R$ is $x \mapsto x + 1$, $S$ and $T$ land in $x < 1$, and $1/\rho_k = \rho_{N - k - 1}$, so validity
and (b) are upper bounds $x < m + e + r_i + 1$ and $x < m + e + r_i - 1$. Build the admissible set $J \subset (0, \infty)$ from the
inside: $J_B$ has $\inf x < 1$; each $S$ or $T$ returns $J$ into $\{x < 1\}$; each $R$ adds $1$. So before any upper bound is applied,
$\inf_x J < 1 + j$, $j \le H$ the length of the innermost run of $R$'s, which is below the bound $m + e - 1 \ge 2H + 1 + e$; cutting
$J$ at the bound keeps its small-$x$ end. Hence the set $J_W(e)$ of panel ratios realizing $W$ is a non-empty open interval with
$\inf J_W > 0$ and $\sup J_W \ge \rho_{H + 1} > 1$. The panel ratio $\kappa_0(e)$ runs continuously from $1$ ($e \to 1$) to $\infty$ ($e
\to 2$), while $J_W(e)$ moves continuously and stays bounded: its ends are finite compositions of $\max$, $\min$, the thresholds
$\rho_k(\alpha(e))$ and the maps $\rho \mapsto \rho + \lambda$, $\lambda \mp 1/\rho$, continuous on $\rho > 0$, which holds because (b)
is imposed before every $1/\rho$, and everything extends continuously to $e \in [1, 2]$. Since $\sup J_W > 1$ near $e = 1$, at the first
$e$ where $\kappa_0 = \sup J_W$ we have $\kappa_0 > \inf J_W$, and just below it $\kappa_0 \in J_W$.
\end{proof}

\subsection{One window}

\begin{theorem}[One window]\label{thm:window}
For $m \ge 2H + 2$ the set of $e \in (1, 2)$ at which the region of Theorem~\ref{thm:cell} is non-empty is an interval $(e_-(m),
e_+(m))$, possibly empty, and each of its ends inside $(1, 2)$ is the only zero in $(1, 2)$ of one face of the recursion.
\end{theorem}

\begin{proof}
\emph{The module.} Let $\mathcal M := \Z[\sigma]g \oplus \Z[\sigma]f$ be the free $\Z[\sigma]$-module on two symbols, with the evaluation
$\mathrm{ev}_e: \sigma^h g \mapsto g_h(e)$, $\sigma^h f \mapsto f_h(e)$ at the panel gaps. It is not injective ($g_{m - h} \equiv -g_h$),
so everything below is read off the free representation. Put $\gamma_j := g_0^{(j)}$, $\eta_j := f_0^{(j)}$. In complex amplitudes,
$g_h = \operatorname{Re}[\mathcal G z^h]$, $f_h = \operatorname{Re}[\mathcal F z^h]$, $z = e^{2i\alpha}$, the inverse stage maps are
$\R$-linear and $\lambda e^{i\alpha} = 1 + z$; so $g_h^{(j)} = \sigma^h\gamma_j$, $f_h^{(j)} = \sigma^h\eta_j$ with $\sigma = z$, and with
$s := 1 + \sigma$ the stage maps read
\[ S: (\gamma, \eta) \mapsto (\gamma, \eta - s\gamma), \qquad R: (\gamma, \eta) \mapsto (s\gamma - \eta, \sigma\gamma), \qquad T:
(\gamma, \eta) \mapsto (\eta - s\gamma, \sigma\gamma). \]
Order $\mathcal M$ by the cone $\mathcal P := \{\sum x_h\sigma^h g - \sum y_h\sigma^h f : x_h, y_h \in \Z_{\ge 0}\}$; then $\mathcal P +
\mathcal P \subset \mathcal P$ and $\sigma\mathcal P \subset \mathcal P$.

\emph{Step 1 (stages).} $K^+ := \{(\gamma, \eta) : \gamma \ge 0,\ \eta \le \gamma,\ \eta \le \sigma\gamma\}$ contains the panel $(g,
f)$. $S$ and $R$ map $K^+$ into $K^+$, and $T$ maps $K^+$ into $-K^+$: for $S$, $\eta' = (\eta - \gamma) - \sigma\gamma \le 0$; for $R$,
$\gamma' = (\gamma - \eta) + \sigma\gamma$, $\gamma' - \eta' = \gamma - \eta$, $\sigma\gamma' - \eta' = \sigma(\sigma\gamma - \eta)$; for
$T$, $-\gamma' = (\gamma - \eta) + \sigma\gamma$, $\eta' - \gamma' = (\gamma - \eta) + 2\sigma\gamma$, $\eta' - \sigma\gamma' = \sigma((\gamma
- \eta) + \gamma + \sigma\gamma)$. So stage $j$ lies in $\tau_j K^+$, $\tau_j = \pm$. By induction $\gamma_j$ involves $g$-levels $\le
r_j$ and $f$-levels $\le r_j - 1$, and $\eta_j$ involves $g$-levels $\le r_j + 1$ and $f$-levels $\le r_j$.

\emph{Step 2 (faces).} By Corollary~\ref{cor:core} the region is non-empty if and only if every \emph{face} is positive: the core pair
$(f_0 - g_1, 2g_0 + g_1 - f_0)(P_n)$ and, for $j < n$, the pairs $(L_0 + c_j, g_0 - f_0 - c_j)(P_j)$ (where some $\kappa_g^{(j)} < 0$ the
recursion is empty, and so is a face of the pair, since a pair sums to $2g_0^{(j)}$). Put $a_j := \gamma_j + \eta_j + c_j$, $b_j :=
\gamma_j - \eta_j - c_j$, so $a_j + b_j = 2\gamma_j$; with $c_n := -s\gamma_n$ the core pair is $(a_n, b_n) = (\eta_n - \sigma\gamma_n, (2
+ \sigma)\gamma_n - \eta_n)$. The close-shift rule of Theorem~\ref{thm:cell} with the stage maps gives: at $S$, $(a_j, b_j) = (a_{j + 1},
b_{j + 1})$; at $R$, $b_j = b_{j + 1}$; at $T$, $a_j = b_{j + 1}$. We claim $\tau_j a_j \le 0$ and $\tau_j b_j \ge 2\tau_j\gamma_j \ge 0$.
At $j = n$ this is $K^+$'s $\eta \le \sigma\gamma$. Going down one letter, $S$ copies both and $\gamma$; at $R$, $\tau b_j = \tau b_{j +
1} \ge 2\tau\gamma_{j + 1} = 2\tau\gamma_j + 2\tau(\sigma\gamma_j - \eta_j) \ge 2\tau\gamma_j$, and $a_j = 2\gamma_j - b_j$; at $T$
($\tau_{j + 1} = -\tau_j$), $\tau_j a_j = -\tau_{j + 1}b_{j + 1} \le 0$ and $b_j = 2\gamma_j - a_j$. So every face lies in $\mathcal P$ or
in $-\mathcal P$, with $g$-levels $\le H + 1$ and $f$-levels $\le H$.

\emph{Step 3 (gaps on the arc).} With $\alpha = \pi/(2m + e)$, $(e + k)\alpha = \pi - (2m - k)\alpha$, so $U_{e + k} = U_{2m - k}$ and
\[ \sin\alpha\cdot g_h = \sin((2h + 1)\alpha) - \sin((2m - 2h + 1)\alpha), \qquad \sin\alpha\cdot f_h = \sin((2m - 2h - 1)\alpha) -
\sin((2h + 1)\alpha), \]
trigonometric polynomials on the arc $\alpha \in (\pi/(2m + 2), \pi/(2m + 1))$, on which $e$ increases as $\alpha$ decreases. (a) If $2h
\le m$, $\sin\alpha\cdot g_h$ is non-decreasing in $\alpha$: its derivative is $p\cos p\alpha - q\cos q\alpha$ with $p = 2h + 1 \le q = 2m
- 2h + 1$, and $q\alpha = \pi - (e + 2h - 1)\alpha \in (\frac\pi2, \pi)$ because $0 < 2h - 1 + \frac e2 < 2h \le m$; if $p\alpha \le \frac\pi2$ both terms are $\ge 0$, and otherwise
$\frac\pi2 < p\alpha \le q\alpha < \pi$ gives $p|\cos p\alpha| \le q|\cos q\alpha|$, with equality throughout only at $2h = m$, where
$g_h \equiv 0$. (b) If $2h + 2 \le m$, $\sin\alpha\cdot f_h$ is strictly decreasing in $\alpha$: its derivative is $q'\cos q'\alpha - p\cos
p\alpha$ with $q' = 2m - 2h - 1$, $q'\alpha = \pi - (e + 2h + 1)\alpha \in (\frac\pi2, \pi)$ because $2h + 1 + \frac e2 < 2h + 2 \le m$, and $p\alpha \le (m - 1)\alpha < \frac\pi2$. At $m \ge 2H + 2$ the
levels of Step 2 satisfy both, so for every face $\Delta \in \pm\mathcal P$, $\sin\alpha\cdot\Delta$ is monotone in $e$.

\emph{Step 4.} Hence $\{e : \Delta(e) > 0\}$ is an initial or a terminal segment of $(1, 2)$; and since (a) is strict for $2h < m$ and
(b) is strict, $\sin\alpha\cdot\Delta$ is strictly monotone unless $\Delta \equiv 0$, so a face has at most one zero in $(1, 2)$. The set
where all faces are positive is an interval whose ends in $(1, 2)$ are zeros of faces.
\end{proof}
\emph{Which face.} Theorem~\ref{thm:window} does not say which face gives an end, and no rule decides it in general: both kinds
occur (Table~\ref{tab:B1}, where the cut ends are starred). Where the core binds, the ends are the solutions of the two core equations of
Corollary~\ref{cor:core}, $\kappa_0(e) = [\Phi_W](1/\rho_{m - H - 2})$ and $\kappa_0(e) = [\Phi_W](\lambda + \rho_{m - H - 1})$, which also
locate the window that the proof of Theorem~\ref{thm:thresh} finds by continuity; otherwise an end is a zero of a cut face, at a stage
$L_i \in \{R, T\}$ where $\tilde g_0 \ge g_0$ fails.

\section{\texorpdfstring{The partner side $(\frac14, \frac12)$}{The partner side (1/4, 1/2)}}\label{sec:partner}

Let $e \in (\frac12, 1)$. By Corollary~\ref{cor:panel}(ii) pair $0$ is the oriented pair $(e, 0)$, case II, $b^* = 2$, $k_0 = 1$, so
\[ A_h = U_{e + 2h + 1}, \quad B_h = U_{2h + 3}, \qquad g^*_h := A_h - B_{h - 1}, \quad f^*_h := B_h - A_h. \]
These are the gaps $(f_h, g_{h + 1})$ of the exchange above $\frac12$ at the same $(m, e)$ \textup{(}the \emph{dual} gaps\textup{)}; we
write $\gamma^*$ for them. They form a cosine profile with phase $\phi^* = (1 + \frac e2)\alpha = \frac\pi2 - (m - 1)\alpha$ and
$(\kappa^*_g, \kappa^*_f) = (\kappa_f, \kappa_g)$: a profile of the shape of a panel at $m - 1$, but with the ratio $\kappa^* =
\sin((1 - \frac e2)\alpha)/\sin(\frac e2\alpha)$, which is not that panel's.
So Section~\ref{sec:cells} applies at $m - 1$ to the stage profiles $P^*_i := \Phi_{L_i}^{-1}P^*_{i - 1}$, $P^*_0 := \gamma^*$
(phases $\phi^*_i = \frac\pi2 - (m - 1 - r_i)\alpha$), with their gaps and ratios $\rho^{(i)}$: for $m \ge 2H + 3$ this gives
the general clause of Theorem~\ref{thm:cell}, Corollary~\ref{cor:core}, the index bounds in the proof of
Theorem~\ref{thm:thresh} and Steps~1--2 of Theorem~\ref{thm:window}. What differs, and is proved below, is the entry and the exit
cell, a clip by $\delta$ at stage $0$, the sign condition this clip imposes, and monotonicity on the arc $e \in (\frac12, 1)$. Put
\[ \delta := U_{1 - e} = -U_{e - 1} > 0, \qquad o := U_3 - U_{e + 1} - U_{e - 1} = f^*_0 + \delta. \]

\subsection{The partner exchange}

\begin{proposition}[The partner exchange]\label{prop:partner}
Let $m \ge 3$, $e \in (\frac12, 1)$ generic, and $c_e = 2\cos\alpha\,U_e$.
\begin{enumerate}
\item A launch $s \ge c_e$ leaves pair $0$ at once; a launch $s \in (c_e - 1, c_e)$ returns at once \textup{(}the \emph{exit cell}
$u$\textup{)}; a launch $s < c_e - 1$ enters the staircase at $y = s + o \in (f^*_0 + \delta, L^*_0)$.
\item Let $t$ be a token word of height $H$, and let $C(t)$ be the set of launches whose orbit has token word $t$ in pair $0$ and
returns at its close. If $m \ge 2H + 3$,
\[ C(t) = \{ s : s + o \in I(t, \gamma^*),\ s + o > f^*_0 + \delta,\ s + o + c < g^*_0 - \delta \}, \]
$c$ the close shift of $t$ at $\gamma^*$. If $m = 2H + 2$ the same holds when $t$ has no $\sZ$ at level $H$, and $C(t) = \emptyset$
otherwise. If $m \le 2H + 1$, $C(t) = \emptyset$.
\item The billiard word of a launch in $C(t)$ is $(1, 0)\cdot\iota(\mathrm{letters}\,t)\cdot(0, 0)$, with $\mathrm{letters}\,t$ as in
Lemma~\ref{lem:words} \textup{(}the label word of $t$ in pair $(0, e - 2)$\textup{)} and $\iota(k_1, k_2) := (1 - k_1, k_2 + 2k_1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The launch is an entry at $b = 0$ with $p = s$ (case II): $r = c_e - s$ exits at $a = e$ if $r \le 0$; otherwise it is an arrival
at $a$, which launches at $y = B_0 - r = U_3 - c_e + s = s + o$ if $r > B_{-1} = U_1 = 1$, and otherwise is reflected in the window of $b
= 0$ to $-r < 0$, an exit at $b$, which for pair $0$ is the return (Lemma~\ref{lem:gate}). The launch zone of $\gamma^*$ is $(f^*_0,
L^*_0)$, and $y > o = f^*_0 + \delta$ is $s > 0$, while $y < L^*_0$ is $s < c_e - 1$.

(2) By Proposition~\ref{prop:cap} with $k_0 = 1$, the orbit never meets an inadmissible window, it stays at levels $\le H_c =
\lfloor (m - 2)/2\rfloor$, and a $\sZ$ at level $H$ needs $m \ge 2H + 3$; at $m = 2H + 2$ level $H$ is the cap with $f^*_H = 0$, all $\sD$.
This gives the two empty cases. Otherwise the levels used are valid (Lemma~\ref{lem:profile}: the label $e + 2h + 2$ is admissible for $h
\le H - 1$, and for $h = H$ when $m \ge 2H + 3$), so by Proposition~\ref{prop:stair} the launches with token word $t$ are $I(t,
\gamma^*)$ intersected with the entry condition of (1). At the close, a level-$0$ $\sD$ gives $r = c_e - (y' + B_{-1}) = c_e - 1 - y'$, $y'$
the final coordinate: it exits at $a$ if $r \le 0$ and otherwise is an arrival with $r < 1$ (as $y' \ge 0 > c_e - 2$), which returns.
So the orbit returns at its close if and only if $y' = y + c < c_e - 1 = g^*_0 + U_{e - 1} = g^*_0 - \delta$.

(3) In $\mathcal W(a, b)$ a token reflects in two windows whose labels are fixed by $(a, b^*)$: $\sD$ at level $h$ in $E_h$, $O_{h - 1}$ (labels $a +
2h$, $b^* + 2h - 2$), $\sU$ in $E_{h + 1}$, $O_{h + 1}$, $\sZ$ in $E_{h + 1}$, $O_h$; the launch from an arrival reflects first in $O_0$. The
map $\iota$ sends the labels $2j = a + 2j$ and $e + 2j = b^* + 2j$ of $(a, b^*) = (0, e)$ to $e + 2j$ and $2j + 2$, the labels of $(a,
b^*) = (e, 2)$. So the label word of $t$ in pair $(e, 0)$ is $\iota$ of its label word in pair $(0, e - 2)$, preceded by the entry
reflection of (1) in the window of $e$, label $(1, 0)$, and followed by the final reflection in the window of $0$, label $(0, 0)$.
\end{proof}

For a tree word $p$ the \emph{partner cell} is $C(p) := C(\operatorname{tok} p)$. It is the finite-angle counterpart of the
partner $C_\infty(p)$ of $p$ in $T_G$:

\begin{lemma}[Partners in $T_G$]\label{lem:jaffine}
In $T_G$ with $G \in (\frac14, \frac12)$, the staying cells other than the exit cell are exactly the cells $C$ whose image under $J(e,
s) = (2 - e, e - s)$ lies in a staying cell $p(B)$ with $p$ in the classes of \textup{(L4)}: $p = USV$ with $U \in \{R,
T\}^*$, $\#T(U)$ odd, or $p \in \{R, T\}^*$. We write $C_\infty(p)$ for this $C$. Its word is $(1, 0)\cdot\iota(W')\cdot(0, 0)$, $W'$ the word of $p(B)$.
\end{lemma}

\begin{proof}
The first sentence is \textup{(L4)}. For the word, run the limit calculus (\S\ref{sub:limitmap}), whose cells are those of $T_G$ by \textup{(L1)}: on a staying word every step has
sign $+1$ and consecutive $k_1$ sum to $1$. The first step from $(0, 0, s)$ has $k_1' = 1$ and offset $e - s = s' \in (0, 1)$, the
partner's launch, so its label is $(1, 0)$ and $p_1 = p_0' + e$. Inductively, if after $\nu$ steps $(k_1, k_2) = \iota(k_1', k_2')$ of
the partner after $\nu - 1$ and $p_\nu = p'_{\nu - 1} + e$, the two offsets differ by exactly $2$ (consecutive partner $k_1'$ sum to
$1$), so $\delta_{\nu + 1} = \delta'_\nu - 1$, $k_{2, \nu + 1} = k'_{2, \nu} + 2k'_{1, \nu}$ and $p_{\nu + 1} = p'_\nu + e$ (off ties, a
null set). The base cannot close while the partner runs, since $\iota(k_1', k_2') = (0, 0)$ would need the partner label $-e < 0$.
At the partner's close the base state is $\iota(0, 0) = (1, 0)$ with moment $e - p'_{L' - 1} \in (0, 1)$, and the next step is the
label $(0, 0)$: the base closes.
\end{proof}

Together, Proposition~\ref{prop:partner}(3) and Lemma~\ref{lem:jaffine} say that $C(p)$ has, at every panel, the word of $T_G$'s
partner cell of $p$, since $\mathrm{letters}(\operatorname{tok} p)$ is the word of $p(B)$ (Lemma~\ref{lem:words}).

\subsection{Exact partner cells}

\begin{theorem}[Exact partner cells]\label{thm:partnercell}
Let $p$ be a tree word of height $H$ and $m \ge 2H + 3$. The panel-$m$ region of $C(p)$ at $e \in (\frac12, 1)$ is $\{s : \mathrm{lo}^* - o
< s < \mathrm{hi}^* - o\}$, where $(\mathrm{lo}^*, \mathrm{hi}^*)$ is the output of the recursion of Theorem~\ref{thm:cell} at the
$P^*_i$, except that the final clip uses the launch zone $(f^*_0 + \delta, L^*_0)$ and the close zone $[0, g^*_0 - \delta)$. Its
centre is that of the unclipped region, and where a $\delta$ binds it is $(0, 2C)$, $C$ the centre in $s$.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:partner}(2) with $t = \operatorname{tok} p$, and the general clause of Theorem~\ref{thm:cell} at $P^*_0 =
\gamma^*$, of phase $\frac\pi2 - (m - 1)\alpha$. The two
$\delta$'s move the launch bottom up and the close top down by the same amount, mirror images about the centre of
Corollary~\ref{cor:core}; so the centre is kept, and $s > 0$ binding makes the region $(0, 2C)$.
\end{proof}

\subsection{Thresholds below $\frac12$}

\begin{theorem}[Thresholds below $\frac12$]\label{thm:pthresh}
Let $p$ be a tree word of height $H$.
\begin{enumerate}
\item If $m \le 2H + 2$, the panel-$m$ region of $C(p)$ is empty.
\item If $p$ is in the classes of Lemma~\ref{lem:jaffine} and $m \ge 2H + 3$, the region is non-empty.
\item If $p = USV$ with $U \in \{R, T\}^*$, $\#T(U)$ even and $V \notin R^*$, the region is empty at every $m$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) $\operatorname{tok} p$ takes a $\sZ$ at level $H$ (Section~\ref{sec:cocycle}); Proposition~\ref{prop:partner}(2).

\emph{Reduction.} For $m \ge 2H + 3$, by Theorem~\ref{thm:partnercell} the region is non-empty if and only if the unclipped region is
non-empty and $a_0 := y_c - f^*_0 > \delta$, $y_c$ its centre in $y$. Extend the profile formulas to $h = -1$; on the panel, $g^*_{-1} =
U_{e - 1} + 1$ and $f^*_{-1} = 1 - U_{e - 1}$, so $\delta = \frac12(f^*_{-1} - g^*_{-1})$. Put $\delta(P) := \frac12(f_{-1} - g_{-1})(P)$ for every
profile, and let $a_i$ be the distance from the centre to the launch-zone bottom at stage $i$.

\emph{Transport.} At $P^*_n$, $a_n = \frac12(2g_0 + g_1 - f_0)$. The launch correspondences of Theorem~\ref{thm:gap} give $a_{i - 1} = a_i$
at $S$ and $R$ and $a_{i - 1} = g_0^{(i - 1)} - a_i$ at $T$ (reversing). The identities of Proposition~\ref{prop:closure} hold at $h = -1$
too, and give $\delta_{i - 1} = \delta_i$ at $R$, $\delta_{i - 1} = g_0^{(i - 1)} - \delta_i$ at $T$, $\delta_{i - 1} = \delta_i + \frac12(g_{-1} + g_0)(P^*_i)$ at $S$.
So $\Delta := a - \delta(P)$ obeys $\Delta_{i - 1} = \Delta_i$ at $R$, $-\Delta_i$ at $T$, $\Delta_i - \frac12(g_{-1} + g_0)(P^*_i)$ at $S$, and by
\eqref{eq:sign}, $\Delta_n = \kappa_g^{(n)}\cos\phi^*_n\cos\alpha\,(\lambda - \rho^{(n)})$. The reduction reads $\Delta_0 > 0$.

\emph{Signs.} If $p \in \{R, T\}^*$, $\Delta_0 = (-1)^{\#T}\Delta_n$, positive iff $\rho^{(n)} < \lambda$ ($\#T$ even) or $\rho^{(n)} >
\lambda$ ($\#T$ odd). If $p = USV$ and $P^*_j$ is the source of the leftmost $S$, then $\Delta_0 = (-1)^{\#T(U)}\Delta_{j - 1}$ and
$\Delta_{j - 1} = a_j - \frac12(f_{-1} + g_0)(P^*_j) < \frac12(g_0 - f_{-1})(P^*_j)$, using $a_j < g_0(P^*_j)$; so $\Delta_{j - 1} < 0$
whenever $f_{-1}(P^*_j) \ge g_0(P^*_j)$, i.e.\ $\rho^{(j)} \ge 1/\rho_{k_j + 2}$ with $k_j := m - 3 - r_j$.

(3) For $m \le 2H + 2$ this is (1). For $m \ge 2H + 3$ suppose the region non-empty. Then the unclipped region is non-empty, every
$\kappa_g^{(i)} > 0$, and $\Delta_0 = \Delta_{j - 1}$ ($\#T(U)$ even). Write $V = R^k X V'$ with $X \in \{S, T\}$. Then $P^*_{j + k}$ is an
$X$-image of $P^*_{j + k + 1}$, whose ratio is positive: $\kappa_g^{(j + k + 1)} > 0$, and $\kappa_f^{(j + k + 1)} > 0$ because its
stage word has a $\sZ$ at some level $h$ with $2h + 1 + r_{j + k + 1} \le 2H + 1 < m - 1$, where a non-empty $\sZ$ piece needs $f_h > g_{h +
1} \ge 0$ while $\cos(\phi^*_{j + k + 1} + (2h + 1)\alpha) > 0$. So $\rho^{(j + k)} > \lambda$, i.e.\ index $x_{j + k} < 1$, and $R$ adds $1$ to the index:
$x_j < 1 + k \le 1 + H$. But $\rho^{(j)} \ge 1/\rho_{k_j + 2}$ is $x_j \le m + e + r_j$, which holds as $1 + H < m$. So $\Delta_{j - 1} <
0$, a contradiction.

(2) Let $J''(e) \subset (0, \infty)$ be the set of $\rho^{(0)}$ admitted by the conditions of Theorem~\ref{thm:thresh}'s proof at the
$P^*_i$ (at $m - 1$), with one change per class: for $p = USV$ one more cut $\rho^{(j)} > 1/\rho_{k_j +
2}$ at the leftmost $S$'s source; for $p \in \{R, T\}^*$ the base $J_B$ replaced by $J_B \cap \{\rho < \lambda\}$ ($\#T$ even) or $J_B
\cap \{\rho > \lambda\}$ ($\#T$ odd). By the reduction and the signs, $\kappa^*(e) \in J''(e)$ implies that $C(p)$ is non-empty at $(m,
e)$. As in Theorem~\ref{thm:thresh}, in the index every cut after the base is an upper bound, at least $2H + 3 + e$, never reached, so
$J''(e)$ is a non-empty open interval with $\inf_x J'' \le 1 + H$, its ends continuous and bounded on $[\frac12, 1]$. Near $e = 1$,
$\sup J'' > 1 = \kappa^*(1)$, since $\inf_x J'' \le 1 + H < m + \frac e2 - \frac12 = \frac{N - 1}2$. Near $e = \frac12$, $\inf J'' <
\kappa^*$: $\kappa^*(\frac12) - \lambda = 1 + 4(\sin^2\frac\alpha2 - \sin^2\frac\alpha4) > 1$, and if $p$ begins with $R$ then $J'' \subset
\{\rho < \lambda\}$; if with $T$ then $\inf J'' = \lambda + 1/\sup J''_{\mathrm{rest}} < \lambda + 1$; if $p$ is empty $\inf J'' =
1/\rho_{k_n} < 1$ (no word of the classes begins with $S$). By continuity of $\kappa^*$ there is $e$ with $\kappa^*(e) \in J''(e)$.
\end{proof}

The words left out of Theorem~\ref{thm:pthresh} are $USR^k$ with $\#T(U)$ even. Their partners are not cells of $T_G$
(Lemma~\ref{lem:jaffine}), but their panel regions are not always empty. Numerically, for $p = RS$ the region of
Theorem~\ref{thm:partnercell} is non-empty at $m = 5$ for $e \in (0.7872, 0.7968)$, of width up to $0.024$, and at $m = 30$ for $e$
in an interval of length about $10^{-4}$ near $0.7511$, of width up to $4 \cdot 10^{-4}$. The same holds for $RSR$, $RRS$ and $TTS$ at the
panels $2H + 3$, $2H + 4$, $2H + 8$ and $30$, and at the panels up to $2H + 8$ propagation of the billiard (Section~\ref{app:computer})
finds the same cells. So at finite panels there are non-empty partner cells $C(p)$, $p$ a tree word, with no partner cell of $T_G$ as counterpart; they
shrink as $m$ grows. We do not decide at which panels they occur.

\begin{theorem}[One window below $\frac12$]\label{thm:pwindow}
For $m \ge 2H + 3$, Theorem~\ref{thm:window} holds for the region of Theorem~\ref{thm:partnercell} on $e \in (\frac12, 1)$.
\end{theorem}

\begin{proof}
The faces are those of Theorem~\ref{thm:window} at $\gamma^*$, except that $b_0$ becomes $b_0 - 2\delta$: the stage-$0$ zones are
mirror images about the centre, so their overlap $\min(a_0, b_0)$ becomes $\min(a_0, b_0 - 2\delta)$. Steps 1--2 are formal in the basis
$(g^*, f^*)$, since $\sigma g^*_h = f_{h + 1} = g^*_{h + 1}$ and $\sigma f^*_h = g_{h + 2} = f^*_{h + 1}$; so every face lies in
$\pm\mathcal P^*$ with $g^*$-levels $\le H + 1$ and $f^*$-levels $\le H$, and $b_0 \in \mathcal P^*$. Step 3 on the new arc: if $2h + 1 \le m$, $\sin\alpha\cdot g^*_h = \sin\alpha\cdot f_h$ is non-increasing in $\alpha$ (as in
Theorem~\ref{thm:window}(b) when $2h + 1 + \frac e2 < m$; otherwise $2h + 1 = m$ and $f_h \equiv 0$); if $2h + 3 \le m$, $\sin\alpha\cdot
f^*_h = \sin\alpha\cdot g_{h + 1}$ is strictly increasing in $\alpha$, since $(e + 2h + 1)\alpha$ and $(2h + 3)\alpha$ are below
$\frac\pi2$. At $m \ge 2H + 3$ the levels qualify, and $\sin\alpha\cdot\delta = \sin((2m + 1)\alpha - \pi)$ is increasing in $\alpha$, so
$-2\delta\sin\alpha$ moves with $b_0$. Step 4 of Theorem~\ref{thm:window} concludes.
\end{proof}

\section{The spine}\label{sec:spine}

Which tree words occur at a fixed angle is decided by a finite forced descent of one number. Fix a pair profile $P_0$ (the panel
above or below $\frac12$, or a pair $M$ of Section~\ref{sec:chain}) with ratio $\rho^{(0)}$ and a \emph{height budget} $\Hmax$; for
the two panel exchanges $\Hmax = \lfloor (m - 2)/2\rfloor$ and $\lfloor (m - 3)/2\rfloor$, and for pair $M$ it is $\Hmax(M)$. Stage
ratios are pulled back as in Section~\ref{sec:cells}: $\rho^{(i)} = \Phi_{L_i}^{-1}(\rho^{(i - 1)})$, that is $\rho \mapsto \rho - \lambda$
at $S$, $1/(\lambda - \rho)$ at $R$, $1/(\rho - \lambda)$ at $T$.

\begin{definition}[The spine]\label{def:spine}
The \emph{spine} $\sigma$ of $(\rho^{(0)}, \Hmax)$ is built letter by letter from $\rho := \rho^{(0)}$ and $H := 0$:
\begin{itemize}
\item if $\rho < \lambda$: if $H + 1 > \Hmax$ stop, else take $R$ ($\rho \mapsto 1/(\lambda - \rho)$, $H \mapsto H + 1$);
\item if $\rho > \lambda$: take $T$ ($\rho \mapsto 1/(\rho - \lambda)$, $H \mapsto H + 1$) if $H \le \Hmax - 1$ and $\rho - \lambda <
1/\rho_{\Hmax - H}$; otherwise take $S$ ($\rho \mapsto \rho - \lambda$) if $\rho - \lambda > \rho_{\Hmax - H + 1}$; otherwise stop.
\end{itemize}
\end{definition}

The spine is finite: each $R$ or $T$ costs a unit of height, and each $S$ lowers $\rho$ by $\lambda$.

\begin{theorem}[The spine]\label{thm:spine}
Let $W = L_1 \cdots L_n$ be a tree word with \textup{(N1)} $H(W) \le \Hmax$ and \textup{(N2)} $\rho^{(i)} > 0$ at every stage. Then $W$ is
a prefix of $\sigma$, or $W = P\cdot L\cdot R^j$ with $P$ a prefix of $\sigma$ ending at a stage with $\rho > \lambda$, $L \in \{S, T\}$
not the letter $\sigma$ takes there \textup{(}or $\sigma$ stops there\textup{)}, and $j \ge 0$. Every tree word whose launch interval at the
panel above $\frac12$, or whose partner cell below $\frac12$, is non-empty satisfies \textup{(N1)} and \textup{(N2)}.
\end{theorem}

\begin{proof}
By (N2), $R$ needs $\rho^{(i - 1)} = \lambda - 1/\rho^{(i)} < \lambda$, and $S$, $T$ need $\rho^{(i - 1)} > \lambda$. Use the index,
$\rho = \rho_x$; the pull-back of $R$ lowers $x$ by $1$. Let $L_\ell \in \{S, T\}$ and suppose a later letter is $S$ or $T$; let $L_{\ell'}$ be
the first, with $b$ letters $R$ between. By (N2) at $L_{\ell'}$, $x_{\ell' - 1} < 1$, and $x_{\ell' - 1} = x_\ell - b$; by (N1), $b \le \Hmax -
H_\ell =: \beta$, $H_\ell$ the height after $L_\ell$. So $x_\ell < 1 + \beta$, i.e.\ $\rho^{(\ell)} > \rho_{\beta + 1}$. For $L_\ell = T$ ($\rho^{(\ell)} =
1/(\rho^{(\ell - 1)} - \lambda)$, $\beta = \Hmax - H_{\ell - 1} - 1$) this is $\rho^{(\ell - 1)} - \lambda < 1/\rho_{\Hmax - H_{\ell - 1}}$; for $L_\ell
= S$ ($\rho^{(\ell)} = \rho^{(\ell - 1)} - \lambda$, $\beta = \Hmax - H_{\ell - 1}$) it is $\rho^{(\ell - 1)} - \lambda > \rho_{\Hmax - H_{\ell - 1} +
1}$. Both indices are $\le \Hmax + 1 \le \frac{m + 1}2 < \frac{N - 1}2$, where $\rho_x > 1$, so the two windows $(0, 1/\rho_\cdot)$ and
$(\rho_\cdot, \infty)$ are disjoint, and with (N2) the letter is forced: $R$ exactly at $\rho < \lambda$. Hence, by induction along $W$,
every letter before its last non-$R$ letter is the spine's letter at the same $\rho$ (the spine's budget clauses are (N1)), and after it
come only $R$'s. If the last non-$R$ letter is the spine's, $W$ is a prefix; otherwise $W = P\cdot L\cdot R^j$.

For the last sentence: (N1) is Theorem~\ref{thm:thresh}, resp.\ Theorem~\ref{thm:pthresh}(1). For (N2), $\kappa_g^{(i)} > 0$ is the domain
clause in the proof of Theorem~\ref{thm:cell} (resp.\ \ref{thm:partnercell}), and $\kappa_f^{(i)} > 0$ is needed only at $S$ stages
(at $R$, $T$ stages $\kappa_f^{(i)} = \kappa_g^{(i - 1)}$): the stage-$i$ interval is non-empty, since by Lemma~\ref{lem:onestep} it
contains the pull-back of the cell, and the stage word has a $\sZ$ at a level $h$ with $\phi_i + (2h + 1)\alpha < \frac\pi2$; a non-empty
$\sZ$ piece needs $f_h > g_{h + 1} \ge 0$ there, so $\kappa_f^{(i)} > 0$.
\end{proof}

So the tree words that occur at $(m, e)$ are those of this finite candidate list whose exact cell (Theorems~\ref{thm:cell},
\ref{thm:partnercell}) is non-empty. The gap in which the spine stops is explicit. At a stage with remaining height budget
$\beta := \Hmax - H$ \textup{(}$H$ the height of the prefix so far\textup{)}, $T$ needs $\rho - \lambda < 1/\rho_\beta = \rho_{N - 1 - \beta}$ and $S$
needs $\rho - \lambda > \rho_{\beta + 1}$; as $(N - 1 - \beta)\alpha = \pi - (\beta + 1)\alpha$, the gap between them is exactly the interval with
centre $\cos\alpha$ and half-width $\sin\alpha\cot((\beta + 1)\alpha)$. As $m \to \infty$ at fixed $H$, $\beta$ grows like $\frac m2$, the centre
tends to $1$ and the half-width to $0$. In that limit, where $\lambda = 2$, the descent reads as the descent of $1/(2G) - 1$ along
$T_G$'s tree \cite[Lemma~4.1(ii) above $\frac12$, Corollary~4.4(i) below]{TGIV}, without off-spine terminals; we do not prove this
convergence, and nothing below uses it.

\section{The chain of pairs}\label{sec:chain}

\begin{theorem}[The pair layer]\label{thm:P}
Let $m \ge 3$ and $e \in (0, 2)$ generic, and let $s$ be a returning launch.
\begin{enumerate}
\item[(P1)] \emph{Chain.} The orbit of $s$ is an orbit of the chain $W(a_0, b_0) - W(a_1, b_1) - \cdots$ of pair systems: it starts in
pair $0$ \textup{(}an arrival at $a = 0$ with $p = s$ if $e > 1$, an entry at $b = 0$ if $e < 1$\textup{)}, runs each pair's staircase
exchange with its bottom rules, passes from pair $M$ to $M \pm 1$ only through a gate window with $p \mapsto -p$, and ends at its first
exit through the window of label $0$.
\item[(P2)] \emph{Caps.} In every pair the orbit stays at levels $h \le H_c(M)$ and reflects only in admissible windows.
\item[(P3)] \emph{Segments.} Every visit to a pair is an entry, then (segment, close)$^*$, then an exit; every segment is a token
word of the pair's exchange, launched in $(f_0, L_0)$ and closed in $[0, g_0)$. In case I, entries at $b$ launch exactly in the top
$\delta$ of the launch zone and arrivals at $a$ exactly below it, and the exit at $b$ is the bottom $\delta$ of the close zone.
\item[(P4)] \emph{Cells.} Every cell of the leg, staying or climbing, is an itinerary cylinder of the chain. The launch set of a segment
whose token word is $\operatorname{tok} W$ for a tree word $W$ is the recursion of Theorem~\ref{thm:cell} run from the pair's profile, and
$H(W) \le \Hmax(M)$; the launch set of any other segment is its formal interval at the pair's profile.
\item[(P5)] \emph{Which tree words.} At pair $M$ every tree word with a non-empty launch interval is a prefix of the spine of $(\rho_M,
\Hmax(M))$, $\rho_M$ the pair's profile ratio, or a spine prefix followed by one off-spine $S$ or $T$ and a tail $R^j$.
\end{enumerate}
Hence the \emph{tree layer} of the leg partition at $(m, e)$ --- every segment, of a staying or a climbing cell, whose token word is a
tree word --- is computed from finitely many data: at each pair $M$ an orbit visits, the gates $a_M, b_M$ \textup{(}the rotation by
$e$\textup{)} give the pair's profile ratio $\rho_M$; every tree-word segment there lies in the finite candidate list of \textup{(P5)} for
$(\rho_M, \Hmax(M))$; and its launch interval is the recursion of \textup{(P4)}, joined to its neighbours by the bottom rules.
\end{theorem}

\begin{proof}
(P1) and (P2): by Lemma~\ref{lem:gate} a visit to pair $M$ is a run of $W(a_M, b_M)$, entered and left through gate windows with
$p \mapsto -p$, and the first exit through the window of $0$ is the return. By Proposition~\ref{prop:cap}, applied to the oriented pair of
every pair visited, each run is the staircase exchange of Proposition~\ref{prop:stair} at levels $\le H_c(M)$, with no inadmissible
window; a new visit starts at the bottom of its pair, at level $0$, where the invariant of Proposition~\ref{prop:cap}(2) holds since $k_M
\le 1$. Every comparison the orbit makes is a window membership or the sign of a moment, so the cells are itinerary cylinders: the first
half of (P4).

(P3) An arrival at $a$ has $p \in (0, A_0)$: an entry through gate $a$ from the neighbouring pair has $p \in (c_a, U_{a + 1})$, a re-arrival
is the reflection of a point of $E_0$, which maps $E_0$ to itself, and the pair-$0$ arrival for $e > 1$ has $p = s < 1 = A_0$. So its launch
$y = B_0 - p$ lies in $(f_0, L_0)$ in case II ($p > B_{-1}$) and in $(f_0, L_0 - \delta)$ in case I. In case I an entry at $b$ has $p \in
(c_b, U_{b + 1})$ and launches at $y = p + \delta \in (L_0 - \delta, L_0)$. A continuing level-$0$ state has $y \ge g_0 > \delta$, so the exit
strip $y \le \delta$ is met only inside the close zone.

(P4), second half. A tree word takes a $\sZ$ at its top height $H$ (Section~\ref{sec:cocycle}); realized at pair $M$, that $\sZ$ was taken at a
level with $k_M + 2H + 2 \le m$ (at $k_M + 2H + 1 = m$ the level is all $\sD$, Proposition~\ref{prop:cap}), which is $H \le \Hmax(M)$. So the
general clause of Theorem~\ref{thm:cell} applies at the pair's profile: its amplitudes are positive (Lemma~\ref{lem:profile}), its phase
is $\phi_M = (k_M + \frac e2)\alpha = \frac\pi2 - (m - k_M)\alpha > -\frac\pi2$ (proof of Proposition~\ref{prop:cap}(1)), and the hypothesis
$\phi_M + (2H + 2)\alpha \le \frac\pi2$ is $k_M + 2H + 2 \le m$.
A segment that is not a tree word is the formal interval of its token word, since each piece it uses is a real piece by (P2). (A formal
interval of a word that is \emph{not} realized can be a phantom: at an odd cap the formal $\sZ$ piece at level $H_c$ is a non-empty part of
$\sD$.)

(P5) Theorem~\ref{thm:spine} at $(\rho_M, \Hmax(M))$. (N1) is the second half of (P4). In (N2), $\kappa_g^{(i)} > 0$ is the domain clause at
the pair's profile, whose sign conversion needs $\cos(\phi_{i - 1} + \alpha) > 0$, true as $k_M + \frac e2 > -\frac12$; and $\kappa_f^{(i)} > 0$
is the $\sZ$-piece argument of Theorem~\ref{thm:spine}'s proof, whose angle $\phi_i + (2h + 1)\alpha \le (k_M + \frac e2 + 2H + 1)\alpha$ is below
$\frac\pi2$ for $H \le \Hmax(M)$. The disjointness of the two windows holds since $\Hmax(M) + 1 \le \frac{m + 1}2 < \frac{N - 1}2$.

The last sentence composes (P1)--(P5): the candidate words of a pair are computed from $(\rho_M, \alpha, \Hmax(M))$, the gates from $M
\mapsto Me \bmod 2$, and the launches are carried through the bottom rules.
\end{proof}

At pair $0$ Theorem~\ref{thm:P} is Sections~\ref{sec:stair}--\ref{sec:spine}: above $\frac12$ pair $0$ is $(0, e - 2)$ with $k = 0$,
below it is $(e, 0)$ with $k = 1$, and the two panel exchanges are one system in two orientations.

\begin{remark}[What the pair layer does not give]\label{rem:Pnot}
(i) Segments that are not tree words are exact word intervals by (P4) but are not generated from spines; their share of the leg is
small but this is only measured: averaged over a grid of $G$, the cells all of whose segments are tree words cover $0.9956$ of the leg at
$m = 18$ and $0.9992$ at $m = 40$ (Section~\ref{app:computer}).
(ii) The number of segments of a cell is not bounded; slow orbits have more than $10^4$ of them. (iii) For climbing cells (cells that leave
pair $0$) the one-window property of Theorems~\ref{thm:window}, \ref{thm:pwindow} is measured only: their faces can turn on the arc.
\end{remark}

\section{Limit cells}\label{sec:limit}

This section proves Theorem~B, Proposition~S and Corollary~C. Parts (B1), (B2) and (B4) are results of Sections~\ref{sec:cells} and~\ref{sec:partner} read as regions;
Corollary~C follows from the reduction lemma \textup{(L2)}; (B3) needs one construction more, a gluing equation at the class point.

\subsection{Regions, thresholds and windows}

\begin{proof}[Proof of Theorem~B, \textup{(B1)}, \textup{(B2)} and \textup{(B4)}]
(B1) For $m \ge 2H + 2$ and each $e \in (1, 2)$, Theorem~\ref{thm:cell} is the region of $W(B)$ at $e$ (Figure~\ref{fig:regions}), and by Theorem~\ref{thm:thresh}
the union over $e$ is non-empty exactly when $m \ge 2H + 2$. (B2) By Lemma~\ref{lem:jaffine} the partner cells of $T_G$ are the cells
$C(p)$, $p$ in the classes of \textup{(L4)}, and by Proposition~\ref{prop:partner}(3) the panel set $C(p)$ has the word of
that cell at every panel. Theorem~\ref{thm:partnercell} is its region for $m \ge 2H + 3$, and Theorem~\ref{thm:pthresh}(1)--(2) is the
threshold. (B4) is Theorems~\ref{thm:window} and~\ref{thm:pwindow}.
\end{proof}

\begin{remark}[What the thresholds say]\label{rem:sharp}
The scope is as stated in Section~\ref{sec:intro}: the necessity halves are the geometry of the proofs of Theorems~\ref{thm:thresh}
and~\ref{thm:pthresh}(1), and a region says that the word occurs at panel $m$ for \emph{some} $e$. Near the threshold the window
$(e_-(m), e_+(m))$ of a deep, narrow word can lie wholly off the $e$-window of its limit cell (Remark~\ref{rem:offwindow},
Figure~\ref{fig:regions}).
\end{remark}

\subsection{The area beyond panel \texorpdfstring{$m$}{m}}\label{ssec:beyond}

The thresholds of (B1)--(B2) can be weighed by area. Let $A_{\mathrm{tree}}(m)$ be the area, in the $(G, s)$-plane, of the tree
cells $W(B)$ whose panel-$m$ region is empty, and $A_{\mathrm{part}}(m)$ that of the partner cells $C_\infty(p)$. For a word $V$ in $S$, $R$, $T$
let $M_V$ be the product of the matrices \eqref{eq:treemats} of its letters, $(a_V, b_V) := (1, 1)M_V$, and $O(V)$ the parity of the
number of $T$'s before the first $S$ of $V$ (in all of $V$ if it has none).

\begin{corollary}[The area beyond panel $m$]\label{cor:beyond}
As $m \to \infty$,
\begin{gather*} m\,A_{\mathrm{tree}}(m) \to 2c = \frac{\pi^2}{21\,\zeta(3)} = 0.39098\ldots, \\ m\,A_{\mathrm{part}}(m) \to 2c^* = c + \frac{1 - 2\Omega}{8}, \\ \Omega := \sum_V (-1)^{O(V)}(a_V + b_V)^{-3}, \end{gather*}
where $c = \zeta(2)/(7\zeta(3))$ and the sum defining $\Omega$ runs over all words. Numerically $\Omega \approx 0.2395952584$ and $2c^* \approx
0.26059$ \textup{(}Remark~\ref{rem:beyond}\textup{)}.
\end{corollary}

\begin{proof}
Let $\operatorname{ar}(k)$ be the area of the cells $W(B)$ with $H(W) > k$, and $\operatorname{ar}^*(k)$ that of the partner cells with $H(p) > k$. By (B1) the
panel-$m$ region of $W(B)$ is empty exactly when $H(W) > \frac m2 - 1$, and by (B2) and Theorem~\ref{thm:pthresh}(1)--(2) that of $C(p)$
exactly when $H(p) > \frac{m - 3}2$. So $A_{\mathrm{tree}}(m) = \operatorname{ar}(\lfloor m/2 \rfloor - 1)$ and $A_{\mathrm{part}}(m) = \operatorname{ar}^*(\lfloor (m -
3)/2 \rfloor)$, and $k\,\operatorname{ar}(k) \to c$, $k\,\operatorname{ar}^*(k) \to c^* = \frac c2 + \frac{1 - 2\Omega}{16}$ by Proposition~\ref{prop:areas}.
\end{proof}

\begin{remark}[The constants]\label{rem:beyond}
(i) The tree constant is closed; the partner constant is not known in closed form. As a sum over the rationals $y = n/d > 0$ with $d$
odd, $\Omega = \sum_y \chi(y)(n + d)^{-3}$, where $\chi = 1$ on $[1, \infty)$, $\chi \circ R = \chi$ and $\chi \circ T = -\chi$ ($y = V(1)$, and
$n + d$ is the entry sum of $M_V$): a step function whose steps accumulate on the limit set of the semigroup generated by $R$ and $T$, a
null Cantor set containing the fixed point $1/\sqrt2$ of $T$. 
The numerical values come from the transfer equation of $\Omega(\rho) :=
\sum_y \chi(y)(n + \rho d)^{-3}$ \textup{(}so $\Omega = \Omega(1)$\textup{)}, $\Omega(\rho) = \varpi(\rho) + (1 + 2\rho)^{-3}[\Omega(\frac\rho{1 + 2\rho}) - \Omega(\frac{1 + \rho}{1 +
2\rho})]$ with $\varpi(\rho) = \frac8{7\zeta(3)}\sum_{d \text{ odd}}\zeta(3, d(1 + \rho))$, solved numerically; the same solver with $+$ in
place of $-$ returns $\sum_V (a_V + b_V)^{-3}$ to $4 \cdot 10^{-14}$, and two independent implementations agree on $\Omega$ to
$4 \cdot 10^{-14}$. They are not rigorously enclosed: we give no error bound for the truncation of the transfer equation. (ii) Ordered by closing hit instead, the tail of the tree cells is
$(4/\pi^2)\log\Lambda/\Lambda$ \cite[Theorem~4(ii)]{TGIV}: the letters $S$ lengthen the orbit but do not raise the threshold. (iii) As
in Remark~\ref{rem:sharp}, the corollary weighs the thresholds; it says nothing about which cells meet the panel-$m$ leg at a given $G$.
\end{remark}

\subsection{Convergence}
We use the panel coordinates of \cite[\S\S2--3]{FPC}: a launch $s \in (0, 1)$, its hits with steps $\pm(m + \delta_\nu)$ and moments
$p_\nu$, and the limit calculus (\S\ref{sub:limitmap}), whose cells and itineraries are those of $T_G$ at $G = e/2$
\textup{(L1)}. For a finite sequence $\mathcal I = (g_\nu, \delta_\nu)_{\nu \le n}$ of step signs and offsets, let $I_m(e)$ be the
set of launches at panel $m$ whose orbit takes the steps of $\mathcal I$ in order, the $n$-th hit perpendicular, and let $\Gamma_{\mathcal I}(e)$ be the set of
$s$ whose limit trajectory at $e$ takes the steps of $\mathcal I$ and closes at the $n$-th hit. Where it is non-empty, $\Gamma_{\mathcal I}(e)$ is the cell of
$T_G$ at $G = e/2$ with itinerary $\mathcal I$.

\begin{theorem}[Convergence]\label{thm:rate}
Let $\mathcal I$ be the itinerary of a cell of $T_G$, read as a step sequence, and $K \subset (0, 2)$ a compact set of $e$. Write $\sigma_j(e,
\alpha^2)$ for the tight heights of the constraints realizing $\mathcal I$ \textup{(}proof, \textup{(iii))}, $\mathcal L$ and $\mathcal U$ for
those bounding $s$ from below and from above, and $\ell_\infty := \max_{\mathcal L}\sigma_j(\cdot, 0)$, $r_\infty := \min_{\mathcal
U}\sigma_j(\cdot, 0)$; so $\Gamma_{\mathcal I} = (\ell_\infty, r_\infty)$ wherever this is non-empty. There are $C$ and $m_0$, depending on $\mathcal I$ and $K$,
such that for $m \ge m_0$ and $e \in K$
\[ I_m(e) = (\ell_m(e), r_m(e)), \qquad \max\bigl(|\ell_m - \ell_\infty|, |r_m - r_\infty|\bigr)(e) \le C\alpha^2 <
\frac{C\pi^2}{4m^2}. \]
If $w_\infty := r_\infty - \ell_\infty$ changes sign at $e^*$ with $|w_\infty(e)| \ge c|e - e^*|$ nearby, the set of $e$ with $I_m(e) \ne
\emptyset$ has an end within $O(\alpha^2)$ of $e^*$.
\end{theorem}

\begin{proof}
(i) By \textup{(L2)} each constraint realizing $\mathcal I$ at panel $m$ reads $c_j(e, \alpha^2)s + d_j(e, \alpha^2) \bowtie 0$, with
coefficients analytic near $K \times \{0\}$ and equal at $\alpha = 0$ to the corresponding constraint of the limit calculus. These
constraints cut out $I_m(e)$: every step of $\mathcal I$ has $\delta_\nu \le 1$ \cite[Lemma~3.3]{FPC}, so for $m \ge \max(2, 1 - \min_\nu
\delta_\nu)$ every step has size between $1$ and $m + 1$, and \cite[Lemmas~2.4 and~2.6]{FPC} realize $\mathcal I$ exactly on the launches
satisfying them, as in the proof of \cite[Theorem~4.4]{FPC}.

(ii) The constraints $\cos\psi_\nu > 0$ do not involve $s$: $\psi_\nu \equiv x_\nu\alpha \pmod{2\pi}$ with $x_\nu := k_{1, \nu}e + k_{2,
\nu}$ bounded along $\mathcal I$, so $\cos\psi_\nu = 1 - O(\alpha^2) > 0$ for $\alpha < \alpha_0(\mathcal I, K)$. (By the same token a hit $\nu < n$ is
perpendicular only where $x_\nu(e) = 0$, which by \cite[Lemma~3.5]{FPC} happens only at $e$ with $\Gamma_{\mathcal I}(e) = \emptyset$.)

(iii) At $\alpha = 0$ every constraint involving $s$ has $s$-coefficient $\pm1$: along $\mathcal I$ the $k$'s are fixed, $p' = -p + 2(k_1'e +
k_2')$ gives $p_\nu = (-1)^\nu s + (\text{affine in } e)$, and $t'_\nu = \frac12(p_\nu - p_{\nu - 1}) = (-1)^\nu s + \cdots$. So for $\alpha <
\alpha_0$ \textup{(}shrinking $\alpha_0$\textup{)} every $c_j$ is non-zero with its sign at $\alpha = 0$, the tight height $\sigma_j :=
-d_j/c_j$ is analytic in $(e, \alpha^2)$, and whether $j$ bounds $s$ from below or from above does not change.

(iv) $I_m(e) = (\max_{\mathcal L}\sigma_j, \min_{\mathcal U}\sigma_j)$, with $0$ and $1$ among the $\sigma_j$. Maximum and minimum are
$1$-Lipschitz in the sup norm, so $|\ell_m(e) - \ell_\infty(e)| \le \max_j|\sigma_j(e, \alpha^2) - \sigma_j(e, 0)| \le C\alpha^2$ with $C :=
\max_j\sup_{K \times [0, \alpha_0^2]}|\partial\sigma_j/\partial(\alpha^2)|$, and likewise for $r$; and $\alpha < \pi/(2m)$. Take $m_0$ with
$\pi/(2m_0) < \alpha_0$ and $m_0 \ge \max(2, 1 - \min\delta_\nu)$.

(v) At $\alpha = 0$, $(\ell_\infty, r_\infty)$ is the limit-calculus realization set of $\mathcal I$, which is $\Gamma_{\mathcal I}$. For the window clause,
$w(e, \alpha^2) := r - \ell$ has $|w(e, \alpha^2) - w_\infty(e)| \le 2C\alpha^2$, so it changes sign within $2C\alpha^2/c$ of $e^*$.
\end{proof}

\begin{corollary}[The region is a realization set]\label{cor:rate}
Let $W$ be a tree word of height $H$ and $K \subset (1, 2)$ compact. For every $m \ge 2H + 2$ the region of Theorem~\ref{thm:cell} at
$e$ is $I_m(e)$ for the itinerary of $W(B)$; so for $m \ge m_0$ and $e \in K$ its ends are within $C\pi^2/(4m^2)$ of those of $W(B)$,
with $C$, $m_0$ as in Theorem~\ref{thm:rate}. The same holds for a partner cell $C_\infty(p)$, with $K \subset (\frac12, 1)$ and $m \ge 2H(p) + 3$.
\end{corollary}

\begin{proof}
The window reflection of Lemma~\ref{lem:window} is the recursion \eqref{eq:recursion}, and the labels of a word determine its steps,
$k_1' = -k_1 + g$, $k_2' = -k_2 - 2g\delta$ \cite[\S3]{FPC}; by \textup{(L1)} the itinerary of $W(B)$, read this way,
is $\mathrm{letters}(\operatorname{tok} W)$ (Lemma~\ref{lem:words}). So the launches with the word of $W(B)$ are $I_m(e)$, and the bound is Theorem~\ref{thm:rate}. For $C(p)$ the
word is that of Proposition~\ref{prop:partner}(3) and Lemma~\ref{lem:jaffine}.
\end{proof}

\begin{proof}[Proof of Corollary~C]
Theorem~\ref{thm:rate} for every cell of $T_G$, staying or climbing; for tree and partner cells Corollary~\ref{cor:rate} identifies
the regions of \textup{(B1)}--\textup{(B2)} with the sets $I_m(e)$ of that theorem.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_regions.pdf}
\caption{Panel-$m$ regions of two tree words of height $2$ in the $(e, s)$ plane (shaded), and their limit cells (outlined; the
closed form of Theorem~\ref{thm:cell} at $m = 10^5$). Left, $RT$ at $m = 6$ (its threshold), $10$ and $40$: the regions close in on
the limit cell, as in Corollary~C. Right, $RSRS$ at $m = 6$, $10$, $15$ and $40$: up to $m = 15$ the region lies wholly off the
$e$-window of the limit cell (Remark~\ref{rem:offwindow}).}\label{fig:regions}
\end{figure}

\begin{remark}[Near the threshold]\label{rem:offwindow}
The constant $C$ is not explicit and grows with the word. On $13$ tree words of heights $1$--$4$, $m^2$ times the largest distance
between the ends stays between $4.2$ and $67.4$ for $m = 25, 50, 100, 200, 400$ and levels off, changing by less than $1\%$ from $m = 200$
to $m = 400$; on $300$ random cells of $T_G$ with up to $391$
steps the median constant is $5.5$ and the largest $978$ (measured). Near the threshold the bound says nothing, and the region can lie
wholly off the $e$-window of the limit cell (Figure~\ref{fig:regions}): $RSRS$ and $SSRSSR$ up to $m = 15$, $RTRT$ up to $21$, against thresholds $6$, $6$,
$10$; at its threshold the region of $(RS)^5$ sits $0.0045$ in $e$ from a limit window about $10^{-6}$ wide. We prove no explicit constant.
One of order $\alpha^2$ times the sum of the word's labels follows from an exact form of the panel map along a fixed word, not given
here; it applies only to cells wider than twice the bound, and for the words above it first does between $m = 16$ and $m = 281$.
\end{remark}

\begin{remark}[Climbing cells]\label{rem:climbexact}
Theorem~\ref{thm:rate} covers the climbing cells. By step (i) of its proof, for $m \ge \max(2,
1 - \min\delta_\nu)$ the region at $e$ is the set of $s$ satisfying the affine constraints of $\mathcal I$, whose coefficients are finite
trigonometric sums in $(\alpha, e)$, together with the $s$-free conditions $\cos\psi_\nu > 0$. What is missing for them is a threshold
theorem and a proof of the one-window property (Remark~\ref{rem:Pnot}).
\end{remark}

\begin{proof}[Proof of Proposition~S]
(i) The constraints involve $m$ only through $\alpha$ and $e$, since $\psi = (k_1e + k_2)\alpha$ and $U_x = \sin(x\alpha)/\sin\alpha$.
(ii) and (iii) are \textup{(L2)}, \textup{(L1)} and steps (iii)--(iv) of the proof of Theorem~\ref{thm:rate}. (iv) In the
proofs of Theorems~\ref{thm:window} and~\ref{thm:pwindow}, Steps 1--2 take place in the free module $\mathcal M$, independent of $m$, and
the panel enters only in Step 3, through $U_{e + k} = U_{2m - k}$ on the arc.
\end{proof}

\subsection{Whole partitions at class points}\label{ssec:lift}
Let $\xi = [1; c_1, \dots, c_n]$ with $n$ odd, $c_1$ odd and $c_i$ even for $i \ge 2$ \textup{(}canonical, so $c_1 \ge 3$ if $n =
1$\textup{)}, $G^* := 1/(2\xi) \in (\frac14, \frac12)$, and let
\[ w := R^{(c_1 - 1)/2}\prod_{i = 2}^n TR^{c_i/2 - 1} \]
be its \emph{address}: $w \in \{R, T\}^*$, $H(w) = |w|$ and $\#T(w) = n - 1$ is even. Let $\Pi(w)$ be the set of proper prefixes $p$ of
$w$ with $\#T(p\,w_{|p| + 1})$ even, and $W_{\mathrm{low}} := w_1\cdots w_{|w| - 1}$, which lies in $\Pi(w)$. For $\xi = [1; 2j - 1]$, $w =
R^{j - 1}$ and $\Pi(w) = \{R^i : i \le j - 2\}$. Assigning to block $i$ of $w$ the prefixes whose next letter lies in it,
\begin{equation}\label{eq:Cw}
|\Pi(w)| = \tfrac12(c_1 - 1) + \sum_{i \ge 3 \text{ odd}} \tfrac12 c_i,
\end{equation}
since block $i \ge 2$ has $c_i/2$ letters and contributes them all exactly when its $T$, the $(i - 1)$-st, leaves an even count.

\begin{proposition}[Steps of a partner word]\label{prop:steps}
Let $p$ be a tree word of height $H$. Every step of the word of $C(p)$ has sign $+1$, and the least offset is $\min\delta = -(2H + 2)$;
the exit cell $u$ has offsets $0$. So the step bound $m \ge 1 - \min\delta$ of \cite[Lemma~2.4]{FPC} is $m \ge 2H + 3$, the threshold of
Theorem~\ref{thm:pthresh}, and over the cells $u$ and $C(p)$, $p \in \Pi(w)$, it is $m \ge 2|w| + 1$.
\end{proposition}

\begin{proof}
On a staying word every step has sign $+1$ (proof of Lemma~\ref{lem:jaffine}), so $k_2' = -k_2 - 2\delta$ gives $\delta_\nu = -\frac12(k_{2,
\nu - 1} + k_{2, \nu})$, with $k_{2, 0} = 0$ at the launch. By the proof of Proposition~\ref{prop:partner}(3), a token of
$\operatorname{tok} p$ starting at level $h$ and ending at level $h'$ reads, regrouped from the launch on, $(1, 2h)(0, 2h + 2\varepsilon)$
with $\varepsilon = 1$ for $\sU$ and $\sZ$ and $\varepsilon = 0$ for $\sD$, and the close reads $(1, 0)(0, 0)$, a token at level $0$; $\iota$
sends these to $(0, 2h + 2)(1, 2h + 2\varepsilon)$ and $(0, 2)(1, 0)$. So along $C(p) = (1, 0)\cdot\iota(\cdots)\cdot(0, 0)$ the offsets
are $0$ at the first label; $-(2h + 1 + \varepsilon)$ inside a token; $-(h + \varepsilon + h'' + 1)$ from a token to the next, starting at
level $h''$ (that is, $h'$); $-1$ inside the close and $0$ at the end, the first token starting at level $0$ (offset $-1$). By type,
at level $h$: $\sU$ gives $-(2h + 2)$ and $-(2h + 3)$, $\sZ$ gives $-(2h + 2)$ twice, $\sD$ gives $-(2h + 1)$ and $-2h$. A $\sU$ starts at level $\le
H - 1$ and a $\sD$ at level $\le H$, so their offsets are $\ge -(2H + 1)$; a $\sZ$ at level $H$ gives $-(2H + 2)$, and $\operatorname{tok} p$
has a $\sZ$ at level $H$ (Section~\ref{sec:cocycle}). On the class, $H(p) = |p| \le |W_{\mathrm{low}}| = |w| - 1$ with equality for
$W_{\mathrm{low}} \in \Pi(w)$.
\end{proof}

\begin{theorem}[Whole partitions at class points]\label{thm:lift}
Let $m \ge 2|w| + 1$, $n_0 := |W_{\mathrm{low}}|$, and, as functions of $e$ through $\alpha = \pi/(2m + e)$,
\begin{gather*} \phi_w := \tfrac\pi2 - (m - 1 - n_0)\alpha, \qquad \mathcal B := \cos\phi_w\cos\alpha + \tfrac12\cos(\phi_w + \alpha), \\
\mathcal A := \lambda\mathcal B - \tfrac12\cos\phi_w + \epsilon_w\cos\phi_w, \end{gather*}
where $\epsilon_w = 1$ if $w$ ends in $T$ and $0$ otherwise.
\begin{enumerate}
\item The \emph{gluing equation} $\kappa^*(e) = [\Phi_{W_{\mathrm{low}}}](\mathcal A/\mathcal B)$ has exactly one root $e_m$ in $(\frac12, 1)$. At $e = e_m$ the leg at
angle $\pi/(2m + e)$ is tiled, up to finitely many points, by the exit cell $u = (c_e - 1, 1)$ and the partner cells $C(p)$, $p \in
\Pi(w)$, all non-empty, in order of increasing length of $p$ from $s = c_e - 1$ down to $s = 0$.
\item $e_m \to 2G^*$; the cells of $T_G$ at $G^*$ are exactly $u$ and the partner cells of the $p \in
\Pi(w)$; and the panel cells at $(m, e_m)$ converge to them, end by end.
\item For $m \le 2|w|$ the region of $C(W_{\mathrm{low}})$ is empty at every $e$.
\end{enumerate}
\end{theorem}

\emph{The idea.} Each $p \in \Pi(w)$ contributes one cell, the core of its token word (Step~2). The cores of consecutive words of
$\Pi(w)$ share an end, an identity of the gap maps (Step~3), and the shallowest core begins at $s = c_e - 1$, the lower end of the exit
cell. So the cores form a chain hanging from $c_e - 1$, linked end to end (Figure~\ref{fig:chain}), and they tile the leg if and only
if the chain ends at $s = 0$, that is, if the lowest core, that of $W_{\mathrm{low}}$, has lower end $0$. That lower end is affine in the
ratio $\rho$ of the stage profile $P^*_{n_0}$, namely $\pm\kappa_g^{(n_0)}(\mathcal A - \mathcal B\rho)$ (Step~4): the centre of the core moves with $\rho$
at rate $\kappa_g^{(n_0)}\cos\phi_w\cos\alpha$, its half-width at rate $\frac12\kappa_g^{(n_0)}\cos(\phi_w + \alpha)$, and $\mathcal B$ is their
sum. So the single condition is $\rho = \mathcal A/\mathcal B$, and pulling it back along $W_{\mathrm{low}}$ to stage $0$, where the ratio is $\kappa^*(e)$,
gives the gluing equation. One $e$ glues all the cells because every junction but the lowest is automatic.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig_chain.pdf}
\caption{The chain of cores of Theorem~\ref{thm:lift} at the class point $\xi = [1; 5, 2, 4]$ ($G^* = \frac{49}{116}$, $w = RRTTR$,
$\Pi(w) = \{\varnothing, R, RRT, RRTT\}$) on the threshold panel $m = 2|w| + 1 = 11$. Top: at the root $e_m = 0.85465$ of the gluing
equation the leg is tiled by $u$ and the four partner cells; consecutive cores share an end (dots), labelled by $v = p^{-1}p'$ as in
Step~3; the dot at $c_e - 1$ is the chain's start. Bottom: the lowest part of the leg at $e_m - 0.0005$, $e_m$ and $e_m + 0.001$. Off the root the chain still hangs from $c_e -
1$ with its links intact, but its lower end misses $s = 0$: above the root the chain stops short, and below it the cell of $RRTT$ is
empty and the chain ends with $C(RRT)$. The hatched intervals are cells of other words ($14$ and $9$ of them, most too thin to see). Every interval drawn
is a cell of the billiard, computed by propagation (Section~\ref{app:computer}).}\label{fig:chain}
\end{figure}

\begin{proof}
Every $e \in (\frac12, 1)$ is generic for pair $0$, and we shall see that no orbit leaves it. Let $P^*_0 := \gamma^*$, $P^*_i :=
\Phi_{w_i}^{-1}P^*_{i - 1}$ be the stage profiles along $w$ (those of a prefix $p$ are $P^*_0, \dots, P^*_{|p|}$), with ratios $\rho^{(i)}$,
indices $x_i$ ($\rho^{(i)} = \rho_{x_i}$) and phases $\phi^*_i = \frac\pi2 - (m - 1 - i)\alpha$, so $\phi_w = \phi^*_{n_0}$.

\emph{Step 1 (the orbit).} Pull $\mathcal A/\mathcal B$ back along $W_{\mathrm{low}}$: $\varrho_{n_0} := \mathcal A/\mathcal B$ and $\varrho_{i - 1} := \Phi_{w_i}(\varrho_i)$;
let $y_i$ be the index of $\varrho_i$ ($\varrho_i = \rho_{y_i}$). The gluing equation says $\varrho_0 = \kappa^*(e)$, and then $\varrho_i =
\rho^{(i)}$ and $y_i = x_i$ for $i \le n_0$; the bounds below hold at every $e \in (\frac12, 1)$, root or not. Besides $\mathcal A - \lambda\mathcal B =
(\epsilon_w - \frac12)\cos\phi_w$ we use the identities
\[ \lambda(\mathcal A - \rho_2\mathcal B) = \tfrac12\cos(\phi_w + \alpha) \ \ (\epsilon_w = 0), \qquad (\lambda + \rho_{k - 1})\mathcal B - \mathcal A =
\tfrac{\cos^2\phi_w\cos\alpha}{\cos(\phi_w + \alpha)} \ \ (\epsilon_w = 1), \]
where $k := m - 1 - n_0 \ge |w| + 1$, $\rho_{k - 1} = \cos\phi_w/\cos(\phi_w + \alpha)$, $\lambda\rho_2 = \lambda^2 - 1$, and $\cos\phi_w$,
$\cos(\phi_w + \alpha)$, $\mathcal B > 0$. If $w$ ends in $R$ they give $\rho_2 < \mathcal A/\mathcal B < \lambda$, i.e.\ $y_{n_0} \in (1, 2)$; if it ends in $T$,
$\lambda < \mathcal A/\mathcal B < \lambda + \rho_{k - 1}$, i.e.\ $y_{n_0} \in (x(\lambda + \rho_{k - 1}), 1)$. Going out, $R$ adds $1$ to the index and $T$
lands in $x < 1$, so for $i \le n_0$: $y_i < 1$ if and only if $w_{i + 1} = T$, and $0 < y_i \le y_{n_0} + n_0 - i < |w| + 1 - i$.

\emph{Step 2 (which prefixes, with which cells).} Let $p = w_1 \cdots w_\ell$, $\ell \le n_0$. Run the sufficiency proof of
Theorem~\ref{thm:thresh} at the profiles $P^*_i$, with $m - 1$ for $m$. Positivity needs $m \ge 2\ell + 3$, true as $\ell \le |w| - 1$,
and positive amplitudes: by Proposition~\ref{prop:closure}, $\kappa_f^{(i)} = \kappa_g^{(i - 1)}$ and $\kappa_g^{(i)} = \pm\kappa_g^{(i - 1)}(\lambda -
\rho^{(i - 1)})$ ($+$ at $R$, $-$ at $T$), and by Step~1 $\rho^{(i - 1)} < \lambda$ exactly when $w_i = R$, so $\kappa_g^{(i)}, \kappa_f^{(i)} > 0$
for $i \le \ell$;
validity and the conditions (b) are the upper index bounds $x_i < m + e + i + 2$ and $x_i < m + e + i$, true as $x_i < |w| + 1 < m$; the
base condition $\rho^{(\ell)} \in J_B$ is $x_\ell < m + e + \ell + 2$ and $\rho^{(\ell)} < \lambda + \rho_{m - 2 - \ell}$. The latter holds
if $w_{\ell + 1} = R$, since then $x_\ell > 1$; if $w_{\ell + 1} = T$ and $\ell < n_0$ it reads $1/\rho^{(\ell + 1)} < \rho_{m - 2 -
\ell}$, i.e.\ $x_{\ell + 1} < m + e + \ell + 1$; and for $\ell = n_0$ with $w$ ending in $T$ it is Step 1. So by Theorem~\ref{thm:gap}
at the stages $\ell, \dots, 1$ the launch set of $\operatorname{tok} p$ at $P^*_0$ is an isometric image of the launch set of the
empty word at $P^*_\ell$, which is its core: $(g_0 + g_1, L_0)$ if $x_\ell > 1$ and $(f_0, 2g_0 + g_1)$ if $x_\ell < 1$ (as $f_0 < g_0 +
g_1$ if and only if $\rho < \lambda$). By Theorem~\ref{thm:partnercell}, in $s$, $C(p) = (c_p - h_p, c_p + h_p) \cap (0, 2c_p)$, with
$h_p$ half the core width and $c_p$ the centre, which in the notation of the proof of Theorem~\ref{thm:pthresh} is $a_0 - \delta =
\Delta_0$:
\[ c_p = (-1)^{\#T(p)}\kappa_g^{(\ell)}\cos\phi^*_\ell\cos\alpha\,(\lambda - \rho^{(\ell)}). \]
So $C(p) \ne \emptyset$ if and only if $(-1)^{\#T(p)}(x_\ell - 1) > 0$, which by Step 1 is $\#T(p\,w_{\ell + 1})$ even: exactly the
$p \in \Pi(w)$ are realized, each by its core cut at $s > 0$ and at the mirror image of that cut.

\emph{Step 3 (contiguity).} In the recursion of Theorem~\ref{thm:cell}, by the formulas of Theorem~\ref{thm:gap} ($\tilde g_1 = f_0$,
$\tilde f_0 = \tilde g_0 + f_0 \mp g_0$), a stage $R$ sends the launch-zone bottom $f_0$ to the bottom $\tilde f_0$ and the top $L_0$
to $\tilde g_0 + \tilde g_1$, and a stage $T$, reversing, sends $f_0$ to the top $\tilde L_0$ and $L_0$ to $2\tilde g_0 + \tilde g_1$.
Consecutive words $p \prec p'$ of $\Pi(w)$ differ by $v = p^{-1}p' \in \{R, T, RTR^j, TTR^j\}$: if $w_{|p'| + 1} = R$ then $v = w_{|p| + 1}$,
and otherwise the count of $T$'s turns odd after $p\,w_{|p| + 1}$ and even again at the next $T$. In each case the end of the deeper
core, carried to stage $|p|$, is an end of the shallower core: for $v = R$ (core $(g_0 + g_1, L_0)$ on both sides) the top goes to $g_0 +
g_1$; for $v = T$ the top goes to $2g_0 + g_1$, the top of $p$'s core $(f_0, 2g_0 + g_1)$; for $v = RTR^j$, $TTR^j$ the deeper core
$(f_0, 2g_0 + g_1)$ keeps its bottom under $R^j$, which $T$ sends to the top $L_0$, and the outer $R$ or $T$ acts as before. The
shallowest word of $\Pi(w)$ is $\emptyset$ if $c_1 \ge 3$ and $TR^{c_2/2 - 1}$ if $c_1 = 1$; in both cases its core, carried to stage $0$,
has the end $L^*_0$, which is $s = c_e - 1$ (Proposition~\ref{prop:partner}(1)). The launch sets of distinct words are disjoint, so the
chain of cores, starting at $L^*_0$ and linked by shared ends, descends: $C(W_{\mathrm{low}})$ is the lowest, and every other core has
a positive lower end, hence is its own cell.

\emph{Step 4 (gluing).} For $p = W_{\mathrm{low}}$, with $\rho := \rho^{(n_0)}$ and the core widths $f_0 - g_1$ ($\epsilon_w = 0$) and
$2g_0 + g_1 - f_0$ ($\epsilon_w = 1$), the lower end of the core in $s$ is
\[ c_p - h_p = (-1)^{\epsilon_w}\kappa_g^{(n_0)}(\mathcal A - \mathcal B\rho), \]
since $\#T(W_{\mathrm{low}}) \equiv \epsilon_w \pmod 2$: at the phase $\phi_w$ of $P^*_{n_0}$, $g_0 = \kappa_g^{(n_0)}\cos\phi_w$, $g_1
= \kappa_g^{(n_0)}\cos(\phi_w + 2\alpha)$ and $f_0 = \kappa_g^{(n_0)}\rho\cos(\phi_w + \alpha)$, so subtracting half the core width from
$c_p$ of Step~2 leaves $\rho$ with coefficient $-(-1)^{\epsilon_w}\kappa_g^{(n_0)}\mathcal B$, and by $\cos\phi_w + \cos(\phi_w + 2\alpha) =
\lambda\cos(\phi_w + \alpha)$ the constant term is $(-1)^{\epsilon_w}\kappa_g^{(n_0)}\mathcal A$. This is where $\mathcal A$ and $\mathcal B$ come from. At a root, $\rho = \mathcal A/\mathcal B$: the lowest core is exactly $(0, 2c_p)$. By Step 3 the
closures of the cells $C(p)$, $p \in \Pi(w)$, cover $[0, c_e - 1]$, consecutive ones sharing an end.

\emph{Step 5 (a root, and $c_e > 1$).} Let $\Psi(e)$ be the index $y_0$ of the pull-back $\varrho_0$ of Step 1, a continuous function of
$e \in [\frac12, 1]$; the gluing equation is $\Psi(e) = x(\kappa^*(e))$. As $e \to 1$, $\kappa^* \to 1$ and $x(\kappa^*) \to \frac12(N - 1)
\to m > |w| + 1 > \Psi$. At $e = \frac12$, $\kappa^* - \lambda > 1$ (proof of Theorem~\ref{thm:pthresh}(2)), so $x(\kappa^*) < 1$; if $w_1 =
R$ then $\Psi > 1$, and if $w_1 = T$ then $\varrho_0 = \lambda + 1/\varrho_1$ with $y_1 < \frac12(N - 1)$, so $\varrho_1 > 1$ and
$\varrho_0 < \lambda + 1 < \kappa^*(\frac12)$, i.e.\ again $\Psi > x(\kappa^*)$. So a root exists. At a root, $c_e > 1$: with $v := \kappa^* +
\cos\alpha = \sin\alpha\cot(e\alpha/2)$, $\sin(e\alpha) = 2v\sin\alpha/(v^2 + \sin^2\alpha)$, so $c_e = 2\cos\alpha\sin(e\alpha)/\sin\alpha >
1$ if and only if $v^2 - 4v\cos\alpha + \sin^2\alpha < 0$, that is (as $v > 1 + \cos\alpha$ exceeds the smaller root)
\[ \kappa^* < \cos\alpha + \sqrt{5\cos^2\alpha - 1}. \]
If $w_1 = R$, $x(\kappa^*) = \Psi > 1$ gives $\kappa^* < \lambda$, which is smaller. If $w_1 = T$, then $|w| \ge 2$, $x_1 = y_1 < |w|$ by Step 1,
and $\kappa^* = \lambda + 1/\rho^{(1)} < \lambda + 1/\rho_{|w|} = \lambda + \cos\alpha - \sin\alpha\cot((|w| + 1)\alpha)$; this is at most
$\cos\alpha + \sqrt{5\cos^2\alpha - 1}$ because $2\cos\alpha - \sqrt{5\cos^2\alpha - 1} = \sin^2\alpha/(2\cos\alpha + \sqrt{5\cos^2\alpha -
1}) < \sin\alpha\cot((|w| + 1)\alpha)$, as $\alpha < \frac\pi6$ and $(|w| + 1)\alpha < (|w| + 1)\pi/(4|w| + 2) \le \frac\pi3$ give
$\sin\alpha\tan((|w| + 1)\alpha) < \frac{\sqrt3}2 < 2\cos\alpha$. So by Proposition~\ref{prop:partner}(1) the launches $s > c_e - 1$ form the
exit cell $u = (c_e - 1, 1)$, none leaves pair $0$, and with Step 4 this proves (1) but for the uniqueness of the root.

\emph{Step 5$'$ (one root).} The idea first. As $m \to \infty$ the pull-back index $\Psi$ tends to the constant $\frac12\eta_0$ and
$x(\kappa^*(e))$ to $e/(2(1 - e))$, which increases (Step~6). At a finite panel $\Psi$ is in general not decreasing in $e$, so the two
sides are not separated by opposite monotonicity; what persists is a difference of rates. In cot coordinates the right side,
$\cot(x(\kappa^*)\alpha) = \tan(m\alpha) - 2\cot\alpha$, falls from about $2/\alpha$ to about $0$ as $e$ crosses $(\frac12, 1)$, at rate
at least about $4m\csc^2\alpha$ in $\alpha$, while the pull-back feels $\alpha$ only through its start and its $n_0 = |w| - 1$ letters, each contributing at most about $3\csc^2\alpha$.
As $m \ge 2|w| + 1$, the right side wins.

\emph{Coordinates.} Regard everything as a function of $\alpha \in I_m := (\pi/(2m + 1), \pi/(2m + \frac12))$, which
determines $e = \pi/\alpha - 2m$, and put $\theta_i := y_i\alpha$, $q_i := \cot\theta_i$ for the pull-back of Step~1. Since $\rho_x =
\cos\alpha + \sin\alpha\cot(x\alpha)$ and $\cot\alpha - \cot(\theta + \alpha) = \sin\theta/(\sin\alpha\sin(\theta + \alpha))$, the
step at $w_i = R$ is $q_{i - 1} = r(q_i)$ and at $w_i = T$ it is $q_{i - 1} = 2\cot\alpha - r(q_i)$, where $r(q) := \cot(\operatorname{arccot}
q + \alpha)$; from $\mathcal A - \lambda\mathcal B = (\epsilon_w - \frac12)\cos\phi_w$ the start is $q_{n_0} = \cot\alpha + (\epsilon_w - \frac12)/\delta$,
$\delta := \frac32\sin\alpha\cos\alpha - \frac12\tan\phi_w\sin^2\alpha$; and $x(\kappa^*)$ is the $x$ with $\cot(x\alpha) = \tan(m\alpha) -
2\cot\alpha$ (Step~6). By Step~1, $y_i \in (0, |w| + 1)$ at every $e$, so $\theta_i < (|w| + 1)\alpha < (|w| + 1)\pi/(4|w| + \frac52) <
\frac\pi3$, and the gluing equation is $F(\alpha) = 0$ with $F := q_0 - \tan(m\alpha) + 2\cot\alpha$. We show $F' < 0$ on $I_m$ by three
bounds. Write $s := \sin\alpha$; as $m \ge 3$, $\alpha < \pi/6.5$.

(i) \emph{The right side.} Since $m\alpha = \frac\pi2 - \frac e2\alpha$ and $e < 1$,
\[ \frac{d}{d\alpha}\bigl(\tan(m\alpha) - 2\cot\alpha\bigr) = \frac{m}{\sin^2(e\alpha/2)} + \frac2{s^2} > \frac{4m\cos^2(\alpha/2) + 2}{s^2} >
\frac{3.77m + 2}{s^2}. \]

(ii) \emph{One letter.} $\partial r/\partial q = \sin^2\theta/\sin^2(\theta + \alpha) \in (0, 1]$, as $2\theta + \alpha < \pi$, and $|\partial
r/\partial\alpha| = \csc^2(\theta + \alpha) \le s^{-2}$; with $|d(2\cot\alpha)/d\alpha| = 2s^{-2}$ at a $T$, each letter of $W_{\mathrm{low}}$
adds at most $3s^{-2}$ to $|dq/d\alpha|$.

(iii) \emph{The start.} $\phi_w = (|w| + \frac e2)\alpha \in (0, \frac\pi4)$ and $d\phi_w/d\alpha = -(m - 1 - n_0) > -m$, so $\delta \ge
\frac12 s(3\cos\alpha - s) > 1.095s$ and $|\delta'| \le \frac32 + s\cos\alpha + m\alpha^2 < 1.5 + 0.42 + 0.71$, using $\sec^2\phi_w < 2$ and
$m\alpha^2 < m\pi^2/(2m + \frac12)^2 \le 0.71$; hence $|dq_{n_0}/d\alpha| \le s^{-2} + |\delta'|/(2\delta^2) < 2.1s^{-2}$.

By (ii) and (iii), $|dq_0/d\alpha| < (2.1 + 3n_0)s^{-2} = (3|w| - 0.9)s^{-2}$, which by (i) is less than the rate of the right side, as
$3.77m + 2 \ge 3.77(2|w| + 1) + 2 > 3|w|$. So $F' < 0$, and the root is unique.

\emph{Step 6 (limits).} (a) Write $\Psi_m$, $D_m := \Psi_m - x(\kappa^*)$ at panel $m$. As $m \to \infty$, uniformly in $e \in [\frac12, 1]$,
$\alpha \to 0$, $\phi_w \to 0$ and $\rho_x \to (x + 1)/x$; so $\mathcal A/\mathcal B \to \frac53$ resp.\ $\frac73$, $y_{n_0} \to \frac32$ resp.\ $\frac34$,
and in $y := 2x$ the maps become $R: y \mapsto y + 2$, $T: y \mapsto 1 + 1/(y + 1)$, with $y_{n_0} \to 3 = R(1)$, resp.\ $\frac32 = T(1)$.
The orbit of $1$ backwards along $w$ is a continued fraction: with $v_{n + 1} := 1$, block $i \ge 2$ gives $v_i = 1 + 1/(v_{i + 1} + c_i -
1) = 1 + 1/[c_i; c_{i + 1}, \dots, c_n]$, and the first block adds $c_1 - 1$; so $\Psi_m \to \eta_0/2$, $\eta_0 := [c_1; c_2, \dots, c_n]$,
uniformly, as every map involved is analytic in $(\alpha, x)$ on the ranges used (indices in $[\frac12, |w| + 1]$). Also $x(\kappa^*(e)) \to
e/(2(1 - e))$ uniformly on $[\frac12, 1 - \eta']$. The limit $D_\infty = \frac12\eta_0 - e/(2(1 - e))$ is strictly decreasing with the single
root $\eta_0/(1 + \eta_0) = 1/\xi = 2G^*$, so for $m$ large $D_m$ has no root in $[\frac12, 1 - \eta']$ outside any neighbourhood of
$2G^*$. On $[1 - \eta', 1)$, $\Psi_m < |w| + 1$, while $x(\kappa^*(e))$ is increasing in $e$ --- it is the $x$ with $\cot(x\alpha) =
\tan(m\alpha) - 2\cot\alpha$, and as $e$ grows $\alpha$ falls, so $x\alpha \in (0, \pi)$ and $1/\alpha$ both grow --- so $D_m \le |w| + 1 -
x(\kappa^*(1 - \eta')) \to |w| + 1 - (1 - \eta')/(2\eta') < 0$ for $\eta'$ small. Hence $e_m \to 2G^*$.

(b) At $(m, e_m)$ the leg is tiled by $I_u(m)$ and the $I_p(m)$, $p \in \Pi(w)$, whose words are distinct (their least offsets differ,
Proposition~\ref{prop:steps}). Pass to a subsequence along which every end converges: $I_p(m) \to [a_p, b_p]$, total length $1$,
interiors disjoint. For $s \in (a_p, b_p)$, $s \in I_p(m)$ for all large $m$, so by \textup{(L2)} and joint continuity every
limit-calculus constraint of the word holds non-strictly at $(s, 2G^*)$; being affine in $s$ with slope $\pm1$ (step (iii) of the proof
of Theorem~\ref{thm:rate}), it holds strictly on $(a_p, b_p)$. So $(a_p, b_p)$ lies in the realization set of the word at $2G^*$, an
interval with one itinerary, hence by \textup{(L1)} in the cell of $T_G$ at $G^*$ with that itinerary. A cell of $T_G$ is an
open interval with one itinerary; it meets some non-degenerate $(a_p, b_p)$, contains it, and cannot pass its ends, where an interval with
another word begins. So the cells of $T_G$ at $G^*$ are exactly the non-degenerate limit intervals. By \textup{(L5)} the leg
at $G^*$ has $\frac12(1 + c_1 + c_3 + \cdots + c_n)$ cells, which is $1 + |\Pi(w)|$ by \eqref{eq:Cw}; so none is degenerate, the limit does
not depend on the subsequence, and the whole sequence converges.

(3) is Theorem~\ref{thm:pthresh}(1), since $H(W_{\mathrm{low}}) = |w| - 1$.
\end{proof}

\begin{proof}[Proof of Theorem~B, \textup{(B3)}]
Theorem~\ref{thm:lift}(1) gives $e_m$ and the partition, (2) identifies its words with those of $T_G$ at $G^*$ and gives the convergence,
and (3) excludes $m \le 2|w|$: there $C(W_{\mathrm{low}})$, one of the words, is empty at every $e$.
\end{proof}

\begin{proposition}[The angle of \cite{FPC} and \cite{GLN}]\label{prop:fpcroot}
Let $G^*$ be a class point and $\Sigma$ its cells in $T_G$. There are $r > 0$ and $m_1 \ge 2|w| + 1$ such that for $m \ge m_1$ and $|e -
2G^*| < r$: if the partition of the leg at $(m, e)$ is finite with exactly the cell words of $\Sigma$, then $e = e_m$. Hence, for all large
$m$, the angle at which \cite[Theorem~4.4]{FPC} lifts $G^*$ in panel $m$ is $\pi/(2m + e_m)$, and it is the root near $\pi/(2(m + G^*))$
of the matrix-product equation of \cite[Theorem~1]{GLN}.
\end{proposition}

\begin{proof}
The class points are the points of \cite[(5.1)]{FPC} at the first scale, non-degenerate by \cite[Theorem~5.2]{FPC}. So
\cite[Theorem~4.4]{FPC} gives, for $m$ large, an angle $\alpha(m)$ at which the partition is finite with fans exactly $\Sigma$, along which
$e = 2G^* + O(m^{-2})$, and \cite[Theorem~1]{GLN} concerns the same $\alpha(m)$. By Theorem~\ref{thm:lift}(2), $\Sigma$ consists of $u$ and
the partner cells of the $p \in \Pi(w)$, and a panel cell with the word of the partner cell of $p$ is $C(p)$
(Proposition~\ref{prop:partner}(3), Lemmas~\ref{lem:words} and~\ref{lem:jaffine}).

Steps 2--3 of the proof of Theorem~\ref{thm:lift} use, of the stage indices $x_i$, only strict conditions: $x_i < |w| + 1$; $x_i < 1$
exactly when $w_{i + 1} = T$; and, if $w$ ends in $T$, $x(\lambda + \rho_{k - 1}) < x_{n_0} < 1$. Step~1 proves them for the pull-back
indices $y_i$, which equal the $x_i$ only at a root. As $m \to \infty$ and $e \to 2G^*$, $x_0 = x(\kappa^*(e)) \to \frac12\eta_0$ (Step~6), the
inverse stage maps converge to their limits at $\lambda = 2$, analytic near the limit orbit, and the limit pull-back of Step~6 starts
at $\frac12\eta_0$ too; so $x_i \to \lim y_i$, and the limits satisfy the three conditions with margin ($\lim y_{n_0} = \frac32$ or
$\frac34$, and $x(\lambda + \rho_{k - 1}) \to \frac12$). Hence for $m \ge m_1$ and $|e - 2G^*| < r$ the conditions hold for the $x_i$, and with
them the parts of Steps 2--4 that do not use the root: each $C(p)$, $p \in \Pi(w)$, is its core cut at $(0, 2c_p)$; the cores form a
chain from $c_e - 1$, consecutive ones sharing an end, that of $W_{\mathrm{low}}$ lowest; its lower end is $(-1)^{\epsilon_w}\kappa_g^{(n_0)}(\mathcal
A - \mathcal B\rho^{(n_0)})$, with $\kappa_g^{(n_0)} > 0$. Also $c_e \to 2e > 1$, so by Proposition~\ref{prop:partner}(1) no launch in $(0,
c_e - 1)$ lies in $u$. We take $r < \min(2G^* - \frac12, 1 - 2G^*)$.

Let the partition at such $(m, e)$ have exactly the words of $\Sigma$, and let $(c - h, c + h)$ be the core of $W_{\mathrm{low}}$. If $c - h >
0$, no cell meets $(0, c - h)$: the other cores lie above $c + h$, and $u$ above $c_e - 1$. If $c - h < 0 < c$, then $C(W_{\mathrm{low}}) = (0,
2c)$ with $2c < c + h$, where the next core begins, and no cell meets $(2c, c + h)$; if $c \le 0$, $C(W_{\mathrm{low}})$ is empty. So $c - h
= 0$, that is $\rho^{(n_0)} = \mathcal A/\mathcal B$, and applying $\Phi_{w_{n_0}}, \dots, \Phi_{w_1}$ gives the gluing equation; by
Theorem~\ref{thm:lift}(1), $e = e_m$. Finally $e(\alpha(m)) \to 2G^*$, so for $m$ large it lies within $r$ of $2G^*$, and $e(\alpha(m)) =
e_m$.
\end{proof}

\begin{remark}[Explicit lifts]\label{rem:lift}
\cite[Theorem~5.2]{FPC} lifts each point of its class from some panel $M(G^*)$ on, and asks \cite[Section~8, Problem~1]{FPC} whether the
lift always holds from the first panel the step sizes allow. On the class of Theorem~\ref{thm:lift} it does: by
Proposition~\ref{prop:steps} that panel is $1 - \min\delta = 2|w| + 1$, which is unbounded on the class. By Proposition~\ref{prop:fpcroot}, for $m$ large the root of the gluing equation is the root of the angle equation of
\cite[Remark~5.4]{FPC}, which \cite{GLN} writes as a matrix product; here it costs $|w|$ M\"obius steps and one closed form. Numerically,
on $59$ class points and five panels each, $m^2|e_m - 2G^*|$ and $m^2$ times the largest distance between
corresponding ends level off (largest values $12.7$ and $74.7$; $12.3$ and $71.1$ at the last panel). Below $2|w| + 1$ other partitions persist: on the row $\xi = [1; 2j - 1]$
the partition of \cite{FPA} holds down to $m = j + 1$, with folded fans, so with other words.
\end{remark}

\section{Examples}\label{sec:examples}

All figures below are rounded to the digits shown. They come from the closed forms of Sections~\ref{sec:cells},
\ref{sec:partner} and~\ref{sec:limit}, and each partition was also computed directly from the billiard, with no closed form
(Section~\ref{app:computer}). By the \emph{hits} of a cell we mean the number of hits of its orbit up to the return.

\begin{example}[A fixed angle]\label{ex:A}
Let $m = 9$ and $e = \sqrt5 - 1$ ($G = 0.618034$), so $\alpha = \pi/(17 + \sqrt5)$. The staying part $(U_{e - 1}, 1) =
(0.237062, 1)$ has nine cells, computed directly from the billiard (Section~\ref{app:computer}) and listed in Table~\ref{tab:A}. This is
the count $m$ of \cite{CNT}, which applies here: as $\alpha/\pi$ is algebraic and irrational, $e^{2i\alpha} =
(-1)^{2\alpha/\pi}$ is transcendental by the Gelfond--Schneider theorem, so $\cos 2\alpha$ is not algebraic.

\emph{The spine} (Definition~\ref{def:spine}, $\Hmax = 3$). The panel ratio is $\kappa_0 = 1.61634 < \lambda = 1.97339$, so $\sigma$ begins
with $R$, and $\rho^{(1)} = 2.80072 > \lambda$. At height $1$ the letter $T$ needs $\rho^{(1)} - \lambda < 1/\rho_2$ and $S$ needs
$\rho^{(1)} - \lambda > \rho_3$; but $\rho^{(1)} - \lambda = 0.82734$ lies between $1/\rho_2 = 0.68183$ and $\rho_3 = 1.29156$. So $\sigma =
R$, stopped in the gap. Figure~\ref{fig:spine} draws the descent. By Theorem~\ref{thm:spine} the candidate tree words of height $\le 3$ are $\emptyset$, $R$ and $R\,L\,R^j$ with $L
\in \{S, T\}$: $\emptyset, R, RS, RSR, RSRR, RT, RTR$. Theorem~\ref{thm:cell} gives the cells of $RS$, $RSR$ and $RSRR$ empty (the
$e$-window of $RS$ at $m = 9$ is $(1.239145, 1.279547)$, just above $e = 1.236068$), and those of $\emptyset$, $R$, $RT$, $RTR$ equal to
the four tree cells of Table~\ref{tab:A}. Two of these are not spine prefixes: $RT$ and $RTR$ are the off-spine terminals $R\cdot T\cdot
R^j$, $j = 0, 1$, the second alternative of \textup{(A2)}.

\emph{The other five cells} have token words with a factor $\sU\sD$, which no $\operatorname{tok} W$ has (Section~\ref{sec:cells}). Together
they have length $0.084039$, that is $11\%$ of the staying part. Their share is measured to fall as $m$ grows
(Remark~\ref{rem:Pnot}(i)).

At $(m, e) = (6, 1.7)$, so $\alpha = 10\pi/137$, $\cos 2\alpha$ has degree $68 > 6$ ($137$ is prime), and the staying part $(0.703144, 1)$ has
six cells. Here $\sigma = SSRS$, stopped in the gap ($\rho - \lambda = 0.84466$ between $1/\rho_1 = 0.51344$ and $\rho_2 = 1.43420$).
Thirteen candidates have height $\le 2$; five have non-empty cells: the prefixes $SS$ and $SSRS$, and $SSRS\cdot S$, $SSRS\cdot S\cdot R$
and $SSRS\cdot T$, so both off-spine letters occur after the same stop. They are $(0.703144, 0.941821)$, $(0.984631, 1)$, $(0.941821,
0.944098)$, $(0.944098, 0.953459)$ and $(0.967969, 0.984631)$, with $8$, $34$, $48$, $116$ and $102$ hits. The sixth cell,
$(0.953459, 0.967969)$ with $142$ hits, has a token word with no factor $\sU\sD$ that is not a tree word.
\end{example}

\begin{figure}[ht]
\centering
\includegraphics[width=0.7\textwidth]{fig_spine.pdf}
\caption{The spine of Example~\ref{ex:A} on the ratio line. The panel ratio $\kappa_0$ lies below $\lambda$, so the spine takes $R$;
at height $1$ the ratio $\rho^{(1)}$ falls between the $T$-window $(\lambda, \lambda + 1/\rho_2)$ and the $S$-window $(\lambda + \rho_3,
\infty)$ of Definition~\ref{def:spine}, and the spine stops.}\label{fig:spine}
\end{figure}

\begin{table}[ht]
\caption{The staying cells at $m = 9$, $e = \sqrt5 - 1$.}\label{tab:A}
\small
\begin{tabular}{ccl}
cell $(s_-, s_+)$ & hits & word \\ \hline
$(0.237062, 0.735703)$ & $4$ & $\emptyset$ \\
$(0.735703, 0.764909)$ & $58$ & factor $\sU\sD$ \\
$(0.764909, 0.765633)$ & $230$ & factor $\sU\sD$ \\
$(0.765633, 0.766950)$ & $342$ & factor $\sU\sD$ \\
$(0.766950, 0.768722)$ & $198$ & factor $\sU\sD$ \\
$(0.768722, 0.819742)$ & $54$ & factor $\sU\sD$ \\
$(0.819742, 0.879555)$ & $40$ & $RTR$ \\
$(0.879555, 0.941836)$ & $24$ & $RT$ \\
$(0.941836, 1)$ & $8$ & $R$
\end{tabular}
\end{table}

\begin{example}[Windows above $\frac12$]\label{ex:B1}
For eight tree words, Table~\ref{tab:B1} lists the $e$-window $(e_-(m), e_+(m))$ of Theorem~\ref{thm:window} at the threshold $m = 2H +
2$, at $m = 2H + 6$ and at $m = 40$, next to the $e$-window of the limit cell $W(B)$. Each is one interval, as \textup{(B4)} says. An
end marked $^*$ is a cut, where an overlap $\mathrm{ov}_i$ of Corollary~\ref{cor:core} binds; the unmarked ends are core ends. The
sufficient conditions in the proof of Theorem~\ref{thm:thresh} see only the core. For $T$ at $m = 4$ they hold on $(1.377387,
1.509641)$, while the region is non-empty on the larger window $(1.377387, 1.523854)$: above $1.509641$ condition (b) of that proof
fails at the stage $T$, but the cut $\mathrm{ov}_0$ still leaves an interval.

The limit calculus is affine in $(e, s)$ with integer coefficients, so the ends of a limit window are rational; the values in the
last column are read off $m = 10^5$. The ends approach them at rate $m^{-2}$, which is the window clause of Theorem~\ref{thm:rate}:
for the lower end of $RT$, $m^2(e_-(m) - \frac{11}9) = -0.76, -0.79, -0.85, -0.87$ at $m = 6, 10, 40, 200$, and for each end of the
table inside the panel, $m^2$ times its distance to the limit lies between $0.19$ and $1.12$ at the panels of the table and at
$m = 200$.

\emph{Below the threshold.} At $m = 5$ the word $RR$ ($H = 2$) has no region. Evaluated at $(m, e) = (5, 1.07)$, outside its
hypotheses, the recursion of Theorem~\ref{thm:cell} still returns an interval, $(0.661051, 0.924213)$, and this interval is a cell
of the billiard. Its orbit has $10$ hits, while $RR$ has $12$ at $m = 6$: the reflection of label $6$ would need $\cos 6\alpha > 0$,
which fails at $m = 5$ ($\cos 6\alpha = -0.13$). The ends survive the threshold; the word does not.
\end{example}

\begin{table}[ht]
\caption{$e$-windows of tree words above $\frac12$ ($^*$: a cut end).}\label{tab:B1}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{cccccc}
$W$ & $H$ & limit & $m = 2H + 2$ & $m = 2H + 6$ & $m = 40$ \\ \hline
$R$ & $1$ & $(1, \frac54)$ & $(1, 1.22583)$ & $(1, 1.24259)$ & $(1, 1.24966)$ \\
$T$ & $1$ & $(\frac75, \frac32)$ & $(1.37739, 1.52385^*)$ & $(1.39406, 1.50528^*)$ & $(1.39974, 1.50022^*)$ \\
$RS$ & $1$ & $(\frac54, \frac97)$ & $(1.19217, 1.25910)$ & $(1.23633, 1.27803)$ & $(1.24941, 1.28537)$ \\
$SR$ & $1$ & $(\frac32, \frac{11}7)$ & $(1.43269^*, 1.55693)$ & $(1.48410^*, 1.56702)$ & $(1.49932^*, 1.57122)$ \\
$RR$ & $2$ & $(1, \frac76)$ & $(1, 1.14206)$ & $(1, 1.15716)$ & $(1, 1.16602)$ \\
$RT$ & $2$ & $(\frac{11}9, \frac54)$ & $(1.20112, 1.23953^*)$ & $(1.21432, 1.24564^*)$ & $(1.22169, 1.24969^*)$ \\
$TT$ & $2$ & $(\frac75, \frac{17}{12})$ & $(1.38850^*, 1.41127)$ & $(1.39577^*, 1.41449)$ & $(1.39972^*, 1.41651)$ \\
$RTR$ & $3$ & $(\frac{21}{17}, \frac54)$ & $(1.22485, 1.24505^*)$ & $(1.23049, 1.24744^*)$ & $(1.23483, 1.24974^*)$
\end{tabular}
\end{table}

\begin{example}[Windows below $\frac12$]\label{ex:B2}
Table~\ref{tab:B2} is the same for partner cells $C(p)$ (Theorems~\ref{thm:partnercell} and~\ref{thm:pwindow}), at $m = 2H + 3$, $2H + 7$
and $40$. The cells $C(\emptyset)$, $C(R)$ and $C(RR)$ stay non-empty as $e \to 1$. For every end below $1$, $m^2$ times its distance to the
limit lies between $0.07$ and $1.38$ at the panels of the table and at $m = 200$.
\end{example}

\begin{table}[ht]
\caption{$e$-windows of partner cells below $\frac12$.}\label{tab:B2}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{cccccc}
$C(p)$ & $H$ & limit & $m = 2H + 3$ & $m = 2H + 7$ & $m = 40$ \\ \hline
$C(\emptyset)$ & $0$ & $(\frac23, 1)$ & $(0.71331, 1)$ & $(0.67586, 1)$ & $(0.66697, 1)$ \\
$C(R)$ & $1$ & $(\frac45, 1)$ & $(0.83404, 1)$ & $(0.81090, 1)$ & $(0.80058, 1)$ \\
$C(T)$ & $1$ & $(\frac47, \frac35)$ & $(0.57963, 0.61954)$ & $(0.57410, 0.60561)$ & $(0.57157, 0.60029)$ \\
$C(RR)$ & $2$ & $(\frac67, 1)$ & $(0.88327, 1)$ & $(0.86791, 1)$ & $(0.85799, 1)$ \\
$C(RT)$ & $2$ & $(\frac{10}{13}, \frac79)$ & $(0.78367, 0.79488)$ & $(0.77524, 0.78474)$ & $(0.76970, 0.77832)$ \\
$C(TR)$ & $2$ & $(\frac6{11}, \frac59)$ & $(0.54697, 0.56003)$ & $(0.54613, 0.55729)$ & $(0.54551, 0.55569)$ \\
$C(RTT)$ & $3$ & $(\frac{24}{31}, \frac79)$ & $(0.78349, 0.78835)$ & $(0.77873, 0.78286)$ & $(0.77469, 0.77833)$
\end{tabular}
\end{table}

\begin{example}[A class point]\label{ex:B3}
Let $G^* = \frac{17}{44}$, so $\xi = \frac{22}{17} = [1; 3, 2, 2]$, $w = RTT$ and $|w| = 3$. The prefixes of Theorem~\ref{thm:lift} are $\Pi(w) =
\{\emptyset, RT\}$, with $W_{\mathrm{low}} = RT$, so by \textup{(L5)} the leg of $T_G$ at $G^*$ has $\frac12(1 + 3 + 2) = 3$
cells: $C(RT) = (0, \frac1{11})$, $C(\emptyset) = (\frac1{11}, \frac6{11})$ and $u = (\frac6{11}, 1)$, the last because $c_e - 1 \to 2e - 1 =
\frac6{11}$. Table~\ref{tab:B3} gives the root $e_m$ of the gluing equation and the partition of the whole leg at $(m, e_m)$ from the
threshold $m = 2|w| + 1 = 7$ on. It has exactly these three words, with $26$, $6$ and $2$ hits, in the order of
Theorem~\ref{thm:lift}(1); $m^2(e_m - 2G^*)$ rises from $0.74$ to $0.80$ between $m = 7$ and $m = 80$, and $m^2(\frac1{11} - s)$ at the
upper end of $C(RT)$ from $0.70$ to $0.77$. For $m \le 6$ the region of $C(RT)$ is empty at every $e$ (Theorem~\ref{thm:pthresh}).

The root $e_7 = 0.787890$ lies in the $m = 7$ window $(0.783666, 0.794885)$ of $C(RT)$ (Table~\ref{tab:B2}). This is necessary, but
\textup{(B3)} does not follow from \textup{(B2)}: one $e$ must serve every cell at once, with no gap between the cells, and that is
the gluing equation.
\end{example}

\begin{table}[ht]
\caption{The leg at the class point $G^* = \frac{17}{44}$.}\label{tab:B3}
\small
\begin{tabular}{ccccc}
$m$ & $e_m$ & $C(RT)$ & $C(\emptyset)$ & $u$ \\ \hline
$7$ & $0.787890$ & $(0, 0.076591)$ & $(0.076591, 0.544766)$ & $(0.544766, 1)$ \\
$8$ & $0.784423$ & $(0, 0.079803)$ & $(0.079803, 0.544917)$ & $(0.544917, 1)$ \\
$11$ & $0.779015$ & $(0, 0.084892)$ & $(0.084892, 0.545163)$ & $(0.545163, 1)$ \\
$40$ & $0.773222$ & $(0, 0.090432)$ & $(0.090432, 0.545432)$ & $(0.545432, 1)$ \\
$\infty$ & $\frac{17}{22}$ & $(0, \frac1{11})$ & $(\frac1{11}, \frac6{11})$ & $(\frac6{11}, 1)$
\end{tabular}
\end{table}

\section{Computations}\label{app:computer}
No computation enters a proof. The figures of Section~\ref{sec:examples} come from one program. It evaluates the closed forms of
Theorems~\ref{thm:cell} and~\ref{thm:partnercell} and the gluing equation of Theorem~\ref{thm:lift} in double precision, and it locates
the ends of a window by a grid of $4000$ values of $e$ refined by bisection. Independently of these, it computes the partition of the
leg by propagating intervals of launches through the unfolding of Section~\ref{sec:setting}, cutting wherever a window boundary
crosses, and reads each cell's word at its midpoint. No closed form is used there; Figure~\ref{fig:chain} is drawn from it alone. Figure~\ref{fig:regions} draws the closed form of
Theorem~\ref{thm:cell}, which matches propagation to $10^{-8}$ at the midpoint of each window drawn, and Figure~\ref{fig:stair} draws
Definition~\ref{def:pair}.
The two agree:
\begin{enumerate}
\item In Tables~\ref{tab:A} and~\ref{tab:B3}, and at $(6, 1.7)$, every tree and partner cell found by propagation equals its closed form
to $10^{-8}$, and the candidates of Theorem~\ref{thm:spine} with non-empty cells are exactly the tree cells found.
\item At $20$ window ends ($RT$, $TT$, $RSRS$, $SSRSSR$ at $m = 6$ and $RTR$ at $m = 8$, both ends; the upper end of $RR$ at $m = 6$;
$C(T)$ at $m = 9$, $C(RT)$, $C(TR)$ at $m = 8$ and $C(RTT)$ at $m = 10$, both ends; the lower end of $C(R)$ at $m = 9$), the word is
present on the predicted side at $e \pm 3\cdot10^{-5}$ and absent on the other, for core and cut ends alike.
\end{enumerate}
The other measured statements of the paper come from the programs named in the deposit's manifest. They are: items (2)--(4)
of \emph{What is not proved} in Section~\ref{sec:intro}; the leaking system in the remark after Proposition~\ref{prop:cap}; the partner regions after Theorem~\ref{thm:pthresh};
Remarks~\ref{rem:Pnot}, \ref{rem:offwindow} and~\ref{rem:lift}; the digits of $\Omega$ and $c^*$ in Corollary~\ref{cor:beyond} and
Remark~\ref{rem:beyond}; and the $m^2$-ranges in Examples~\ref{ex:B1}, \ref{ex:B2} and~\ref{ex:B3}.
These programs and those of the figures, with a runner that checks every printed value, are deposited at
\url{https://github.com/josh-boorstein/billiards}, directory \texttt{beam\_panels/}, release v1.13, archived at Zenodo as
\href{https://doi.org/10.5281/zenodo.25617848}{doi:10.5281/zenodo.25617848}.

\appendix
\section{\texorpdfstring{Token words in $T_G$}{Token words in T\_G}}\label{app:tokens}
We prove that the substitutions $\tau_S$, $\tau_R$, $\tau_T$ of \S\ref{sub:treewords} are what the maps $S$, $R$, $T$ of the tree do to the
itineraries of $T_G$'s staying launches above $\frac12$; compare Ralston's three-letter substitutions for the
$\frac12$-discrepancy sums of a rotation \cite[Table~2]{Ral}. We use the chart $(X, v)$ of the staying zone
$Z = \{X > 1,\ 0 < v < 1\}$, $\hat\theta = X - 1$, the base cell $B$ and the maps $S$, $R$, $T$ of \S\ref{sub:limitmap},
and the circle of the proof of \cite[Lemma~2.1]{TGIV}.

Let $(X, v) \in Z$ and put $t_0 := X - v/2$. The \emph{tokens} of the launch are
the symbols $t_j \in \{\sD, \sU, \sZ\}$ of the points $t_0, t_0 - 1, t_0 - 2, \dots$, taken modulo $X$ in $(0, X]$, with $\sD$ on $(0,
\frac12]$, $\sU$ on $(\frac12, 1]$ and $\sZ$ on $(1, X]$; its \emph{heights} are $h_0 := 0$ and $h_{j+1} := h_j + 1$, $h_j$, $h_j - 1$ as
$t_j = \sU$, $\sZ$, $\sD$. The \emph{token word} $\operatorname{tok}(X, v)$ is $t_0t_1\cdots$ up to the first $\sD$ with $h_j = 0$, which we
write $\sF$, a fourth symbol. We write $t_j$ also for the point $t_0 - j$.
The launch is \emph{generic} if none of its points $t_j$ before $\sF$ is $\equiv 0$, $\frac12$ or $1 \pmod X$. By the
proof of \cite[Lemma~2.1]{TGIV} (\emph{Cells}, with $t = u$ on the arc), $t_j \in \{\frac12, 1\}$ are the cut points, and $t_j \equiv 0$
follows $t_{j - 1} \equiv 1$; so the launches that are not generic lie on the cut segments of the cells, a null set, and every
launch of a cell is generic. The substitutions $\tau_S$, $\tau_R$, $\tau_T$ are those of \S\ref{sub:treewords}.

\begin{proposition}[Token words]\label{prop:tgtokens}
Let $(X, v) \in Z$ be generic, with launch $s$.
\begin{enumerate}
\item The launch reaches the fold if and only if its token word is finite. Then, in the unfolded orbit (\S\ref{sub:limitmap}), hit
$2j + 1$ has $(k_1, k_2) = (1, 2h_j)$ and hit $2j + 2$ has $(k_1, k_2) = (0, 2h_j + 2\varepsilon_j)$ for every token $t_j$, where
$\varepsilon_j := 0$ if $t_j \in \{\sD, \sF\}$ and $1$ otherwise; the last pair, $(1, 0)(0, 0)$, is the close.
\item $\operatorname{tok}(S(X, v)) = \tau_S(\operatorname{tok}(X, v))$, $\operatorname{tok}(R(X, v)) = \tau_R(\operatorname{tok}(X,
v))$ and $\operatorname{tok}(T(X, v)) = \tau_T(\operatorname{tok}(X, v))$.
\item For a word $W = L_1 \cdots L_n$, every launch of $W(B)$ has the token word $\tau_{L_1}\tau_{L_2}\cdots\tau_{L_n}(\sZ\sF) = \operatorname{tok} W$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $t := X - \eta$ on the whole circle of the proof of \cite[Lemma~2.1]{TGIV}, which is $u$ on the arc; so the rotation $\eta \mapsto \eta + 1 \pmod X$ is $t \mapsto t - 1$,
$\eta_0 = v/2$ is $t_0$, and the arcs $A_0$, $A_1$, $A_2$ of \cite[Figure~2]{TGIV} are $\sZ$, $\sU$, $\sD$; the counter $n_j$ of \cite[Lemma~4.9]{TGI} starts at $0$ and changes
by $0$, $+1$, $-1$ on them, so $n_j = h_j$. The proof of \cite[Lemma~4.9]{TGI} computes the two hits of each visit: hit $2j + 1$ has
$k_1 = 1$, $k_2 = 2n_j$, and hit $2j + 2$ has $k_1 = 0$, $k_2 = 2n_j + 2\cdot\mathbf 1[x_j < 2e - 1]$, which is $2h_j + 2\varepsilon_j$
as $A_2 = [2e - 1, e + 1)$; and the orbit closes at the first $j$ with $n_j = 0$ and $x_j \in A_2$, the first $\sD$ at height $0$.

(2) By (1), each identity says that the rotation of the image fibre, induced on a sub-arc $\Lambda$, is the rotation of the source
fibre under an affine map $\Theta$ from $\Lambda$ onto $(0, X]$ (for $T$, $[0, X)$) that carries symbols to blocks and launch to launch
(for $S$ and $T$ after a first $\sZ$ outside $\Lambda$). The heights follow,
since each block changes the height as its symbol does, and so do the closes, as noted case by case. Write $\tilde X$, $\tilde v$
for the image and $\tilde t_0 = \tilde X - \tilde v/2$.

$S$: $\tilde X = X + 1$, $\tilde v = v$. Induce $t \mapsto t - 1$ on $\R/(X + 1)\Z$ on $(0, X]$: from $t \in (0, 1]$ the orbit
passes through $t + X \in (X, X + 1]$, a $\sZ$, to $t + X - 1 \equiv t - 1 \pmod X$; from $t \in (1, X]$ it moves to $t - 1$ at once.
So $\Theta = \mathrm{id}$, and $\sD$, $\sU$ gain a $\sZ$ after them. The launch $\tilde t_0 = t_0 + 1$ is a $\sZ$, followed by $t_0$. The $\sZ$
after the close is never read.

$R$: $\tilde X = 1 + \vartheta$, $\vartheta = \hat\theta/(1 + 2\hat\theta) \in (0, \frac12)$, $\tilde v = 2\vartheta + (1 - 2\vartheta)v$.
Modulo $\tilde X$, a point of $A := (1 - \vartheta, 1]$ (a $\sU$) goes to $t + \vartheta \in (1, 1 + \vartheta]$ (a $\sZ$) and then to $t +
\vartheta - 1 \in (0, \vartheta]$ (a $\sD$), and every point of $(0, \vartheta]$ is reached in this way only; a point of $(\frac12, 1 -
\vartheta]$ goes to $(\frac12 + \vartheta, 1]$, and a point of $(\vartheta, \frac12]$ to $(2\vartheta, \frac12 + \vartheta]$, never a $\sZ$.
The first return to $\Lambda := (\vartheta, 1]$ is $t + \vartheta$ or $t + 2\vartheta - 1$, both $\equiv t - (1 - 2\vartheta) \pmod{1 -
\vartheta}$. The map $\Theta(t) := (t - \vartheta)/(1 - 2\vartheta)$ carries $\Lambda$ onto $(0, X]$, as $(1 - \vartheta)/(1 - 2\vartheta) = X$,
the return onto $t \mapsto t - 1 \pmod X$, and $(\vartheta, \frac12]$, $(\frac12, 1 - \vartheta]$, $A$ onto $\sD$, $\sU$, $\sZ$; the image reads
$\sD$, $\sU$, $\sU\sZ\sD$. The launch $\tilde t_0 = 1 - (1 - 2\vartheta)v/2$ lies in $\Lambda$ and $\Theta(\tilde t_0) = X - v/2 = t_0$. The $\sD$ of a
block $\sU\sZ\sD$ is at height $h + 1 \ge 1$, never a close.

$T$: $\tilde X = 1 + \vartheta$, $\vartheta = X/(2X - 1) \in (\frac12, 1)$, $\tilde v = (2\vartheta - 1)(1 - v)$. Modulo $\tilde X$ a $\sU$-point
goes to $t + \vartheta > 1$, a $\sZ$; a $\sZ$-point to $t - 1 \in (0, \vartheta]$; a $\sD$-point to $t + \vartheta$. Induce on $\Lambda := (\frac12, \frac12
+ \vartheta]$: a point of $(\frac12, \frac32 - \vartheta]$ reads $\sU$, $\sZ$, then $\sD$ at $t + \vartheta - 1 \in (\vartheta - \frac12, \frac12]$, and
returns at $t + 2\vartheta - 1$; a point of $(\frac32 - \vartheta, 1]$ reads $\sU$, $\sZ$ and returns at $t + \vartheta - 1 \in (\frac12,
\vartheta]$; a point of $(1, \frac12 + \vartheta]$ reads $\sZ$, then $\sD$ at $t - 1 \in (0, \vartheta - \frac12]$, and returns at $t + \vartheta - 1
\in (\vartheta, 2\vartheta - \frac12]$. All returns are $\equiv t + (2\vartheta - 1) \pmod \vartheta$. The reversing map $\Theta(t) := (\frac12 +
\vartheta - t)/(2\vartheta - 1)$ carries $\Lambda$ onto $[0, X)$, as $\vartheta/(2\vartheta - 1) = X$ (the half-open ends flip, which matters only for
a source point $t_j \equiv 0$, $\frac12$ or $1$, excluded as the launch is generic), the return onto $t \mapsto t - 1$, and $(1, \frac12 + \vartheta]$, $(\frac32 - \vartheta, 1]$, $(\frac12, \frac32 -
\vartheta]$ onto $\sD$, $\sU$, $\sZ$: the source $\sD$, $\sU$, $\sZ$ become $\sZ\sD$, $\sU\sZ$, $\sU\sZ\sD$. The launch $\tilde t_0 = \frac32 + (2\vartheta - 1)v/2$
lies in $(\frac32, 1 + \vartheta)$, a $\sZ$ outside $\Lambda$, followed by $\tilde t_0 - 1 \in \Lambda$ with $\Theta(\tilde t_0 - 1) = X - v/2 = t_0$. The
source close is the $\sD$ of the block $\sZ\sD$, at height $0$, so $\sF$ becomes $\sZ\sF$; the $\sD$ of a block $\sU\sZ\sD$ is at height $h + 1 \ge 1$.

(3) By \cite[Lemma~2.4(i)]{TGIV}, $B$ has return time $2$ and closes at hit $4$, so by (1) its token word has two tokens, the
second $\sF$; the first is not a $\sU$, after which no $\sF$ could follow, so $\operatorname{tok} = \sZ\sF$ on $B$. Then (2), applied along
$W(B) = L_1(L_2(\cdots L_n(B)))$, gives the claim: each $L_k \cdots L_n(B)$ is a cell \textup{(L3)}, so its
launches are generic.
\end{proof}

\section{\texorpdfstring{Areas by height in $T_G$}{Areas by height in T\_G}}\label{app:areas}
This appendix proves the tail law behind Corollary~\ref{cor:beyond}. It is a statement about $T_G$ alone: the height $H(W) = \#R + \#T$ of
a tree word involves no panel. The words $V$, the vectors $(a_V, b_V)$, the parity $O(V)$ and the constants $c$, $\Omega$ are as in
Section~\ref{ssec:beyond}.

\begin{proposition}[Areas by height]\label{prop:areas}
Let $\operatorname{ar}(k)$ be the area, in the $(G, s)$-plane, of the tree cells $W(B)$ with $H(W) > k$, and $\operatorname{ar}^*(k)$ that of the partner cells of
$T_G$ \textup{(}Lemma~\ref{lem:jaffine}\textup{)} with $H(p) > k$. Then $k\,\operatorname{ar}(k) \to c = \zeta(2)/(7\zeta(3))$ and $k\,\operatorname{ar}^*(k) \to c^* =
\frac c2 + \frac{1 - 2\Omega}{16}$ as $k \to \infty$.
\end{proposition}

\begin{proof}
We work in the chart $(X, v)$ of the staying zone $Z = \{X > 1,\ 0 < v < 1\}$ (\S\ref{sub:limitmap}), with $y := \hat\theta = X - 1$; there
$G = 1 - 1/(2X)$ and $s = 1 - (1 - v)/X$, so the area element of the panel is $dX\,dv/(2X^3)$. For a word $U$ write $(p, r) := (a_U,
b_U)$ and $H(U) := \#R + \#T$.

\emph{Zones.} For every measurable $A \subset Z$,
\begin{equation}\label{eq:zonearea}
\operatorname{area} U(A) = \iint_A \frac{dy\,dv}{2(py + r)^3}, \qquad\text{so}\qquad \operatorname{area} U(Z) = \frac1{4pr^2}.
\end{equation}
Indeed $S$, $R$, $T$ are fibred over $y$ and affine on each fibre with slope of modulus $|L'(y)|^{1/2}$ (the proof of
\cite[Lemma~2.3]{TGIV}: $1$ for $S$, $1/(1 + 2y)$ for $R$ and $T$), so $U$ has Jacobian $|U'(y)|^{3/2}$ in $(y, v)$; with $(c, d)$ the
bottom row of $M_U$, $|U'(y)| = (cy + d)^{-2}$ and $1 + U(y) = (py + r)/(cy + d)$, and $|U'|^{3/2}/(2(1 + U)^3) = 1/(2(py + r)^3)$.

\emph{Vectors.} The letters act on $(a, b)$ by $S\colon (a, a + b)$, $R\colon (a + 2b, b)$, $T\colon (a + 2b, a + b)$, and reading the
last letter off $b > a$, $a > 2b$ or $b < a < 2b$ inverts them; so $V \mapsto (a_V, b_V)$ is a bijection from all words onto the coprime
pairs with $a$ odd and $b \ge 1$ \textup{(}in the Euclid parameters $(a + b, b)$ this is Berggren's tree of primitive Pythagorean triples \cite{Ber34, Rom08}\textup{)}, and $\sum_V (a_V + b_V)^{-3} = \frac47\zeta(2)/\zeta(3) - \frac12$ (the pairs with $a + b = n$ number
$\varphi(n)$, Euler's function, for even $n$ and $\frac12\varphi(n)$ for odd $n \ge 3$, and $\sum_n \varphi(n)n^{-3} = \zeta(2)/\zeta(3)$ \cite[Theorem~288]{HW}).

\emph{The tree side.} Let $\operatorname{ar}(k)$ be the area of the cells $W(B)$ with $H(W) > k$. The cells cover $Z$ up to a null set
\cite[Theorem~4(i)]{TGIV}, and the shortest prefix of height $k + 1$ of a word of height $> k$ ends in $R$ or $T$; so, the zones of
distinct such prefixes being disjoint \cite[Lemma~2.4(ii)]{TGIV}, $\operatorname{ar}(k) = \sum_U 1/(4pr^2)$ over the words $U$ of height $k + 1$ ending
in $R$ or $T$. Write $U = VR^n$ with $V$ not ending in $R$, $n = k + 1 - H(V)$ ($n \ge 1$ if $V$ is empty or ends in $S$); then $(p, r) =
(a_V + 2nb_V, b_V)$ and $k/(4pr^2) \to 1/(8b_V^3)$. These terms are dominated by $(1 + H(V))/(2b_V^3)$ (if $H(V) \le k/2$ then $2nb_V \ge
kb_V$; otherwise $k < 2H(V)$ and $p \ge b_V$), which is summable: counting split points, $\sum_V |V|(a_V + b_V)^{-3} = \sum_{P, Q \ne
\emptyset}(a_{PQ} + b_{PQ})^{-3}$, and $a_{PQ} + b_{PQ} = a_P x + b_P x'$ with $(x, x') := (b_{\bar Q}, a_{\bar Q})$ for the reversed word
$\bar Q$ (each letter's matrix is its own transpose conjugated by $\bigl(\begin{smallmatrix} 0 & 1 \\ 1 & 0 \end{smallmatrix}\bigr)$), so
the sum is at most $\sum_{p, r \ge 1}\sum_{x, x' \ge 1}(px + rx')^{-3} \le \frac12\zeta(2)\sum_{p, r}(pr\max(p, r))^{-1} = \frac32\zeta(2)\zeta(3)$.
By dominated convergence $k\,\operatorname{ar}(k) \to \frac18\sum_V b_V^{-3}$ over the words not ending in $R$; the empty word gives $1$ and $V'S$,
$V'T$ both give $b = a_{V'} + b_{V'}$, so the limit is $\frac18(1 + 2\sum_{V'}(a_{V'} + b_{V'})^{-3}) = c$.

\emph{The partner side.} By Lemma~\ref{lem:jaffine} and \textup{(L4)}, $J$ carries the partner cells onto the sets $p(B)$,
$p = USV$ with $U \in \{R, T\}^*$ and $\#T(U)$ odd, and $p(F)$, $p(F^*)$ for $p \in \{R, T\}^*$ with $\#T(p)$ even, odd; $J$ is affine
with determinant $1$ in $(e, s)$, so it preserves area. In $(X, v)$, $F = B \cap \{3X - 4 < v < 2 - X\}$ and $F^* = B \cap \{2 - X < v
< 3X - 4\}$, so $B \cap \{y \le \frac13\} \subset F$ and $F^* \subset \{y > \frac12\}$. For $\varepsilon \in \{0, 1\}$ let $Y_\varepsilon
\subset Z$ be the union of the sets $W(F)$ or $W(F^*)$, $W \in \{R, T\}^*$, as $\varepsilon + \#T(W)$ is even or odd, and of the zones
$WS(Z)$ with $\varepsilon + \#T(W)$ odd. Then $Y_0$ is the image of the partner cells up to a null set, $Y_0 \cap Y_1 = \emptyset$, and
for a word $U$ the part of $Y_0$ in $U(Z)$ is $U(Z)$ or empty if $U$ contains $S$, as $O(U)$ is odd or even, and is $U(Y_{\#T(U) \bmod 2})$
if $U \in \{R, T\}^*$. We claim that for every word $U$
\begin{equation}\label{eq:fibrebound}
\Bigl|\operatorname{area} U(Y_\varepsilon) - \frac{[\varepsilon = 0]}{4pr^2}\Bigr| \le \frac5{4p^2r}.
\end{equation}
By \eqref{eq:zonearea} it suffices that on every fibre $y$ the parts of $Z \setminus Y_0$ and of $Y_1$ have length at most $5y$, which is
clear for $y \ge \frac12$. For $y < \frac12$ put $y_i := y/(1 - 2iy)$ and let $J$ be least with $y_J \ge \frac12$: the fibre of $Z$ is
the union of the sections $R^i(B)$, $i < J$, each the image of $B$'s section at $y_i$ under a map of slope $1 - 2iy$, and of $R^J$ of a
section of $Z$, of length $1 - 2Jy \le 2y$. If $y_i < \frac13$ the section $R^i(B)$ is $R^i$ of a whole section of $F$, so it lies in
$Y_0$ and misses $Y_1$; $y_i \in [\frac13, \frac12)$ means $1 - 2iy \in (2y, 3y]$, which holds for at most one $i$, of length at most
$3y$. This proves \eqref{eq:fibrebound}. Let $\operatorname{ar}^*(k)$ be the area of the partner cells with $H(p) > k$. As above, $\operatorname{ar}^*(k)$ is the sum
over $U = VR^n$ of the area of $Y_0$ in $U(Z)$: the term is $[O(V) \text{ odd}]/(4pr^2)$ if $V$ contains $S$, and $[\#T(V) \text{
even}]/(4pr^2)$ up to an error at most $5/(4p^2r)$ if $V \in \{R, T\}^*$. The main terms are dominated as before, and $k$ times the error
by $\frac54(1 + 2H(V))/b_V^3$ ($n \ge k/2$ if $H(V) \le k/2$). So $k\,\operatorname{ar}^*(k) \to \frac18\sum_V \omega(V)b_V^{-3}$ with $\omega(V) = 1$ for
$V$ empty, and $\omega(V'S) = \omega(V'T) = [O(V') \text{ odd}]$; that is, $k\,\operatorname{ar}^*(k) \to \frac18(1 + \sum_{V'}(a_{V'} + b_{V'})^{-3} - \Omega) =
c^*$.
\end{proof}

\section*{Use of AI}
This paper --- its text and its proofs --- was drafted by an AI system (Claude, Anthropic) working under the author's
direction, and checked by independent AI review passes. The computations of Section~\ref{app:computer} and the measured
statements are done by code deposited with the paper and enter no proof. The author takes responsibility for its content.

\end{document}